\documentclass[11pt,oneside,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[letterpaper,textwidth=6.25in,textheight=9in,centering,headheight=14pt,headsep=16pt]{geometry}
\usepackage{amsmath,amssymb,amscd}
\usepackage{booktabs,array,tabularx,enumitem,needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage[foot]{amsaddr}
\usepackage[hidelinks,bookmarksnumbered,bookmarksdepth=2]{hyperref}
\hypersetup{
 pdftitle={Harsanyi Types and Bayesian Updating in Epistemic Categories with Expectations},
 pdfsubject={Harsanyi type spaces, nested beliefs, public and private Bayesian updating},
 pdfkeywords={epistemic categories, type spaces, private information, belief hierarchies}}
\setlist[enumerate]{itemsep=2pt,topsep=4pt,parsep=1pt,leftmargin=2.1em,label=\textup{(\arabic*)}}
\makeatletter
\renewcommand{\l@section}{\@tocline{1}{3pt}{0pt}{}{}}
\makeatother

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}

\newcommand{\W}{\mathcal W}
\newcommand{\Cat}{\mathbf{Cat}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\eps}{\epsilon}
\newcommand{\Har}{\mathsf{Har}}

\newcommand{\View}{\mathsf{View}^{\mathrm{prof}}}

\newcommand{\Word}{\mathsf{Word}}
\newcommand{\Pub}{\mathsf{Ext}^{\mathrm{pub}}}
\newcommand{\Lin}{\mathcal L}
\newcommand{\Rin}{\mathcal R}
\newcommand{\ess}{\nu}
\newcommand{\route}{\operatorname{rt}}
\newcommand{\btag}{\tau}
\newcommand{\Hom}{\operatorname{Hom}}

\newcommand{\Ext}{\mathsf{Ext}}
\newcommand{\Dpr}{D_{\mathrm{pr}}}
\newcommand{\comp}{\operatorname{comp}}
\newcommand{\HH}{\mathbf H}
\newcommand{\AAA}{\mathcal A}

\title[Harsanyi Types and Bayesian Updating]{Harsanyi Types and Bayesian Updating\\ in Epistemic Categories with Expectations}
\author{Shuhua Zhang$^*$}
\address{$^*$Dushi College, Tsinghua University, Beijing 100084, CHINA}
\email{laphend.anaya@foxmail.com}
\date{}
\begin{document}

\begin{abstract}

We introduce epistemic categories with expectations and prove a correspondence between Harsanyi models and a class of marked presentations. The correspondence recovers joint beliefs at every finite order. For public signals we characterize the surviving descriptions and the coarsest quotient preserving primitives, endpoints, observer sequences and update weights. On generated extensions retaining these data, free completion and this quotient give left and right adjoints to the same restriction functor. We then allow players to observe different aspects of one event. We characterize when continuous posteriors exist and which belief order changes first. For observations preserving nature and past information, we give common-prior and support conditions under which every player is affected at some type within one further order. This bound is sharp.
\end{abstract}
\maketitle

\pdfbookmark[1]{Contents}{contents}
\tableofcontents

\clearpage
\section{Introduction}\label{sec:intro}

A marked world and its expectation represent a Harsanyi type.
Following the types named in a description lets us evaluate nested beliefs.
When evidence arrives, a player's forecast may change either because the player learns something or because someone else's belief has changed.

\subsection{A change in Bob's forecast}\label{sub:forecast}

Let $H$ and $T$ denote heads and tails. What probability does Alice expect Bob to assign to $H$? In the order state, Alice's type and Bob's type, the common prior assigns mass $1/3$ to each of the following triples
\[
 (H,x,b),\qquad (H,x,c),\qquad(T,x',c).
\]
Each player conditions on their own type. At $x$, Alice knows $H$ and considers $b,c$ equally likely. At $b$, Bob knows $H$. At $c$, he considers $H,T$ equally likely. Both hear a signal with likelihood $3/4$ at $H$ and $1/4$ at $T$. Alice's two outcomes at $x$ have equal likelihoods, so her weights stay fixed. Bob's forecast at $c$ rises to $(3/4)/(3/4+1/4)=3/4$.
\begin{center}
\small
\begin{tabular}{@{}lccc@{}}
\toprule
 & Alice's weights on $(b,c)$ & Bob's forecasts at $(b,c)$ & Alice's mean\\
\midrule
Before & $(1/2,1/2)$ & $(1,1/2)$ & $3/4$\\
After  & $(1/2,1/2)$ & $(1,3/4)$ & $7/8$\\
\bottomrule
\end{tabular}
\end{center}
Bob's type $c$ plays two roles. It is part of an outcome Alice considers possible and it names the law she must use to evaluate Bob's forecast. Updating only Alice's weights would miss the change from $3/4$ to $7/8$. What if Bob alone receives the signal and Alice knows the experiment but never learns its outcome?

\subsection{From a type law to a marked world and back}\label{sub:dictionary}

A Harsanyi model~\cite{dekel,harsanyi} assigns to type $t$ of player $i$ a joint law $\beta_i(t)$ on the states and opponents' types $X_i=\Theta\times T_{-i}$. At the world $a=[i,t]$, each outcome in the support gives a \emph{full description}. Its label records the state and its endpoint names the opponents' types. A partial description keeps the label and a selection of those types. We mark these one-step descriptions to distinguish them from composites.

Let $k_a$ send each full one-step description in $M_a$ to its outcome in $X_i$. The identity
\begin{equation}\label{eq:dictionary}
 \E_a(g\circ k_a)=\int_{X_i}g\,d\beta_i(t)\qquad(g\in C(X_i))
\end{equation}
works in both directions. The law determines the expectation $\E_a$ because $k_a$ identifies $M_a$ with the support. Conversely $\E_a$ determines the integral of every continuous outcome claim and hence the law.

\begin{table}[!ht]
\caption{From types to marked worlds and back.}\label{tab:dictionary}
\small
\renewcommand{\arraystretch}{1.16}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.42\linewidth} >{\raggedright\arraybackslash}X@{}}
\toprule
Harsanyi model & Marked epistemic category with expectations\\
\midrule
Player $i$ and type $t\in T_i$ & Singleton world $a=[i,t]$ in the marked space $P_i$\\
Outcome $(\theta,v)$ in $\supp\beta_i(t)$ & Full primitive $d\in M_a$ with $k_a(d)=(\theta,v)$\\
Opponent $j$'s type $v_j$ & Restriction of the endpoint to $[j,v_j]$\\
Law $\beta_i(t)$ & $\E_a$ integrates against $\mu_a$ with $(k_a)_*\mu_a=\beta_i(t)$\\
Type map $q=(q_i)_i$ preserving laws & $[i,t]\mapsto[i,q_i(t)]$ with state labels fixed\\
Public likelihood $\ell$ & Weight each description $d$ by $\ell(n_a(d))$, where $n_a(d)$ is its state label, and renormalize\\
\bottomrule
\end{tabularx}
\end{table}

For Alice at $a=[A,x]$ we have $\E_a(v)=(v(d_b)+v(d_c))/2$, where $d_b,d_c$ describe $(H,b),(H,c)$. The indicators of the two descriptions recover the masses $1/2,1/2$. Bob's forecasts give Alice's means in Section~\ref{sub:forecast}.

\clearpage
\subsection{Main theorem}\label{sub:theorem}

Fix a finite set $I$ of at least two players and a nonempty compact metric space $\Theta$. Write $\Har$ for Harsanyi models with nonempty compact metric type spaces, weakly continuous laws and continuous type morphisms preserving those laws. No common prior is assumed in Theorem~\ref{thm:main}.

An epistemic category lets us continue a description at its endpoint and interpret the result at its source. A \emph{history} keeps the successive descriptions. Its \emph{composite} keeps the final endpoint and a word of triples $(i_k,t_k,\theta_k)$ recording the observer, the active type and that observer's state label. The labels can differ across steps.

In $\Word$ (Definition~\ref{def:wordpresentation}) we mark the profile spaces, primitive descriptions, state labels and expectations. Every description at a world other than the terminal world has a unique expression as an admissible word and endpoint. A general extension can have extra descriptions or identify different composites.

\Needspace{13\baselineskip}
\begin{theorem}[Harsanyi types, nested beliefs and public updating]\label{thm:main}
For the fixed $I,\Theta$ the following hold.
\begin{enumerate}
\item \emph{Representation.} Forming the marked epistemic category of a model and recovering the laws from its expectations give an equivalence
\[
 \mathcal H:\Har\ \rightleftarrows\ \Word:\mathcal R_E .
\]
The correspondence on singleton worlds is~\eqref{eq:dictionary}. Each type morphism extends uniquely to a marked morphism and every such morphism arises in this way.

\item \emph{Nested evaluation.} \textup{(a)} Fix an initial type and a finite sequence of observers starting with its player, with consecutive observers distinct. Using the active type's law at every prefix determines a unique law of full histories. Its composite law is independent of bracketing.

\textup{(b)} At any type, draw one full description. Push its law forward by the state label and the tuple of all opponents' order-$r$ readings on that same description. Starting with constant order-zero readings, this gives the joint belief of order $r+1$ for every $r\ge0$.

\item \emph{Public updating.} Let a public signal $z$ have continuous likelihood $\ell:\Theta\to[0,1]$ and positive probability $Z_i(t)=\int\ell(\theta)\,d\beta_i(t)$ at every type. At $a=[i,t]$ put $\ell_a=\ell\circ n_a$. The identity
\[
 Z_i(t)\,\E_a^z(v|_{M_a^z})=\E_a(v\ell_a)
 \qquad (v\in C(M_a))
\]
determines the closed posterior support $M_a^z\subseteq M_a$ and its normalized strictly positive expectation. Reconstruction commutes naturally with updating. For the prior and posterior composite laws $\mathbb Q_n,\mathbb Q_n^z$ of part~\textup{(2a)},
\begin{equation}\label{eq:main-composite}
 d\mathbb Q_n^z=W_z\,d\mathbb Q_n,\qquad
 W_z(d)=\prod_{k=1}^n\frac{\ell(\theta_k)}{Z_{i_k}(t_k)},
\end{equation}
where $\theta_k$ is the state label attributed at step $k$. The same likelihood acts on each type's law with its own normalizer. Applying \textup{(2b)} to the updated laws recovers the posterior hierarchy.
\end{enumerate}
\end{theorem}

\noindent The composite law in \textup{(2a)} alone need not determine \textup{(2b)}. Likewise, conditioning the history just once on its first state label can give a different law from~\eqref{eq:main-composite}. See Sections~\ref{sub:jointreading} and~\ref{sub:lost}.

\smallskip
\noindent\textit{Idea of the proof.}
Riesz representation recovers each type law from its expectation. Unique word forms then force the extension of every primitive map. Iterating the type laws gives the history law, while using one draw for all opponents preserves their dependence. Updating multiplies the successive kernels by factors that depend only on the recorded triples, giving~\eqref{eq:main-composite}. Section~\ref{sub:mainproof} (p.~\pageref{sub:mainproof}) gives the full proof and its dependency table.

\subsection{The scope of the correspondence}\label{sub:scopeintro}

Which distinctions between descriptions can we forget and still update after any public signal? Theorem~\ref{thm:main} first answers this for the passage from histories to words. We then ask the same question about the words themselves. The three categories are related by strict full inclusions
\[
 \Word\ \subsetneq\ \Pub\ \subsetneq\ \Ext .
\]
The equivalence $\Har\simeq\View\simeq\Word$ in Theorem~\ref{thm:correspondence} concerns the marked word presentations. In $\Pub$ the primitives still generate every description, but different words may agree provided they have the same ordered list of observers and the same update weight for every admissible public signal. The ambient category $\Ext$ allows additional descriptions and imposes neither observation requirement.

Theorem~\ref{thm:triple} proves $\Lin\dashv D\dashv\Rin$ for primitive restriction $D:\Pub\to\View$. Over fixed primitives the free completion $\Lin$ is initial and the quotient $\Rin$ is terminal. Their images are coreflective and reflective, respectively. On $\Pub$, $D$ is not an equivalence. It forgets which words the presentation identifies. The free extension theorem still applies to arbitrary targets in $\Ext$.

\Needspace{9\baselineskip}
\subsection{One event and several observers}\label{sub:dynamicintro}

If only Bob receives the signal, Alice must average over the messages he might get. The realization of the world includes both nature and the players' types. A single transition can therefore keep nature fixed and change Bob's information. Each player's new type records what that player can distinguish about the outcome.

Section~\ref{sec:global} derives the local posteriors from this one transition. For finite observations we show how composition and ordinary transport force conditioning. For continuous observations we give a necessary and sufficient test using predictions on small neighbourhoods. A public signal in Theorem~\ref{thm:main} is recovered by giving everyone the same record and fixing its observed value.

Section~\ref{sec:reach} asks where a change first enters the hierarchy. At the first affected order the objects of belief still agree before and after the event. Only the probabilities assigned to them can have changed. At the next order, another player's revised belief is itself part of the object being evaluated. Theorem~\ref{thm:first-order} detects the first change from the old model and the experiment alone. Under the conditions of Theorem~\ref{thm:propagate}, if that order is $n$, every player changes at some type by order $n+1$. A single private bit can attain this bound for any $n$ (Theorem~\ref{thm:sharp-reach}). These orders count levels of belief within one event.

\subsection{Relation to earlier work and further questions}

The classical hierarchy construction asks which beliefs of all orders are coherent and represents them in one universal space~\cite{bd,mz}. Heifetz and Samet give a measurable construction without the compactness and continuity assumptions used here~\cite{hs}. Moss and Viglizzo construct final coalgebras from satisfied theories~\cite{moss} and for functors on measurable spaces~\cite{moss06}, and Meier constructs universal type spaces with finitely additive beliefs~\cite{meier}. A final object receives a unique map from each model. Our question in Sections~\ref{sec:rep}--\ref{sec:repr} concerns a specified map into a chosen target. We prove that it extends uniquely from primitive descriptions to composites, even for targets with extra descriptions. The equivalence of Theorem~\ref{thm:correspondence} then identifies the precise class recovered from the primitives.

Guarino treats conditioning events through conditional probability systems in a topology-free construction~\cite{guarino}. Sections~\ref{sec:expect}--\ref{sec:depth} assume positive signal probability at every type while allowing the likelihood to vanish at individual outcomes. Cho and Jacobs study Bayesian inversion by likelihoods~\cite{cho}. Stein and Staton give categorical semantics for exact conditioning in probabilistic programs~\cite{stein}. Here we use probability kernels~\cite{fritz} to ask how updating each type changes the supported words and which identifications of words preserve every public update weight. For partial observations the question becomes whether one continuous family of conditional laws represents the predictions from all predecessor types. Category-theoretic treatments of epistemic models, belief structures and update appear in~\cite{abramsky,baltag,cirstea,kishida}.

Allen, Morris and Shin~\cite{allen} study iterated average expectations and the role of public information in asset pricing. Here the observer at each step is specified. We ask which information about that sequence suffices to update its law. Section~\ref{sec:payoff} distinguishes this question from the merger of types. Two names can have identical belief hierarchies even though a map preserving those hierarchies need not preserve laws on named types~\cite{fm,liu}. Finite refinement compares probabilities on classes as in probabilistic bisimulation~\cite{baier,larsen}. Section~\ref{sec:prices} asks the independent inverse question of which supports and forecasts admit a continuous realization.

These works form the background for different questions. A terminal or final coalgebra receives a unique map from every object; here the target presentation is fixed, and the object of study is when a specified map on primitives extends uniquely to composites, even when the target has extra descriptions (Theorem~\ref{thm:correspondence}). Coalgebraic and category-theoretic updates are formulated for action or program coalgebras and their modal semantics, with Bayesian update as one probabilistic instance~\cite{baltag}; we do not model programs or knowledge modalities. Instead we keep the probability law as an expectation functional on marked descriptions and follow its Bayesian reweighting along a recorded history. The questions studied here are which descriptions survive an observation, which identifications of composites preserve every update weight (Proposition~\ref{prop:counts}), whether the two completions are adjoints to the same restriction functor (Theorem~\ref{thm:triple}), and which belief order an observation first changes (Theorem~\ref{thm:first-order}).

\Needspace{10\baselineskip}
\section{From Harsanyi types to marked descriptions}\label{sec:rep}

The first step is to recover a single belief law exactly. The support tells us which descriptions a type admits, their endpoints tell us whose beliefs we can consult, and the expectation tells us how to weight full descriptions. We construct these data from a model and then give conditions under which the construction can be reversed.

\begin{center}
\small
\begin{tabularx}{\linewidth}{@{}l X@{}}
\toprule
Notation & Meaning\\
\midrule
$\beta_i(t),\ [i,t]$ & Belief law of type $t$ and its singleton world\\
$M_a,\ k_a,\ \E_a$ & Full descriptions at $a$, their outcome map and expectation\\
$h,\ (w,u)$ & A history and its composite word and endpoint\\
$\ell,\ Z_i(t),\ W_\ell$ & Signal likelihood, its probability at a type and the weight of a word\\
$\Dpr,\ D$ & Restriction to primitives on $\Ext$ and its restriction to $\Pub$\\
$\Lin,\ \Rin$ & Free word completion and the quotient for public observations\\
$b_i(t),\ \mathsf P_i$ & Law including the known own type and the associated belief operator\\
$K,\ Q_i$ & Global transition on realizations and induced transition on types\\
$d_i^n,\ h_i^n$ & Joint object at order $n$ and the player's law of that object\\
\bottomrule
\end{tabularx}
\end{center}

\Needspace{7\baselineskip}
\subsection{Types and subjective laws}\label{sub:typemodel}

Fix a finite set $I$ of at least two players and a nonempty compact metric space $\Theta$ of states of nature. For a compact metric space $X$, let $C(X)$ denote the real continuous functions on $X$ and $\Delta(X)$ the Borel probability measures with the weak topology. Thus convergence of laws means convergence of their integrals against every $g\in C(X)$. A \emph{claim} is a real function whose value under a law is its integral, whenever defined. Write $g_*\mu$ for the pushforward of $\mu$ by a Borel map $g$, $\delta_z$ for a point mass and $\mathbf1_B$ for an indicator.

\Needspace{4\baselineskip}
\begin{definition}[Harsanyi model]\label{def:harsanyi}
A model $(T,\beta)$ consists of nonempty compact metric type spaces $T_i$ and continuous belief maps
\[
 \beta_i:T_i\longrightarrow\Delta(X_i),\qquad X_i=\Theta\times T_{-i}.
\]
Here $T_J=\prod_{j\in J}T_j$, $T_{-i}=T_{I\setminus\{i\}}$ and $T_\varnothing=\{*\}$.
A \emph{type morphism} $q:(T,\beta)\to(T',\beta')$ is a family of continuous maps $q_i:T_i\to T'_i$ satisfying
\begin{equation}\label{eq:typemorphism}
 \beta'_i(q_i t)=(g_i)_*\beta_i(t),\qquad
 g_i=\id_\Theta\times q_{-i},\qquad q_{-i}=\prod_{j\ne i}q_j .
\end{equation}
With coordinatewise composition these models form $\Har_{I,\Theta}$.
\end{definition}

The laws are subjective. Some results and examples use a \emph{common prior}, a law on $\Theta\times T_I$ whose conditionals given each player's type yield the specified beliefs.

\Needspace{7\baselineskip}
\subsection{Partial profiles and supported descriptions}\label{sub:profiles}

The support $\supp\mu$ consists of the points whose every open neighbourhood has positive mass. We use the following fact both for restricting profiles and for mapping types between models.

\Needspace{4\baselineskip}
\begin{lemma}[Images of supports]\label{lem:support}
For continuous $g:X\to Y$ between compact metric spaces and $\mu\in\Delta(X)$,
\begin{equation}\label{eq:supportimage}
 \supp(g_*\mu)=g(\supp\mu).
\end{equation}
\end{lemma}
\begin{proof}
The right side is closed and has pushforward mass one. If $x\in\supp\mu$ and $O$ is an open neighbourhood of $g(x)$, then $(g_*\mu)(O)=\mu(g^{-1}O)>0$.
\end{proof}

\Needspace{4\baselineskip}
\begin{definition}[Worlds of a model]\label{def:base}
A \emph{partial profile} $x=(J,t_J)$ assigns a type to each member of its \emph{named set} $\operatorname{dom}(x)=J$. Identify $x$ with the graph of this assignment, write $[i,t]$ for a singleton profile and $x|_K$ for restriction to $J\cap K$. The category $\W(T)$ is the poset of partial profiles ordered by inclusion, with a formal top element $1$ adjoined. A \emph{proper world} is any $x\ne1$, including a profile naming all players. The empty profile is its least element.
\end{definition}

An outcome $(\theta,v)\in\supp\beta_i(t)$ specifies all opponents' types. Keeping $\theta$ and restricting $v$ to any subset of opponents gives a \emph{primitive description}. We retain the observer and the observer's type even if several players can describe the same outcome.

\Needspace{4\baselineskip}
\begin{definition}[Primitive descriptions]\label{def:step}
For a letter $\lambda=(i,t,\theta)$ define its source singleton $r_\lambda$ and its possible endpoints $D_\lambda$ by
\[
 r_\lambda=[i,t],\qquad
 D_\lambda=\{u:\exists\,v\in T_{-i},\ (\theta,v)\in\supp\beta_i(t),\ u\subseteq v\}.
\]
Here $v$ denotes the profile on $I\setminus\{i\}$. Keep letters with $D_\lambda\ne\varnothing$. Each $D_\lambda$ is a down-set, closed under restriction. At a proper world $x$ the fibre of primitive descriptions and its endpoint map are
\[
 \W_x=\coprod_{r_\lambda\subseteq x}D_\lambda,\qquad p_x(\lambda,u)=u .
\]
Within a summand the order is inclusion of endpoints. Descriptions in different summands are incomparable. A description is \emph{full} if its endpoint names every opponent of its observer. Transport along a proper inclusion keeps $(\lambda,u)$ fixed. At $1$ put $\W_1=\W(T)$ and $p_1=\id_{\W(T)}$. Transport from $x$ to $1$ is $p_x$.
\end{definition}

At $[A,x]$ in Section~\ref{sub:forecast}, the two full descriptions have the same letter $(A,x,H)$ and different endpoints $[B,b]$ and $[B,c]$. Forgetting Bob's type gives their common restriction with empty endpoint. Alice is still certain of $H$ there, but this restriction no longer identifies Bob's forecast.

\Needspace{7\baselineskip}
\subsection{Viewpoints and transport}\label{sub:tower}

A larger profile makes additional observers available. It leaves the endpoints of existing descriptions unchanged. To express this property independently of the type coordinates, we record each fibre together with its endpoint map.

Fix a Grothendieck universe for the individual bases and fibres. The categories of models, presentations and extensions are locally small in that universe and are formed in a larger one. In the strict slice $\Cat/\W$ an arrow from $p:C\to\W$ to $p':C'\to\W$ is a functor $H:C\to C'$ with $p'H=p$.

\Needspace{4\baselineskip}
\begin{definition}[Viewpoint category]\label{def:viewpoint}
A \emph{viewpoint category} consists of a category $\W$ with a chosen terminal object $1$ and a faithful functor
\[
 \tag{F} F:\W\longrightarrow\Cat/\W,\qquad F(x)=(p_x:\W_x\to\W),\qquad F(1)=\id_\W .
\]
Each endpoint functor satisfies the following condition.
\[
 \tag{L} p_x\text{ preserves all existing limits of nonempty small diagrams.}
\]
The objects $x$ of $\W$ are \emph{worlds}, the objects $a$ of $\W_x$ are \emph{descriptions at $x$}, and $p_xa$ is the \emph{endpoint} of $a$. A \emph{translation} $f:x\to x'$ induces the \emph{transport} $F(f):\W_x\to\W_{x'}$.
\end{definition}

For $f:x\to x'$ and the unique arrow $!_x:x\to1$, the slice equations give $p_{x'}F(f)=p_x$ and $F(!_x)=p_x$. Thus transport preserves endpoints, and every endpoint is expressed in the common base $\W$.

\Needspace{4\baselineskip}
\begin{definition}[Map of viewpoint categories]\label{def:viewmap}
A map $(Q,\Phi):(\W,F)\to(\W',F')$ consists of a functor $Q:\W\to\W'$ with $Q1=1'$ and a family $\Phi_x:\W_x\to\W'_{Qx}$ satisfying
\[
 \Phi_1=Q,\qquad p'_{Qx}\Phi_x=Qp_x,\qquad
 \Phi_{x'}F(f)=F'(Qf)\Phi_x\quad(f:x\to x').
\]
\end{definition}

\Needspace{4\baselineskip}
\begin{proposition}[Supported fibres]\label{prop:rep}
The construction of Definition~\ref{def:step} is a viewpoint category. For $a=[i,t]$ let $M_a$ be the full descriptions at $a$. The map
\[
 k_a:M_a\longrightarrow X_i,\qquad ((i,t,\theta),v)\longmapsto(\theta,v)
\]
is a bijection onto $\supp\beta_i(t)$. For $j\ne i$, the singleton $[j,b]$ occurs as an endpoint at $a$ exactly when $b$ belongs to the support of the $j$-marginal of $\beta_i(t)$.
\end{proposition}
\begin{proof}
Transport is functorial, and faithfulness follows because the base is a poset. Any nonempty diagram with a lower bound in a proper fibre lies in one summand. Its meet is the intersection of its endpoint profiles with the letter held fixed,
\[
 \bigwedge_s(\lambda,u_s)=(\lambda,\bigcap_s u_s),\qquad
 p_x\big(\bigwedge_s(\lambda,u_s)\big)=\bigcap_s u_s=\bigwedge_s p_x(\lambda,u_s).
\]
This proves \textup{(L)} at proper worlds. At $1$ the endpoint functor is the identity. Full endpoints at $\theta$ are precisely the supported tuples at $\theta$. Projecting onto $T_j$ and applying Lemma~\ref{lem:support} proves the last assertion.
\end{proof}

\Needspace{4\baselineskip}
\begin{lemma}[Transport of primitives under a type morphism]\label{lem:primitive-map}
For a type morphism $q$, define $Q1=1$, $Q(J,t_J)=(J,(q_jt_j)_{j\in J})$ and
\[
 \Phi_x((i,t,\theta),u)=((i,q_it,\theta),Qu)\quad(x\ne1),\qquad \Phi_1=Q.
\]
These formulas define a map of viewpoint categories.
\end{lemma}
\begin{proof}
Equation~\eqref{eq:typemorphism} and Lemma~\ref{lem:support} give
$g_i(\supp\beta_i(t))=\supp\beta'_i(q_it)$. Hence $Qu$ is an admissible endpoint. Coordinatewise application of $q$ commutes with restriction and inclusion of summands.
\end{proof}

\Needspace{7\baselineskip}
\subsection{Expectations on full descriptions}\label{sub:onestep}

An endpoint records the opponents' types that a description names. Two full descriptions with the same endpoint can assign different states of nature. A claim about nature therefore has to be evaluated on labelled descriptions.

\Needspace{4\baselineskip}
\begin{proposition}[The law on full descriptions]\label{prop:markedfibre}
For $a=[i,t]$ give $M_a$ the topology induced by $k_a$ and write $\widetilde k_a$ for $k_a$ with codomain $S_a=k_a(M_a)$. The unique law on $M_a$ that pushes forward to $\beta_i(t)$ and its expectation are
\[
 \mu_a=(\widetilde k_a^{-1})_*(\beta_i(t)|_{S_a}),\qquad
 \E_a(v)=\int_{M_a}v\,d\mu_a\quad(v\in C(M_a)).
\]
The support of $\mu_a$ is $M_a$. The law of the endpoint in opponent coordinates is $(\mathrm{pr}_{-i})_*\beta_i(t)$, where $\mathrm{pr}_{-i}(\theta,v)=v$.
\end{proposition}
\begin{proof}
The restriction of $\beta_i(t)$ to $S_a$ has mass one and full support there. Pulling it back by the homeomorphism $\widetilde k_a$ proves existence, uniqueness and full support. The endpoint map in these coordinates is $\mathrm{pr}_{-i}k_a$.
\end{proof}

\Needspace{4\baselineskip}
\begin{example}[What support determines]\label{ex:noexpect}
With two players, one type each and two possible states $H,L$, the same primitive descriptions at Alice's type $a$ admit all expectations
\[
 \E_a^{\eta}(v)=\eta\,v(H)+(1-\eta)v(L),\qquad 0<\eta<1 .
\]
Fix Bob's law. The models at $\eta=1/3$ and $\eta=2/3$ are nonisomorphic, since every type map is forced and nature is fixed. At $\eta=1$ the description labelled $L$ disappears from the support. Both the values of claims and strict positivity on the specified support will matter in reconstruction.
\end{example}

\Needspace{7\baselineskip}
\subsection{Recognition of the primitive presentation}\label{sub:recognition}

We now specify the data that identify the primitive presentation of a model. The first three conditions describe the profiles, their fibres and the action of transport. The fourth records the laws through their continuous claims.

\Needspace{4\baselineskip}
\begin{definition}[Marked profile presentation]\label{def:presentation}
A \emph{marked profile presentation} for $I,\Theta$ is a viewpoint category with the following markings and properties.
\begin{enumerate}
\item \emph{Profiles.} The base is a poset with an order-preserving named-set map $\operatorname{dom}:\W\setminus\{1\}\to 2^I$. Put $P_J=\operatorname{dom}^{-1}(J)$ and $P_i=P_{\{i\}}$. Each $x\in P_J$ has a unique restriction $x|_K\le x$ in $P_K$ for $K\subseteq J$. Write $x_i=x|_{\{i\}}$. Each $P_i$ is a nonempty compact metric space, and
\[
 \rho_J:P_J\longrightarrow\prod_{i\in J}P_i,\qquad x\longmapsto(x_i)_{i\in J},
\]
is a bijection for every $J$, including $J=\varnothing$. Give $P_J$ the product topology in these coordinates.
\item \emph{Singleton fibres.} For $a\in P_i$, $\W_a$ is a poset with a nature label $n_a:\operatorname{Ob}\W_a\to\Theta$ constant along arrows. The map $d\mapsto(n_a(d),p_ad)$ is an order embedding onto a down-set in
\[
 \coprod_{\theta\in\Theta}\{\theta\}\times
 \{u\ne1:\operatorname{dom}(u)\subseteq I\setminus\{i\}\},
\]
ordered by inclusion within each label. Every description extends to a full one, whose endpoint names $I\setminus\{i\}$. On the set $M_a$ of full descriptions the map
\[
 k_a:M_a\longrightarrow X_i=\Theta\times\prod_{j\ne i}P_j,\qquad
 k_a(d)=(n_a(d),((p_ad)_j)_{j\ne i})
\]
has nonempty closed image. Give $M_a$ the topology induced by this injection.
\item \emph{Profile fibres.} For $x\in P_J$ and $\iota_{i,x}:x_i\to x$, transport induces an isomorphism over $\W$,
\[
 \coprod_{i\in J}\W_{x_i}\xrightarrow{\ \coprod F(\iota_{i,x})\ }\W_x .
\]
Thus the empty profile has empty primitive fibre. Each summand inherits its observer, labels and full descriptions from the corresponding singleton.
\item \emph{Expectations.} Each $a\in P_i$ carries a linear functional $\E_a:C(M_a)\to\R$ with
\[
 \E_a(1)=1,\qquad 0\le v,\ v\ne0\ \Longrightarrow\ \E_a(v)>0.
\]
For every $g\in C(X_i)$, $a\mapsto \E_a(g\circ k_a)$ is continuous.
\end{enumerate}
\end{definition}

In condition~1, for $x\in P_J$ and $y\in P_K$, $x\le y$ if and only if $J\subseteq K$ and $x=y|_J$. This follows from monotonicity of the named-set map and uniqueness of restriction. In coordinates the order is inclusion of partial assignments.

\Needspace{5\baselineskip}
\begin{definition}[Expectation structure]\label{def:expectation-structure}

On a presentation satisfying conditions~1--3 of Definition~\ref{def:presentation}, an \emph{expectation structure} is a family $\E=(\E_a)_{i\in I,\,a\in P_i}$ satisfying condition~4. When these primitive descriptions are marked inside an epistemic category, the same family supplies its expectation structure.
\end{definition}

The structure assigns one functional to each named type. It gives no independent weights to partial descriptions, histories or composites. For example, the value of a claim on a partial description is obtained by evaluating its pullback to a full description. To continue past that description we must also specify which of the named players supplies the next belief. Section~\ref{sec:continuation} derives the resulting expectations.

The extension requirement in condition~2 of Definition~\ref{def:presentation} is independent of downward closure. At a two-player singleton, take all restrictions of one full $H$-description and add just the pair $(L,\varnothing)$ at a second label. This is a down-set, but no supported full outcome can account for its $L$-description. Appendix~\ref{app:minimal} separates all four conditions.

In model coordinates we identify $t$ with $[i,t]$ and use the analogous identification on products. In particular, $X_i$ denotes the same outcome space in either set of coordinates.

\Needspace{4\baselineskip}
\begin{definition}[Marked morphism]\label{def:viewmor}
A morphism $(Q,\Phi):\AAA\to \AAA'$ is a viewpoint map preserving named sets and singleton nature labels, with continuous restrictions $q_i=Q|_{P_i}$. On full descriptions its restriction $\phi_a:M_a\to M'_{Qa}$ must satisfy
\begin{equation}\label{eq:testmap}
 \E_a(v\circ\phi_a)=\E'_{Qa}(v)\qquad(v\in C(M'_{Qa})).
\end{equation}
Write $\View_{I,\Theta}$ for the resulting category, with componentwise composition.
\end{definition}

Uniqueness of restrictions and preservation of endpoints give
\[
 Q(x)_i=q_i(x_i),\qquad k'_{Qa}\phi_a=(\id_\Theta\times q_{-i})k_a .
\]
The second identity ensures that $\phi_a$ is continuous. In fact, $\phi_a$ is onto. By~\eqref{eq:testmap} the representing law from Lemma~\ref{lem:riesz} pushes forward to the target law. The compact image carries that full-support probability and must be all of $M'_{Qa}$. This argument does not require the maps $q_i$ to be surjective.

\Needspace{4\baselineskip}
\begin{definition}[Primitive presentation of a model]\label{def:forward}
Write $\mathcal C(T)$ for the viewpoint category of Proposition~\ref{prop:rep}, marked by the named sets, singleton topologies, nature labels and expectations of Proposition~\ref{prop:markedfibre}. On type morphisms use Lemma~\ref{lem:primitive-map}.
\end{definition}

\Needspace{7\baselineskip}
\subsection{Reconstruction on primitives}\label{sub:recover}

\Needspace{4\baselineskip}
\begin{lemma}[Representation of the expectations]\label{lem:riesz}
For each singleton $a\in P_i$ of a marked profile presentation $\AAA$, there is a unique probability $\mu_a$ on $M_a$ representing $\E_a$. Setting $T_i=P_i$ and $\beta_i(a)=(k_a)_*\mu_a$ defines a compact metric model $\mathcal B(\AAA)$ with
\begin{equation}\label{eq:reconstruct}
 \int_{X_i}g\,d\beta_i(a)=\E_a(g\circ k_a)\quad(g\in C(X_i)),\qquad
 \supp\beta_i(a)=k_a(M_a).
\end{equation}
For finite $M_a$, the mass at $k_a(d)$ is $\E_a(\mathbf1_{\{d\}})$.
\end{lemma}
\begin{proof}
Since $M_a$ is compact, the Riesz representation theorem gives a unique representing measure~\cite[Theorem~2.14]{rudin}. Normalization gives mass one. Each nonempty relatively open $O\subseteq M_a$ contains the support of a nonzero continuous $v$ with $0\le v\le1$. Strict positivity gives $\mu_a(O)\ge \E_a(v)>0$. Thus $\supp\mu_a=M_a$, and Lemma~\ref{lem:support} gives the support in~\eqref{eq:reconstruct}. The integral identity follows by pushforward, and its right side is continuous in $a$ by condition~4. This proves weak continuity.
\end{proof}

\Needspace{4\baselineskip}
\begin{lemma}[Equivalence on primitives]\label{lem:first-trips}
The assignments $\mathcal C$ and $\mathcal B$ are functors, with $\mathcal B(Q,\Phi)_i=Q|_{P_i}$. There are natural isomorphisms
\[
 \eta_T:T\longrightarrow\mathcal B\mathcal C(T),\qquad
 \zeta_{\AAA}:\AAA\longrightarrow\mathcal C\mathcal B(\AAA).
\]
\end{lemma}
\begin{proof}
For $\mathcal C(T)$, coordinate decomposition gives condition~1. Restriction of supported outcomes and the disjoint union over observers give conditions~2 and~3. Full support and weak continuity give condition~4 by Proposition~\ref{prop:markedfibre}.

For a type morphism $q$, the map in Lemma~\ref{lem:primitive-map} satisfies $k'_{Qa}\phi_a=g_i k_a$. Therefore
\[
 (k'_{Qa})_*(\phi_a)_*\mu_a=(g_i)_*\beta_i(t)=\beta'_i(q_it)=(k'_{Qa})_*\mu'_{Qa}.
\]
Since $k'_{Qa}$ is a homeomorphism onto its image, $(\phi_a)_*\mu_a=\mu'_{Qa}$. This proves~\eqref{eq:testmap}. Conversely, a marked morphism satisfies, for $g\in C(X'_i)$,
\[
 \int g\,d\beta'_i(Qa)
 = \E'_{Qa}(g\circ k'_{Qa})
 = \E_a(g\circ g_i\circ k_a)
 = \int (g\circ g_i)\,d\beta_i(a).
\]
Equation~\eqref{eq:typemorphism} follows. Both assignments preserve identities and composition coordinatewise.

The map $\eta_{T,i}(t)=[i,t]$ is a homeomorphism and transports the beliefs by~\eqref{eq:reconstruct}. For $\zeta_{\AAA}$ use
\[
 Q1=1,\qquad Qx=(J,\rho_Jx),\qquad
 \Phi_a(d)=((i,a,n_a(d)),Qp_ad)\quad(a\in P_i).
\]
For $x\in P_J$, $y\in P_K$, uniqueness of restriction gives
\[
 x\le y\quad\Longleftrightarrow\quad J\subseteq K\ \text{and}\ x=y|_J
       \quad\Longleftrightarrow\quad Qx\subseteq Qy .
\]
At singletons,~\eqref{eq:reconstruct} identifies the full descriptions and their laws. Every primitive is a restriction of a full description. The order embedding in condition~2 therefore identifies the entire fibre. Extend these isomorphisms by the coproducts at proper profiles and by $Q$ at $1$. They commute with transport, which includes summands or takes endpoints. Both comparisons are natural because the coordinate formulas commute with type maps and preserve labels and endpoints.
\end{proof}

Thus $\mathcal C:\Har_{I,\Theta}\to\View_{I,\Theta}$ is an equivalence with inverse up to isomorphism $\mathcal B$. Its inputs on the presentation side already include the expectations. Section~\ref{sec:prices} asks when those expectations exist if only the supports and a few prices are known.

\Needspace{10\baselineskip}
\section{Composition in an epistemic category}\label{sec:worlds}

The construction so far represents what a player believes at a single type. To interpret what Alice believes about Bob's beliefs, start with a description $a$ at Alice's type, select a description $b$ at its endpoint, and interpret the pair back at the starting type. This section specifies how such interpretations compose. The sub-world property is the local condition that makes the interpretation coherent at every finite depth.

\Needspace{7\baselineskip}
\subsection{Steps, sources and endpoints}\label{sub:steps}

The category of steps records where a description is available and where it ends. These worlds need not be joined by a translation.
\Needspace{4\baselineskip}
\begin{definition}[Category of steps]\label{def:grot}
For a viewpoint category let $G=\int_{x\in\W}\W_x$ be its \emph{category of steps}, the covariant Grothendieck construction~\cite{loregian}. Its objects are $(x,a)$ with $a\in\W_x$. An arrow $(x,a)\to(x',a')$ consists of $f:x\to x'$ and $\alpha:F(f)a\to a'$. Composition, source $\sigma:G\to\W$ and endpoint $t:G\to\W$ are
\[
 (g,\gamma)(f,\alpha)=(gf,\gamma\circ F(g)\alpha),\qquad
 \begin{array}{ll}
 \sigma(x,a)=x,&\sigma(f,\alpha)=f,\\
 t(x,a)=p_xa,&t(f,\alpha)=p_{x'}\alpha .
 \end{array}
\]
The identity at $(x,a)$ is $(\id_x,\id_a)$.
\end{definition}

The projection $\sigma$ is the split opfibration classified by the underlying functor $x\mapsto\W_x$. Its chosen opcartesian arrows are $(f,\id)$, since an arrow over $gf$ factors uniquely through $(f,\id)$ by using its given second component over $g$. The functor $t$ sends each chosen lift to an identity. At source $1$ it is the identity of $\W$. These two properties express the strict slice and terminal conditions. The adjective \emph{epistemic} below refers to the interpretation of successive descriptions. No modal syntax or satisfaction relation is assumed.

\Needspace{7\baselineskip}
\subsection{Composition and the sub-world property}\label{sub:compose}

A history at $x$ consists of $a_1\in\W_x$, then $a_2\in\W_{p_xa_1}$, and so on. In particular $\mathsf{Hist}_2(x)=\int_{a\in\W_x}\W_{p_xa}$. An arrow from $(a,b)$ to $(a',b')$ is $(\alpha,\beta)$ where $\alpha:a\to a'$ and $\beta:F(p_x\alpha)b\to b'$. We construct histories of arbitrary finite length in Section~\ref{sub:history}.
Let $G^{(2)}=G\times_{t,\W,\sigma}G$. Objects are pairs of steps $(a,b)$ with $t(a)=\sigma(b)$, and arrows are pairs $(u,v)$ with $t(u)=\sigma(v)$. The fibre over the initial source $x$ is $\mathsf{Hist}_2(x)$.

\Needspace{4\baselineskip}
\begin{definition}[Irminsul category]\label{def:irminsul}
An \emph{Irminsul category} is a viewpoint category with functors $m:G^{(2)}\to G$ and $e:\W\to G$ for composition and local units. We write $m(a,b)$ in the order of the steps, first $a$ and then $b$. The following equalities hold on objects and arrows.
\[
 \tag{$m$}\sigma m=\sigma\mathrm{pr}_1,\qquad tm=t\mathrm{pr}_2,\qquad
 m(m(a,b),c)=m(a,m(b,c)).
\]
\[
 \tag{U}\sigma e=te=\id_\W,\qquad m(e\sigma,\id_G)=\id_G=m(\id_G,et).
\]
Write $e(x)=(x,e_x)$. At a fixed source, $m$ restricts to $m_x:\mathsf{Hist}_2(x)\to\W_x$. We call the passage from a history to its composite \emph{compaction}.
\end{definition}

A viewpoint map $(Q,\Phi)$ induces $G(Q,\Phi)$ by sending $(x,a)$ to $(Qx,\Phi_xa)$ and $(f,\alpha)$ over $f:x\to x'$ to $(Qf,\Phi_{x'}\alpha)$. It preserves units and composition strictly if
\[
 G(Q,\Phi)e=e'Q,\qquad G(Q,\Phi)m=m'G(Q,\Phi)^{(2)} .
\]

\Needspace{4\baselineskip}
\begin{lemma}[Prefix functors]\label{lem:prefix}
For $a\in\W_x$ with $y=p_xa$, compaction gives the \emph{prefix functor}
\begin{equation}\label{eq:localk}
 K_a=m_x(a,-):\W_y\to\W_x,\qquad p_xK_a=p_y,\qquad K_{e_x}=\id_{\W_x}.
\end{equation}
For $\alpha:a\to a'$ in $\W_x$ put $f=p_x\alpha:y\to y'$. There is a natural transformation
\begin{equation}\label{eq:localcompare}
 \gamma_\alpha:K_a\Longrightarrow K_{a'}F(f),\qquad
 \gamma_{\alpha,b}=m_x(\alpha,\id_{F(f)b}).
\end{equation}
For composable $\alpha,\alpha'$ and for $b\in\W_y$,
\[
 \gamma_{\id_a,b}=\id_{K_ab},\qquad
 \gamma_{\alpha'\alpha,b}=\gamma_{\alpha',F(f)b}\,\gamma_{\alpha,b}.
\]
\end{lemma}
\begin{proof}
For $\lambda:b\to c$ in $\W_y$ the following two factorizations agree in $\mathsf{Hist}_2(x)$,
\[
 (\id_{a'},F(f)\lambda)(\alpha,\id_{F(f)b})
   =(\alpha,F(f)\lambda)=(\alpha,\id_{F(f)c})(\id_a,\lambda).
\]
Applying the functor $m_x$ yields
$K_{a'}(F(f)\lambda)\gamma_{\alpha,b}
=\gamma_{\alpha,c}K_a(\lambda)$.
Composition of the arrows $(\alpha,\id)$ gives both comparison laws. The endpoint and left unit equations give~\eqref{eq:localk}. The right unit gives $K_a(e_y)=a$, including the corresponding identity on arrows.
\end{proof}

Equivalently, the Irminsul structure makes $\W\leftleftarrows G$ an internal category in $\Cat$ with object category $\W$, arrow category $G$, source $\sigma$ and target $t$. A prefix functor expresses a continuation at $y$ as a description at $x$.
\Needspace{4\baselineskip}
\begin{definition}[Sub-world property and epistemic category]\label{def:epistemic}
An Irminsul category has the \emph{sub-world property} when both conditions below hold at every $x$.
\begin{enumerate}
\item For every $a\in\W_x$, $K_a$ preserves all existing limits of nonempty small diagrams.
\item For every $\alpha:a\to a'$ in $\W_x$ and $b\in\W_{p_xa}$, the arrow $\gamma_{\alpha,b}$ is invertible.
\end{enumerate}
An \emph{epistemic category} is an Irminsul category with the sub-world property.
\end{definition}

Each component of $\gamma_\alpha$ is the image under $m_x$ of a chosen opcartesian lift of $\alpha$ in $\mathsf{Hist}_2(x)\to\W_x$. Associativity gives $K_aK_b=K_{m_x(a,b)}$. Example~\ref{ex:unit} shows why invertibility is a separate requirement.

\Needspace{4\baselineskip}
\begin{example}[A local unit with a noninvertible comparison]\label{ex:unit}
Take $\W=\{0<1\}$, $p_1=\id_\W$ and $\W_0=\{l<h\}$ with $p_0$ constant at $0$. Set $F(0\to1)=p_0$. At $0$ put $m_0(a,b)=\max(a,b)$ and $e_0=l$. At $1$ put $m_1(a,b)=p_ab$ and $e_1=1$. Maximum and endpoint projection are monotone, including on pairs transported from $0$ to $1$. They satisfy associativity and \textup{(U)}. The nonempty meet of copies of $0$ is $0$, giving \textup{(L)}. Each prefix preserves nonempty meets, since the fibres are finite chains and the prefix maps are monotone. For $\alpha:l\to h$,
\[
 p_0\alpha=\id_0,\qquad
 \gamma_{\alpha,l}:\max(l,l)=l\ \longrightarrow\ \max(h,l)=h.
\]
This Irminsul category fails the second sub-world condition.
\end{example}

\Needspace{7\baselineskip}
\subsection{Expansion at an endpoint}\label{sub:history}

In the running example, Alice can attribute type $c$ to Bob, who can in turn attribute type $x'$ to Alice. We can retain both descriptions and their shared endpoint, or we can compose them. Expansion constructs the history on which this choice is made.

\Needspace{4\baselineskip}
\begin{definition}[Expansion and histories]\label{def:hist}
For $q:C\to\W$, the \emph{expansion} of $C$ appends one step at each endpoint,
\begin{equation}\label{eq:expansion}
 \mathcal E(C)=C\times_{q,\W,\sigma}G
 \ \cong\ \int_{c\in C}\W_{q(c)},\qquad
 (c,a)\longmapsto p_{q(c)}a.
\end{equation}
An arrow $(c,a)\to(c',a')$ is a pair $(f,\alpha)$ with $f:c\to c'$ and $\alpha:F(qf)a\to a'$. Its endpoint is $p_{q(c')}\alpha$. Acting on the first coordinate by a functor over $\W$ makes $\mathcal E$ an endofunctor of $\Cat/\W$.

Starting with the one-object, one-arrow category $\mathbf1_x$ over $x$, define
\[
 \mathsf{Hist}_0(x)=\mathbf1_x,\qquad
 \mathsf{Hist}_{n+1}(x)=\mathcal E(\mathsf{Hist}_n(x)).
\]
Write $\varepsilon_n$ for the endpoint functor at level $n$. Deleting the last step gives $\pi_n(h,a)=h$. Deleting $r$ steps gives the prefix projection $\pi_{n,n+r}=\pi_n\cdots\pi_{n+r-1}$, with $\pi_{n,n}=\id$.
\end{definition}

\Needspace{4\baselineskip}
\begin{proposition}[Continuation at a fixed prefix]\label{prop:tower}
An $n$-step history is a string $x_0=x$, $a_s\in\W_{x_{s-1}}$, $x_s=p_{x_{s-1}}a_s$ for $1\le s\le n$. An arrow to a primed string consists of $f_0=\id_x$ and successive arrows
\[
 \alpha_s:F(f_{s-1})a_s\to a'_s,\qquad f_s=p_{x'_{s-1}}\alpha_s.
\]
For every prefix $h\in\mathsf{Hist}_m(x)$ there is an isomorphism over $\W$
\begin{equation}\label{eq:prefix}
 \pi_{m,m+r}^{-1}(h)\ \cong\ \mathsf{Hist}_r(\varepsilon_m h)\qquad(r\ge0).
\end{equation}
The left side is the strict fibre, with arrows projecting to $\id_h$. The isomorphism commutes with suffix truncation and with maps of viewpoint categories.
\end{proposition}
\begin{proof}
Iteration of~\eqref{eq:expansion} gives the strings and arrows. Deleting $h$ identifies an extension of $h$ with a history at $\varepsilon_m h$. On arrows the deleted components are identities in the strict fibre. Concatenation with $h$ and insertion of these identities give the inverse. Both operations commute with deleting a final step. A viewpoint map acts on each description at its source and preserves the endpoint equation, proving naturality.
\end{proof}

Figure~\ref{fig:tower} uses edges for descriptions. A pair of edges forming a path is a history, with its intermediate endpoint retained.
\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[>={Stealth[length=2.2mm]},font=\small]
  \node (x)  at (0,0)       {$x$};
  \node (y1) at (3.7,1.55)  {$y_1=p_xa_1$};
  \node (y2) at (3.7,-1.55) {$y_2=p_xa_2$};
  \node (z1) at (7.9,2.45)  {$p_{y_1}b_1$};
  \node (z2) at (7.9,0.65)  {$p_{y_1}b_2$};
  \draw[->] (x)  -- node[above,sloped,pos=0.5] {$a_1$} (y1);
  \draw[->] (x)  -- node[below,sloped,pos=0.5] {$a_2$} (y2);
  \draw[->] (y1) -- node[above,sloped,pos=0.5] {$b_1$} (z1);
  \draw[->] (y1) -- node[below,sloped,pos=0.5]       {$b_2$} (z2);
\end{tikzpicture}

\caption{The histories $(a_1,b_1)$ and $(a_1,b_2)$ have prefix $a_1$. The possible next descriptions after that prefix lie in $\W_{y_1}$. A history beginning with $a_2$ continues in $\W_{y_2}$.}
\label{fig:tower}
\end{figure}

\Needspace{7\baselineskip}
\subsection{Cognitive completeness at finite depth}\label{sub:iteration}

For a finite history $h$ at $x$ let $\comp_x(h)$ denote its composite. Write $h\cdot b$ for the history obtained by appending $b$. On objects,
\[
 \comp_x(\varnothing)=e_x,\qquad \comp_x(h\cdot b)=m_x(\comp_x(h),b).
\]
The same recursion using $e$ and $m$ defines the functor on arrows. In particular $p_x\comp_x=\varepsilon_n$ on length-$n$ histories.

\Needspace{4\baselineskip}
\begin{definition}[Cognitive completeness]\label{def:cognitive}

An Irminsul category is \emph{cognitively complete} if for every finite history $h$ at $x$ ending at $y$, including the empty history, the continuations are identified by~\eqref{eq:prefix} and their interpretation is given by functors $K_h:\W_y\to\W_x$ satisfying

\[
 K_{\varnothing}=\id_{\W_x},\qquad K_{h\cdot b}=K_hK_b,\qquad
 p_xK_h=p_y,\qquad K_h(e_y)=\comp_x(h).
\]
Here $K_b$ on the right is the one-step prefix functor. Each $K_h$ must preserve existing nonempty limits. For every arrow $u:h\to h'$ the comparison induced by compaction must be a natural isomorphism $K_h\Rightarrow K_{h'}F(\varepsilon_n u)$ satisfying the identity and composition laws of Lemma~\ref{lem:prefix}.
\end{definition}

\Needspace{4\baselineskip}
\begin{proposition}[Interpretation at finite depth]\label{prop:cognitive}

An Irminsul category is epistemic if and only if it is cognitively complete. For $h=(a_1,\ldots,a_n)$ ending at $y$ and a suffix $s$ at $y$,
\begin{equation}\label{eq:cognitive}
 K_h=K_{\comp_x(h)}=K_{a_1}\cdots K_{a_n},\qquad
 \comp_x(h\cdot s)=K_h(\comp_y(s)).
\end{equation}
\end{proposition}
\begin{proof}
The unit identities give $K_{e_x}=\id$ and $K_a(e_y)=a$ for $p_xa=y$. Associativity gives the functor identity $K_aK_b=K_{m_x(a,b)}$. Induction proves~\eqref{eq:cognitive}. The comparison for $u$ is $\gamma_{\comp_x(u)}$, since $p_x\comp_x(u)=\varepsilon_n u$. The sub-world property gives invertibility and limit preservation, and Lemma~\ref{lem:prefix} gives coherence. Proposition~\ref{prop:tower} identifies the continuations. Conversely the conditions at length one are exactly those of Definition~\ref{def:epistemic}.
\end{proof}

Thus cognitive completeness is a property of the epistemic category. Given the local composition and units, no extra choice of interpretation is required at depth $n$.

Appendix~\ref{app:structure} develops the structure inherited at an endpoint and the adjunction for expansion. The representation theorem below uses the finite-depth result just proved.

\Needspace{10\baselineskip}
\section{The correspondence with marked epistemic categories}\label{sec:repr}

We now complete the passage from a Harsanyi model to an epistemic category. At $[i,t]$ a primitive can name only opponents, so it cannot supply a unit. We adjoin units and composites, retaining the expectation structure on the primitives. The issue is which intermediate coordinates a composite must remember. Section~\ref{sub:correspondence} gives the resulting equivalence and specifies its scope.

\Needspace{7\baselineskip}
\subsection{Why restriction of an endpoint must be unique}\label{sub:criterion}

Suppose Alice describes Bob and Carol, then continues with Bob. She could first forget Carol and make the same continuation from Bob's singleton. For the two procedures to give the same composite, the proof below uses a precise fact. Two comparable descriptions with the same endpoint must coincide. The next criterion derives this fact and the existence of all restrictions from the sub-world property and the restrictions of units. It is used in Lemma~\ref{lem:complete} and in the composition step of Theorem~\ref{thm:free}.

When $\W$ and its fibres are posets, an endpoint functor is a \emph{discrete fibration} if for each description $a$ and each $u\le p_xa$ there is exactly one $d\le a$ over $u$. Write $a|_u$ for this restriction. Uniqueness implies $(a|_u)|_v=a|_v$ for $v\le u$. We can test this property on the units if we know the sub-world property.

\Needspace{6\baselineskip}
\begin{theorem}[Endpoint restrictions]\label{thm:df}
Let an Irminsul category have a poset as base and posets as fibres. The following are equivalent.
\begin{enumerate}
\item Every $p_x$ is a discrete fibration.
\item The category is epistemic, and $p_x$ maps $\{d:d\le e_x\}$ isomorphically onto $\{u:u\le x\}$ at every $x$.
\end{enumerate}
In these conditions every comparison is an identity. Writing $c_{y,u}=e_y|_u$, one has $a|_u=K_a(c_{p_xa,u})$.
\end{theorem}
\begin{proof}
Assume the first condition. Two comparable descriptions over the same endpoint are equal. This applies to both ends of each comparison by the slice identities. Restricting $e_x$ gives the unit condition, including its order, by uniqueness of iterated restrictions.

Let $b$ be the meet of a nonempty diagram $(b_j)$ in $\W_y$ and let $p_xa=y$. For any lower bound $d$ of the $K_ab_j$, condition \textup{(L)} gives
\[
 u=p_xd\le\bigwedge_j p_yb_j=p_yb=p_xK_ab .
\]
The restriction $(K_ab)|_u$ and $d$ are both below $K_ab_j$ over $u$ for any chosen $j$. Hence they coincide. This proves that $K_ab$ is the meet. The formula for $a|_u$ follows since $K_a(c_{y,u})\le K_a(e_y)=a$.

Conversely, let $c_{y,u}$ be the given unit restriction. The unit arrow over $f:u\le y$ gives $F(f)e_u\le e_y$, hence $F(f)e_u=c_{y,u}$. The description $K_a(c_{y,u})$ lies below $a$ over $u$. For any $d\le a$ over $u$, the comparison for $d\le a$ evaluated at $e_u$ is an isomorphism
\[
 d=K_d(e_u)\ \xrightarrow{\ \sim\ }\ K_a(F(f)e_u)=K_a(c_{y,u}).
\]
Antisymmetry gives uniqueness.
\end{proof}

\Needspace{7\baselineskip}
\subsection{Which extensions are allowed?}\label{sub:wordrecogn}

\Needspace{4\baselineskip}
\begin{definition}[Marked extensions]\label{def:ext}
An object $P$ of $\Ext$ is an Irminsul category on a profile base with the following properties.
\begin{enumerate}
\item At proper worlds the fibres are posets, all endpoints are proper, and the endpoint functors are discrete fibrations.
\item At each proper world a full subcategory is marked as primitive. Transport along proper inclusions preserves primitives. Together with the terminal fibre, the markings and the expectations, these subcategories form a marked profile presentation $\Dpr P$.
\end{enumerate}
Morphisms are viewpoint maps preserving $e,m$ strictly and restricting to marked primitive morphisms. Restriction defines $\Dpr:\Ext\to\View$.
\end{definition}

Theorem~\ref{thm:df} applies since $p_1=\id_\W$. Thus every object of $\Ext$ is epistemic. Equivalently one may require the sub-world property and unique, order-preserving restrictions of the units in place of the discrete fibration condition. We impose no generation or uniqueness condition on composites.

\Needspace{7\baselineskip}
\subsection{Word completion}\label{sub:gap}

A history can name several players at an intermediate endpoint. For the next letter only the singleton of its observer is needed. Fix a primitive presentation $\AAA$.

\Needspace{4\baselineskip}
\begin{definition}[Admissible words]\label{def:admissible}
For $a\in P_i$ and $\lambda=(i,a,\theta)$ put $r_\lambda=a$ and
\[
 D_\lambda=\{p_ad:d\in\W_a,\ n_a(d)=\theta\}.
\]
Retain letters with $D_\lambda\ne\varnothing$. For $r_\lambda\le x$ and $u\in D_\lambda$ write $d^x_{\lambda,u}$ for the unique primitive in the $i$-summand with that label and endpoint. A word $w$ is a finite string of retained letters, with empty word $\eps$. At a proper world $x$ a pair $(w,u)$ with $u$ proper is \emph{admissible} under the following conditions.
\begin{equation}\label{eq:words}
\begin{array}{ll}
 w=\eps &
 u\le x,\\[3pt]
 w=\lambda_1\cdots\lambda_n,\quad n\ge1 &
 \begin{cases}
 r_{\lambda_1}\le x,\qquad u\in D_{\lambda_n},\\
 r_{\lambda_{s+1}}\in D_{\lambda_s}\quad(1\le s<n).
 \end{cases}
\end{array}
\end{equation}
\end{definition}

\Needspace{4\baselineskip}
\begin{definition}[Word completion]\label{def:completion}
The \emph{word completion} $\mathcal L(\AAA)$ has the same base as $\AAA$. At a proper $x$, its descriptions are the admissible pairs of~\eqref{eq:words}, with
\[
 p_x(w,u)=u,\qquad (w,u)\le(v,z)\ \Longleftrightarrow\ w=v\text{ and }u\le z.
\]
Transport along proper inclusions fixes the pair. Transport to $1$ takes its endpoint. At proper worlds set
\begin{equation}\label{eq:concat}
 e_x=(\eps,x),\qquad m_x((w,y),(v,z))=(wv,z).
\end{equation}
At $1$ set $p_1=\id_\W$, $e_1=1$ and $m_1(y,b)=p_yb$. Mark the one-letter descriptions as primitive, with their original expectations under the identification $d^x_{\lambda,u}\leftrightarrow(\lambda,u)$.
\end{definition}

For instance, Alice at $x$ can describe $(H,c)$. Bob at $c$ can describe $(T,x')$. Concatenation yields
\[
 \big((A,x,H)(B,c,T),[A,x']\big).
\]
The first letter gives Alice's state label, and the second gives Bob's. The final endpoint records the type Bob attributes to Alice. The two state labels can differ because the two letters record different players' beliefs.

\Needspace{4\baselineskip}
\begin{lemma}[Completion]\label{lem:complete}
The word completion belongs to $\Ext$ and is epistemic, with identity comparisons. The identification $\Dpr\mathcal L(\AAA)\cong \AAA$ preserves all markings.
\end{lemma}
\begin{proof}
Suppose $w$ ends in $\lambda$ and $v$ begins with $\kappa$. The only new adjacency in $wv$ is admissible because
\[
 r_\kappa\le y\in D_\lambda\quad\Longrightarrow\quad r_\kappa\in D_\lambda.
\]
If $w=\eps$, use $y\le x$. If $v=\eps$, use $z\le y$ and downward closure. Arrows between pairs at proper sources preserve both words and increase the final endpoint, so composition is monotone. For a translation into $1$ the required inequality is precisely the inequality of final endpoints.

Over $x\le x'$ the unit arrow has fibre component $(\eps,x)\le(\eps,x')$ for proper $x'$ and $x\le1$ for $x'=1$. Concatenation is associative with unit $\eps$, and at $1$ every composite is its final endpoint. The categories are posets, so the functor equations follow.
In each proper fibre, a nonempty diagram with a lower bound has a common word. Its meet keeps this word and intersects the endpoint profiles, giving \textup{(L)}. Restriction of $(w,y)$ to $u\le y$ gives precisely $(w,u)$, so the endpoint projection is a discrete fibration. Theorem~\ref{thm:df} and the identification of one-letter descriptions finish the proof.
\end{proof}

\Needspace{7\baselineskip}
\subsection{The universal property of word completion}\label{sub:universal}

\Needspace{6\baselineskip}
\begin{theorem}[Free extension]\label{thm:free}
Word completion is a fully faithful left adjoint to primitive restriction. More precisely, for every marked profile presentation $\AAA$ and every $P\in\Ext$, restriction to the one-letter descriptions induces a natural bijection
\begin{equation}\label{eq:adj}
 \operatorname{Hom}_{\Ext}(\mathcal L \AAA,P)
 \ \cong\ \operatorname{Hom}_{\View}(\AAA,\Dpr P).
\end{equation}
In particular the target may contain additional descriptions or may identify composites of different words.
\end{theorem}

\begin{proof}
Fix a primitive map $q=(Q,\Phi):\AAA\to\Dpr P$. We use $F,m,e$ for the structure of $P$ in this proof. A word at $x$ has a canonical representative as a history in the source. For $w=\lambda_1\cdots\lambda_n$ with $n>0$, set $x_0=x$, $x_n=u$ and $x_s=r_{\lambda_{s+1}}$ for $1\le s<n$. Define
\begin{equation}\label{eq:evaluation}
 \begin{aligned}
 N^q_x(\eps,u)&=e_{Qx}|_{Qu},\\
 N^q_x(w,u)&=m_{Qx}\big(\Phi_{x_0}d^{x_0}_{\lambda_1,x_1},\ldots,
                      \Phi_{x_{n-1}}d^{x_{n-1}}_{\lambda_n,x_n}\big).
 \end{aligned}
\end{equation}
A single entry stands for itself. The endpoints of the entries are $Qx_s$, so composition is defined. At $1$ take $Q$. The endpoint of $N^q_x(w,u)$ is $Qu$. Decreasing $u$ decreases only the final entry, or restricts a unit. Thus $N^q_x$ is monotone.

\emph{Transport.} For a proper inclusion $f:x\le x'$, the unit arrow gives $F(Qf)e_{Qx}\le e_{Qx'}$. Hence transport takes $e_{Qx}|_{Qu}$ to $e_{Qx'}|_{Qu}$. For a nonempty word, transport of the first entry gives the first entry at $x'$ by naturality of $\Phi$. The remaining entries are unchanged. Applying the functor $m$ successively to these arrows gives
\[
 F(Qf)N^q_x(w,u)\le N^q_{x'}(w,u).
\]
Both sides lie over $Qu$, hence are equal. Indeed, whenever $d\le d'$ in a target fibre and both have endpoint $u'$, each is a restriction of $d'$ to $u'$. Uniqueness of restriction gives $d=d'$. Transport to $1$ follows from the endpoint equation.

\emph{Composition.} Suppress the superscript $q$. We claim
\begin{equation}\label{eq:extendprod}
 m_{Qx}\big(N_x(w,y),N_y(v,z)\big)=N_x(wv,z).
\end{equation}
If $v=\eps$, the left side is the restriction of $N_x(w,y)$ to $Qz$ by Theorem~\ref{thm:df}. Monotonicity makes $N_x(w,z)$ that same restriction. If $w=\eps$, compare the first entry $e_{Qx}|_{Qy}$ with $e_{Qx}$ and transport the second along $Qy\le Qx$. This bounds the left side above by $N_x(v,z)$ over the same endpoint, giving equality.

If both words are nonempty, let $r$ be the first source singleton of $v$. Admissibility gives $r\le y$. Thus $N_x(w,r)\le N_x(w,y)$, and transport gives $F(Qr\le Qy)N_r(v,z)=N_y(v,z)$. Applying $m$ to this comparison of composable pairs yields
\[
 m_{Qx}\big(N_x(w,r),N_r(v,z)\big)
 \le m_{Qx}\big(N_x(w,y),N_y(v,z)\big).
\]
The smaller expression is $N_x(wv,z)$ by associativity and~\eqref{eq:evaluation}. Both have endpoint $Qz$, so uniqueness of restriction turns the inequality into equality. This proves~\eqref{eq:extendprod}. At $1$ composition is forced by $p_1=\id_\W$. All the categories of steps here are posets, so the equations on objects also hold on arrows.

\emph{Uniqueness.} A strict extension must preserve the unit and the order, so every empty word has the prescribed image. Each nonempty word is the composite of the indicated primitives in $\mathcal L \AAA$. This forces~\eqref{eq:evaluation} for any extension. The bijection is natural in $P$ by composition. In the source variable we lift each primitive map to the unique extension into the completed codomain. Uniqueness gives the functor laws and naturality in that variable. In a word target, after identifying $a$ with its singleton profile, the extension acts letter by letter,
\[
 (w,u)\longmapsto(\widehat q w,Qu),\qquad
 \widehat q(i,a,\theta)=(i,Qa,\theta).
\]
The unit of the adjunction identifies $\AAA$ with the one-letter presentation $\Dpr\mathcal L \AAA$. Since it is invertible, $\mathcal L$ is fully faithful.
\end{proof}

\Needspace{4\baselineskip}
\begin{corollary}[Recognition by normal forms]\label{cor:normal}
Let $\nu_P:\mathcal L\Dpr P\to P$, with components $N_x$, evaluate words by~\eqref{eq:evaluation} for the identity primitive map. The following are equivalent for $P\in\Ext$.
\begin{enumerate}
\item $P$ is isomorphic, with markings, to a word completion.
\item The counit $\nu_P$ is invertible.
\item At every proper world each description is the value of exactly one admissible pair $(w,u)$.
\end{enumerate}
In this case the order is forced. Two normal forms are comparable in the indicated direction precisely when their words are equal and their endpoints are ordered in that direction.
\end{corollary}
\begin{proof}

On a free completion evaluation is concatenation and is invertible. Naturality gives the same conclusion for isomorphic presentations. Invertible evaluation gives unique expressions. Conversely, if evaluation is bijective and $N_x(w,u)\le N_x(v,z)$, then $u\le z$. Unique restriction gives $N_x(w,u)=N_x(v,u)$ and injectivity gives $w=v$. Thus evaluation reflects order, and its inverse preserves all the structure.
\end{proof}

\Needspace{7\baselineskip}
\subsection{The two-way correspondence on models and maps}\label{sub:correspondence}

An epistemic category can contain more descriptions than the ones obtained by composing its marked primitives. It may also identify different composites. The normal form condition separates the categories that retain exactly the model's marked data and their free composites.

\Needspace{4\baselineskip}
\begin{definition}[Marked word presentations]\label{def:wordpresentation}
Let $\Word$ be the full subcategory of $\Ext$ satisfying Corollary~\ref{cor:normal}. Its objects are the \emph{marked word presentations}. Each retains the marked profiles and expectation structure of its primitives.
\end{definition}

Here $\mathcal C$ constructs the marked primitive descriptions and $\mathcal L$ forms words. In the reverse direction $\Dpr$ restricts to the marked primitives and $\mathcal B$ recovers the type laws. The two functors between the ends of this construction are therefore
\[
 \mathcal H=\mathcal L\mathcal C,\qquad
 \mathcal R_E=\mathcal B\Dpr.
\]
Thus recovering a model from $P$ uses only the markings of Definition~\ref{def:presentation}. Recovering $P$ from that model also uses the extension structure of Definition~\ref{def:ext} and uniqueness of word forms.

\Needspace{7\baselineskip}
\begin{theorem}[Harsanyi models and marked epistemic categories]\label{thm:correspondence}
For fixed $I,\Theta$ as in Definition~\ref{def:harsanyi}, each pair of functors below gives an equivalence of categories,
\begin{equation}\label{eq:equivalences}
 \Har_{I,\Theta}
 \ \underset{\mathcal B}{\overset{\mathcal C}{\rightleftarrows}}\
 \View_{I,\Theta}
 \ \underset{\Dpr}{\overset{\mathcal L}{\rightleftarrows}}\
 \Word(I,\Theta).
\end{equation}
Explicitly, for a model $T$ and a marked word presentation $P$,
\[
 \mathcal R_E\mathcal H(T)\cong T,\qquad
 \mathcal H\mathcal R_E(P)\cong P,\qquad
 (\mathcal R_E P)_i=P_i,\quad \beta_i(a)=(k_a)_*\mu_a .
\]
The law $\mu_a$ represents $\E_a$. A type morphism is equivalent to a marked morphism of the completions. The corresponding model of $P$ is unique up to type isomorphism. On the larger target $\Ext$, the functor $\mathcal H:\Har\to\Ext$ is fully faithful with right adjoint $\mathcal R_E$, and its essential image is coreflective.
\end{theorem}
\begin{proof}
Starting with $T$, the singleton identification $t\mapsto[i,t]$ in Lemma~\ref{lem:first-trips} is a type isomorphism because pushing the representing law forward by $k_{[i,t]}$ gives $\beta_i(t)$. Starting with $P$, the same lemma identifies $\mathcal C\mathcal B\Dpr P$ with $\Dpr P$. Applying $\mathcal L$ and evaluating by Corollary~\ref{cor:normal} returns $P$. Both identifications are natural.

More generally, for $P\in\Ext$, Theorem~\ref{thm:free} and Lemma~\ref{lem:first-trips} give
\[
 \operatorname{Hom}_{\Ext}(\mathcal H T,P)
 \cong\operatorname{Hom}_{\View}(\mathcal C T,\Dpr P)
 \cong\operatorname{Hom}_{\Har}(T,\mathcal R_E P).
\]
The unit is the singleton identification. The counit is evaluation after recovering the primitives. Corollary~\ref{cor:normal} says exactly when it is invertible. This proves full faithfulness. With codomain restricted to $\Word$, the functor $P\mapsto\mathcal L\Dpr P$ is right adjoint to the inclusion $\Word\hookrightarrow\Ext$. As an endofunctor on $\Ext$, $\mathcal L\Dpr$ carries the associated comonad structure.

Explicitly, let $M:\mathcal H(T)\to\mathcal H(T')$ be any marked morphism. Its base on singletons gives continuous $q_i$. Restrictions force its base on all profiles. On each primitive the observer, nature label and image endpoint force the image description by condition~2 of Definition~\ref{def:presentation}. Testing preserved expectations on $g\circ k'_{Qa}$ as in Lemma~\ref{lem:first-trips} yields~\eqref{eq:typemorphism}. Conversely that equation gives the marked primitive map of Lemma~\ref{lem:primitive-map}. The uniqueness in Theorem~\ref{thm:free} forces $M$ to be its letterwise extension. This proves both directions of the morphism correspondence.
\end{proof}

The counit need not be onto in $\Ext$. If each letter has a red and a blue copy and only the red primitives are marked, evaluation misses every word containing blue. Appendix~\ref{app:minimal} checks the axioms.

\Needspace{10\baselineskip}
\section{Evaluating nested beliefs}\label{sec:continuation}

What number does Alice expect Bob to report? At $x$, Alice gives probability $1/2$ to $b$ and $1/2$ to $c$. Bob's forecast of $H$ is $1$ at $b$ and $1/2$ at $c$. Thus the answer is
\[
 \E_{[A,x]}\!\left[d\mapsto \E_{b(d)}(\mathbf1_{\{H\}})\right]
   =\tfrac12\cdot1+\tfrac12\cdot\tfrac12=\tfrac34 ,
\]
where $b(d)$ is the singleton naming Bob in the endpoint of $d$ and the indicator tests Bob's state label. This is an iterated expectation. It need not be Alice's probability of $H$, which is one. We now derive the rule for any finite sequence of observers.

\Needspace{7\baselineskip}
\subsection{The law of the next description}\label{sub:kernel}

For the extension argument alone, standard Borel spaces and measurable belief kernels suffice. We work on candidate outcomes so that this argument uses no topological support condition.

\Needspace{4\baselineskip}
\begin{definition}[Probability kernel and section]
A \emph{standard Borel space} is a measurable space isomorphic to a Borel subset of a Polish space. A \emph{probability kernel} $\kappa:X\rightsquigarrow Y$ assigns a law $\kappa(x,\cdot)$ to each $x$, with $x\mapsto \kappa(x,B)$ measurable for every measurable $B$. A measurable map $f$ defines the kernel $x\mapsto\delta_{f(x)}$, where $\delta_y$ is the point mass at $y$. Composition and action on a measure $\mu$ are
\[
 (\lambda\circ\kappa)(x,B)=\int_Y \lambda(y,B)\kappa(x,dy),\qquad
 (\kappa_*\mu)(B)=\int_X \kappa(x,B)\mu(dx).
\]
A \emph{section} of a measurable map $d:\mathcal X\to \mathcal T$ by probability kernels is a kernel $s:\mathcal T\rightsquigarrow \mathcal X$ with $d\circ s=\id_{\mathcal T}$ in this category~\cite{fritz}.
\end{definition}

\Needspace{6\baselineskip}
\begin{theorem}[Law of an extension]\label{thm:section}
Let the players' type spaces and $\Theta$ be standard Borel. Define the labelled types, candidate outcomes and source map by
\[
 \mathcal T=\coprod_i T_i,\qquad \mathcal X=\coprod_i T_i\times\Theta\times T_{-i},\qquad
 d(i,t,\theta,v)=(i,t).
\]
Families of belief kernels $\beta_i:T_i\rightsquigarrow\Theta\times T_{-i}$ correspond bijectively to sections $s$ of $d$. Let $U$ be a standard Borel history space with a measurable \emph{active type} $\tau:U\to \mathcal T$. Put
\[
 U'=\{(a,z):\tau(a)=d(z)\},\qquad \pi(a,z)=a,\qquad b(a,z)=z .
\]
There is a unique kernel $s_U:U\rightsquigarrow U'$ satisfying
\begin{equation}\label{eq:section}
 \pi\circ s_U=\id_U,\qquad b\circ s_U=s\circ\tau .
\end{equation}
\end{theorem}
\begin{proof}
Write $\iota_{i,t}(\theta,v)=(i,t,\theta,v)$. The mutually inverse formulas are
\[
 s(i,t)=(\iota_{i,t})_*\beta_i(t),\qquad
 \beta_i(t)=(\iota_{i,t}^{-1})_*\big(s(i,t)|_{d^{-1}(i,t)}\big).
\]
Indeed $d_*s(i,t)=\delta_{(i,t)}$. For $a\in U$,
\[
 s_U(a)=[z\mapsto(a,z)]_*\big(s(\tau(a))|_{d^{-1}(\tau(a))}\big).
\]
The diagonal of $\mathcal T$ is Borel, so $U'=(\tau\times d)^{-1}(\Delta_{\mathcal T})$ is Borel in $U\times\mathcal X$. For Borel $A\subseteq U$ and $B\subseteq\mathcal X$,
\[
 s_U(a,(A\times B)\cap U')=\mathbf1_A(a)\,s(\tau(a),B).
\]
These rectangles generate the trace Borel structure, so a monotone class argument gives measurability for all Borel sets. Conversely, at each $a$, the first equation in~\eqref{eq:section} concentrates the law on $\{a\}\times\mathcal X$ and the second fixes its other marginal. They force the rectangle formula for every $a$, independently of any prior on histories.
\end{proof}

\Needspace{4\baselineskip}
\begin{corollary}[Conditioning on the prefix]\label{cor:expect}
For a measurable map $f:U_0\to U$ with $\tau_0=\tau f$, put $f'(a_0,z)=(f(a_0),z)$. Then $f'\circ s_{U_0}=s_U\circ f$. A family of sections of $\pi$ commuting with all such maps is determined by its value at $\tau=\id_{\mathcal T}$. For a bounded Borel function $V$ on $U'$ use its zero extension off $U'$ when integrating on the product. For bounded Borel $g$ on $U$ write
\[
 \E_UV(a)=\int V(a,z)\,s(\tau(a),dz),\qquad \pi^*g=g\circ\pi.
\]
For each probability $\mu$ on $U$ and Borel $C\subseteq U$,
\[
 \E_U\pi^*g=g,\qquad (\pi^*\E_U)^2=\pi^*\E_U,\qquad
 \int_C \E_UV\,d\mu=\int_{\pi^{-1}C} V\,d((s_U)_*\mu).
\]
Thus $\pi^*\E_UV$ is a version of the conditional expectation given the prefix.
\end{corollary}
\begin{proof}
Change of history space follows by applying $(a_0,z)\mapsto(f(a_0),z)$ under the integral. Taking $f=\tau$ into the base $\mathcal T$ forces the second equation of~\eqref{eq:section}, so uniqueness determines the family. Apply the kernel formula to $g\circ\pi$ and to $\mathbf1_{\pi^{-1}C}V$ for the three identities.
\end{proof}

\Needspace{7\baselineskip}
\subsection{Expectations before and after composition}\label{sub:compositionlaw}

We resume the compact metric hypotheses of Theorem~\ref{thm:main}. The laws of full outcomes are concentrated on supported descriptions. To compare histories and composites we use the Borel structures of their coordinates.

\Needspace{4\baselineskip}
\begin{lemma}[Measurability of histories and words]\label{lem:borelhist}
Supported primitive histories of any fixed finite length and completed descriptions in model coordinates are standard Borel spaces. Endpoint, extension, truncation, unit insertion and composition are Borel on their domains.
\end{lemma}
\begin{proof}
In model coordinates put
\[
 \mathcal P=\coprod_{J\subseteq I}T_J,\qquad
 \mathcal D=\coprod_{i\in I}T_i\times\Theta,\qquad
 \mathcal Y=\coprod_{n\ge0}\mathcal D^n\times\mathcal P .
\]
These spaces carry their disjoint-union and product Borel structures. The adjoined terminal world is an isolated extra point. A proper completed description with its source lies in $\mathcal P\times\mathcal Y$. For a marginal $\lambda_t$ on nature and a fixed subset of opponents, take a countable open base $(O_k)$ in its outcome space. Then
\[
 z\in\supp\lambda_t\quad\Longleftrightarrow\quad
 \forall k\ (z\notin O_k\ \text{or}\ \lambda_t(O_k)>0).
\]
Each test is Borel since $t\mapsto\lambda_t(O_k)$ is lower semicontinuous. Lemma~\ref{lem:support} identifies membership in this support with the corresponding primitive endpoint test. At a fixed length and with the observer indices and endpoint domains fixed,~\eqref{eq:words} consists of finitely many such tests and coordinate equalities. Taking the countable union of the resulting Borel subsets proves the assertion for words. The terminal fibre is the base. Histories are obtained by equating endpoint and source coordinates in finite products, using Borel diagonals. Truncation, extension, unit insertion and composition are Borel since they use projections, concatenation or repetition on each piece.

More explicitly, give each proper fibre the trace Borel structure at its fixed source and adjoin the terminal fibre separately. The image of a full support under a coordinate projection is compact and thus closed, so Lemma~\ref{lem:support} gives precisely the marginal support. Profile inclusion and fibre order are Borel relations. On their full domains transport copies the pair or takes its endpoint, restriction projects coordinates, and composition concatenates the words and keeps the final endpoint. At the terminal world composition takes the last endpoint. Thus all these operations are Borel, including $K_a$ for each fixed prefix. In these posets the endpoints of an arrow determine it.
\end{proof}

\Needspace{5\baselineskip}
\begin{definition}[Law at a named endpoint]\label{def:respondent}
Use Lemma~\ref{lem:first-trips} to identify $t$ with $[i,t]$. A \emph{primitive history} is a history of primitive descriptions, viewed also in the completion. At a proper endpoint $y$ naming $i$, write $a=y_i$. Transport along $a\le y$ embeds $M_a$ into the fibre at $y$ by a map $j_{i,y}$. Give its image the transported topology. The law of the next full description when player $i$ responds is
\[
 \nu_{i,y}=(j_{i,y})_*\mu_a .
\]
Write $\theta(d)$ for the state label of a full description $d$ in this image.
\end{definition}

Indeed, on the support of the type law the map from outcomes to descriptions is $j_{i,y}\widetilde k_a^{-1}$. Thus $\nu_{i,y}$ is exactly the law supplied by Theorem~\ref{thm:section} in the coordinates of the presentation. This construction also works after any given primitive prefix ending at $y$. Its dependence on the profile is measurable by Lemma~\ref{lem:borelhist} and the kernel formula in Theorem~\ref{thm:section}.

\Needspace{4\baselineskip}
\begin{definition}[Endpoint restriction]\label{def:restriction}
For $S\subseteq I$ let $U_Su=u|_{S\cap\operatorname{dom}(u)}$ on proper profiles and $U_S1=1$. In the word completion put $\rho_x(w,u)=(w,U_Su)$ at proper $x$ and $\rho_1=U_S$. Downward closure and~\eqref{eq:concat} give
\begin{equation}\label{eq:kappa}
 p_x\rho_x=U_Sp_x,\qquad \rho_xm_x(a,b)=m_x(a,\rho_{p_xa}b).
\end{equation}
\end{definition}

\Needspace{4\baselineskip}
\begin{proposition}[Integration under compaction]\label{prop:convolution}
Let $\kappa$ be a law on descriptions at $x$ and $\lambda_y$ a measurable family of laws on descriptions at their endpoints. Write $(\kappa\ltimes\lambda)(da,db)=\kappa(da)\lambda_{p_xa}(db)$ for the law of the pair. For each bounded Borel claim $v$ on composites,
\begin{equation}\label{eq:convolution}
 \int v\,d(m_x)_*(\kappa\ltimes\lambda)=
 \int\kappa(da)\int \lambda_{p_xa}(db)\,v(m_x(a,b)).
\end{equation}
For a kernel $s$ write $s^*v(a)=\int v\,ds(a)$. Successive kernels satisfy $s_1^*s_2^*v=(s_2\circ s_1)^*v$.
\end{proposition}
\begin{proof}
For indicators the first identity is the definition of pushforward. Linearity and bounded convergence give the general case. The second identity follows from composition of kernels.
\end{proof}

\Needspace{4\baselineskip}
\begin{proposition}[Descent of a report]\label{prop:descent-report}
Let $m_x:X\to Y$ take a composable pair in the word completion to its composite. A bounded Borel \emph{report} $V:X\to\R$ factors uniquely as $V=\bar V\circ m_x$ with $\bar V$ bounded Borel if and only if
\[
 m_x(h)=m_x(h')\quad\Longrightarrow\quad V(h)=V(h').
\]
\end{proposition}
\begin{proof}
Right unit insertion $j(d)=(d,e_{p_xd})$ is a Borel section of $m_x$. Any factor must equal $V\circ j$. Constancy on the fibres gives $V(jm_x(h))=V(h)$, proving sufficiency. Necessity follows by evaluating $\bar V$ at a common composite.
\end{proof}

Suppose an intermediate endpoint names Bob and Carol, and Bob supplies the next letter. Varying Carol's intermediate type while keeping both letters and the final endpoint fixed leaves the composite unchanged whenever both histories are admissible. Point masses on the two histories then induce the same composite law. A report that distinguishes those types of Carol must be evaluated on histories.

\Needspace{7\baselineskip}
\subsection{Affine extension of expectations}

For a compact metric space $S$, each continuous $v:S\to[a,b]$ extends from point masses to a continuous affine map $\widehat v:\Delta(S)\to[a,b]$ by integration. Density of finitely supported laws makes this extension unique. This observation also determines the law of a composite when we average over the first description.

\Needspace{4\baselineskip}
\begin{proposition}[Iterated affine extension]\label{prop:compositeexpect}
Fix Alice's singleton $x=[A,t]$ and a respondent $B\ne A$. For a full description $a\in M_x$ put $y=p_xa$. Let $\nu_{B,y}$ be the law of Bob's full descriptions at $y$. Use the compact ambient coordinate space $Z$ for two-letter composites with these observers. Suppressing the fixed observer labels and $t$, its coordinates are
\[
 Z=\Theta\times T_B\times\Theta\times T_{-B}.
\]
Then $G_B(a)=(K_a)_*\nu_{B,y}$ is continuous into $\Delta(Z)$ and extends uniquely along $a\mapsto\delta_a$ to a continuous affine map $G_B^\#:\Delta(M_x)\to\Delta(Z)$. Alice's composite law is $G_B^\#(\mu_x)$. For $V\in C(Z)$,
\[
 \int_Z V\,dG_B^\#(\mu_x)
 = \E_x\left[a\longmapsto
 \int V\big(m_x(a,b)\big)\,\nu_{B,p_xa}(db)\right].
\]
The construction iterates along finite sequences of successive distinct observers and is independent of bracketing.
\end{proposition}
\begin{proof}
Write $k_x(a)=(\theta,v)$ and $t_B=v_B$. In the stated coordinates $G_B(a)$ is the pushforward of $\beta_B(t_B)$ by $(\theta',v')\mapsto(\theta,t_B,\theta',v')$. For each continuous test on $Z$, variation of $(\theta,t_B)$ changes the integrand uniformly by compactness, and the law varies weakly continuously. This proves continuity without any closedness assumption on the set of admissible words as the types vary.

For a probability $\lambda$ on $M_x$ put $G_B^\#(\lambda)=\int G_B(a)\,\lambda(da)$, with the integral defined on Borel sets. Testing against $V$ proves continuity, affinity and the displayed formula. Density of finite mixtures of point masses gives uniqueness. The resulting law is concentrated on admissible composites by Lemma~\ref{lem:borelhist} and the support of each conditional law. The identities $K_aK_b=K_{m_x(a,b)}$ and associativity of kernel composition give the same law under either bracketing of three steps. Induction gives the finite case.
\end{proof}

\Needspace{5\baselineskip}
\begin{example}[What the second state label means]\label{ex:respondent}
The histories in Section~\ref{sub:forecast} start from Alice's full descriptions $(H,b)$ and $(H,c)$. Their common restriction at the empty endpoint retains the letter $(A,x,H)$. Starting from $(H,c)$, the composite $\big((A,x,H)(B,c,T),[A,x']\big)$ has probability $(1/2)(1/2)=1/4$. It records Alice's attribution to Bob of a possibility she herself excludes. The complementary event, that the second label is $H$, has probability $3/4$. This recovers the nested expectation at the start of the section.
\end{example}

\Needspace{7\baselineskip}
\subsection{Why joint beliefs require one common description}\label{sub:jointreading}

A single path lets Alice consult one opponent after another. To compare two forecasts she needs both opponents' types at the same endpoint. Separate paths sampled independently would replace her joint law by the product of its marginals.

\Needspace{4\baselineskip}
\begin{proposition}[Joint forecasts and choice of respondent]\label{prop:joint}
For an observer $i$ at $t_i$, let $g_j:T_j\to[0,1]$ be Borel forecasts for $j\in J\subseteq I\setminus\{i\}$. The joint law of nature and the forecasts is
\begin{equation}\label{eq:joint}
 \big[(\theta,t_{-i})\mapsto(\theta,(g_j(t_j))_{j\in J})\big]_*\beta_i(t_i).
\end{equation}
At a proper endpoint $y$ naming a nonempty set $J'$, a bounded Borel claim $V(h,b)$ on the next step has expectation $\int V(h,b)\,\nu_{j,y}(db)$ when $j\in J'$ is the chosen respondent. Choosing a respondent with probabilities $w_y(j)$ gives the pointwise mixture $\sum_{j\in J'} w_y(j)\nu_{j,y}$. For this rule to define a kernel as $y$ varies, take each $y\mapsto w_y(j)$ Borel on the set of endpoints with named set $J'$.
\end{proposition}
\begin{proof}
The joint law is the pushforward of a single full description by the listed coordinate functions. The law for a specified respondent is $\nu_{j,y}$ by Definition~\ref{def:respondent}. Conditioning on the respondent gives the mixture. On each set of endpoints naming $J'$, $y\mapsto y_j$ is a coordinate projection. Theorem~\ref{thm:section} and the Borel transport of Lemma~\ref{lem:borelhist} give a kernel for each $j$ in the common space of descriptions with source. The mixture is a finite sum with Borel coefficients. The fixed sequences in Theorem~\ref{thm:main} require no random choice of respondent. If the weights depend only on $J'$ and are invariant under its permutations, they are all $1/|J'|$.
\end{proof}

\Needspace{7\baselineskip}
\begin{example}[Identical marginals, opposite beliefs about agreement]\label{ex:bits}

Bob and Carol observe independent fair bits $b$ and $c$, respectively. An independent fair coin selects one of the two bits as the state $\theta$. No player observes the selection. Alice learns only whether the bits agree. Her two types are $a_{=}$ and $a_{\ne}$. All three players condition this common prior on their own observations.

At either type Alice assigns probability $1/2$ to $\theta=1$. Bob assigns probability $1/2$ to Carol's bit being one at either of his types. Alice knows this even at equality. If she then privately learns that $b=1$, she can infer $c=1$ while Bob's information remains unchanged.

Consider instead their forecasts of $\theta=1$. The selector takes Bob's bit with probability $1/2$ and otherwise takes Carol's fair bit. Thus
\[
 g_B(b)=b/2+1/4,\qquad g_C(c)=c/2+1/4 .
\]
Put $S=\{g_B=g_C\}$. Conditional on either of Alice's types, each forecast takes $1/4$ and $3/4$ with equal probabilities. Write $\E_A$ and $\Pr_A$ for expectation and probability conditional on Alice's type.
\begin{center}
\begin{tabular}{lcccc}
\toprule
Alice's observation & \(\E_Ag_B\) & \(\E_Ag_C\) & \(\Pr_A(S)\) & \(\E_A[g_Bg_C]\)\\
\midrule
bits equal & \(1/2\) & \(1/2\) & \(1\) & \(5/16\)\\
bits unequal & \(1/2\) & \(1/2\) & \(0\) & \(3/16\)\\
\bottomrule
\end{tabular}
\end{center}
Under equality the product is $1/16$ or $9/16$ with equal probabilities. Under inequality it is always $3/16$. A claim paying $\mathbf1_S$ has higher expectation than a sure payment of $1/2$ exactly at the equality type.

Sampling the two forecasts independently would give probability $1/2$ of agreement at \emph{both} types. The full description preserves the dependence that makes agreement certain at one type and impossible at the other.

At $a_{=}$ the full outcomes are $(0,0,0)$ and $(1,1,1)$ in the order $(\theta,b,c)$. Restricting the second to Bob leaves the letter $(A,a_{=},1)$ and endpoint $[B,1]$. This is sufficient to ask for Bob's next belief. It no longer names Carol, whose type we used in the comparison.

For instance, start at Alice's equality type and take her full description $(1,1,1)$. Bob at bit $1$ considers it possible that Carol's bit is $0$ and $\theta=0$. Continuing with that full description yields the word and endpoint
\[
 \big((A,a_{=},1)(B,1,0),\ \{[A,a_{\ne}],[C,0]\}\big),
\]
where the braces denote the union of singleton profiles. Alice's first attribution of Carol's bit is absent from the word. Bob's attribution of Carol's bit occurs at the final endpoint. Restricting Alice's first description to Bob before composing gives exactly the same result.
\end{example}

\Needspace{14\baselineskip}
\noindent\emph{Can the entire composite law for one sequence recover agreement?}
Consider two models with the same type names, with $\Theta=\{0,1\}$, Alice's sole type $a$ and types $b,c\in\{0,1\}$ for Bob and Carol. Alice is certain of state $0$. She assigns equal mass to $(b,c)=(0,0),(1,1)$ in one model and to $(0,1),(1,0)$ in the other. In both models Bob at $b$ is certain of state $b$ and types $(a,0)$ for Alice and Carol. Carol at $c$ is certain of state $c$ and types $(a,0)$ for Alice and Bob. No common prior is required.

For the sequence $(A,B)$, each model assigns mass $1/2$ to each of the two composites
\[
 \big((A,a,0)(B,b,b),\ \{[A,a],[C,0]\}\big),\qquad b=0,1 .
\]
The last endpoint records Bob's attribution to Carol. Alice's original draw of $c$ is absent. Bob's and Carol's forecasts of state $1$ are $b$ and $c$. Alice therefore assigns probability $1$ to agreement in the first model and $0$ in the second. The full history retains Alice's original $c$, and the joint reading uses it.

\Needspace{7\baselineskip}
\subsection{Recovery of every finite belief order}\label{sub:reading}

In Example~\ref{ex:bits}, agreement depends on the opponents' first-order beliefs. Alice's two types in that example therefore differ at order two. Applying the same joint construction recursively yields all finite orders. At each stage all respondents use the same extension of the current prefix.

\Needspace{4\baselineskip}
\begin{definition}[Belief orders and readings]\label{def:readings}
Let $\HH_i^0=\{*\}$ and $\HH_i^{r+1}=\Delta(\Theta\times\prod_{j\ne i}\HH_j^r)$ with the weak topology. The order-$r$ belief of type $t$ is defined recursively by
\[
 h_i^0(t)=*,\qquad h_i^{r+1}(t)=\big(\id_\Theta\times\prod_{j\ne i}h_j^r\big)_*\beta_i(t).
\]
Write $\rho_i^0:\HH_i^1\to \HH_i^0$ for the unique map and $\rho_i^{r+1}=(\id_\Theta\times\prod_{j\ne i}\rho_j^r)_*$ for the higher order truncations.

Let $h$ be a primitive prefix with proper endpoint $y$ naming $i$. Using the law $\nu_{i,y}$ of Definition~\ref{def:respondent}, define the \emph{joint reading} at $h$ by
\begin{equation}\label{eq:towerreading}
 R_i^0(h)=*,\qquad
 R_i^{r+1}(h)=\big[d\mapsto(\theta(d),(R_j^r(h\cdot d))_{j\ne i})\big]_* \nu_{i,y}.
\end{equation}
\end{definition}

Every $j\ne i$ occurs at the endpoint of $d$. All the terms $R_j^r(h\cdot d)$ therefore use the same extension. The following induction establishes measurability of the integrands at the same time as the reading formula.

\Needspace{4\baselineskip}
\begin{proposition}[Recovery of finite-order beliefs]\label{prop:readings}
At every primitive prefix $h$ with proper endpoint $y$ naming $i$, the recovered model satisfies
\begin{equation}\label{eq:mainidentity}
 R_i^r(h)=h_i^r(y_i),\qquad \rho_i^r h_i^{r+1}=h_i^r,\qquad
 h_i^{\prime r}q_i=h_i^r\quad(r\ge0)
\end{equation}
for every type morphism $q:T\to T'$.
\end{proposition}
\begin{proof}
The order-zero maps are constant. Write $h_{-i}^{\,r}=\prod_{j\ne i}h_j^r$. Substituting the induction hypothesis at the extended prefix gives
\[
 \begin{aligned}
 R_i^{r+1}(h)
 &=\big[d\mapsto(\theta(d),(h_j^r((p_y d)_j))_{j\ne i})\big]_* \nu_{i,y}\\
 &=(\id_\Theta\times h_{-i}^{\,r})_*(k_{y_i})_*\mu_{y_i}=h_i^{r+1}(y_i).
 \end{aligned}
\]
The maps $h_i^r$ are continuous by induction, using weak continuity and the continuous maps in the pushforward. Truncation commutes with the recursion by composition of pushforwards. For a morphism $q$, equation~\eqref{eq:typemorphism} gives the induction step
\[
 h_i^{\prime\,r+1}(q_it)
  =(\id_\Theta\times(h_{-i}^{\prime\,r}q_{-i}))_*\beta_i(t)
  =(\id_\Theta\times h_{-i}^{\,r})_*\beta_i(t)=h_i^{r+1}(t).
\]
\end{proof}

The argument uses only the expectation structure of a marked presentation. Once we have constructed the posterior presentation, it will give the updated hierarchy by the same recursion.

\Needspace{10\baselineskip}
\section{Bayesian updating at a type}\label{sec:expect}

A public observation changes the expectation at every type. At a type whose prior gives the observation positive probability, reweighting the full descriptions specifies a probability law. The harder question is which descriptions, including partial ones, should remain when some likelihoods are zero. We answer it before iterating the update.

\Needspace{7\baselineskip}
\subsection{An observation at a type}\label{sub:expupdate}

\Needspace{4\baselineskip}
\begin{definition}[Admissible public observation]\label{def:public}
A finite public experiment has a finite nonempty signal set $Y$ and continuous likelihoods $L(z\mid-):\Theta\to[0,1]$ with $\sum_{z\in Y}L(z\mid\theta)=1$. All players learn the observed $z$ and use the other players' revised laws in subsequent attributions. Write
\[
 \ell(\theta)=L(z\mid\theta),\qquad
 \ell_i(\theta,v)=\ell(\theta)\quad ((\theta,v)\in X_i),\qquad
 \ell_a(d)=\ell(n_a(d))\quad (d\in M_a).
\]
The observation is \emph{admissible} if $Z_i(t)=\int\ell_i\,d\beta_i(t)>0$ for every player and type. The updated model $T^z$ retains the type spaces and has laws
\begin{equation}\label{eq:typeupdate}
 \beta_i^z(t)(B)=\frac{\int_B\ell_i\,d\beta_i(t)}{Z_i(t)}
 \quad(B\subseteq X_i\text{ Borel}).
\end{equation}
On a marked presentation admissibility means $Z_a=\E_a(\ell_a)>0$ at every singleton $a$.
\end{definition}

For a continuous likelihood $\ell$ and a probability $\mu$ with $Z=\int\ell\,d\mu>0$, the weighted measure $\ell\mu$ factors uniquely as $Z\mu^\ell$ with $\mu^\ell$ a probability. The following pullback identifies the unnormalized measure in the public experiment.

Fix $i,t$ and let $J$ be the joint law of the outcome and the signal, with signal marginal $\nu$,
\[
 J(B\times\{u\})=\int_B L(u\mid\theta)\,\beta_i(t)(d\theta,dv),\qquad
 \nu=(\mathrm{pr}_Y)_*J .
\]
Conditioning restricts $J$ to the observed fibre and normalizes the result. For the likelihood formula see Cho and Jacobs~\cite[Theorem~8.3 and Example~8.4]{cho}. The pullback below concerns the finite measure before normalization.

\Needspace{4\baselineskip}
\begin{proposition}[Restriction as a pullback]\label{prop:bayes}
In the category of finite measure spaces with measurable arrows $f:(X,\rho)\to(Z,\sigma)$ satisfying $f_*\rho\le\sigma$, Figure~\ref{fig:update} is a pullback for $\rho=J|_{X_i\times\{z\}}$. Its mass is $Z_i(t)$. Normalization gives~\eqref{eq:typeupdate}, weakly continuous in $t$.
\end{proposition}
\begin{proof}
The measurable pullback gives a unique factor $h$ for any compatible cone. If its domain carries measure $\lambda$, then for every measurable subset $B$ of the fibre,
\[
 h_*\lambda(B)=(jh)_*\lambda(jB)\le J(jB)=\rho(B).
\]
Thus $h$ is an arrow of the stated category. The mass is $\nu\{z\}=Z_i(t)$. For $g\in C(X_i)$ the posterior integral is the ratio of the continuous functions $\int g\ell_i\,d\beta_i(t)$ and $Z_i(t)>0$.
\end{proof}

\begin{figure}[!htbp]
\centering
\[
\begin{CD}
 (X_i\times\{z\},\rho) @>{j}>> (X_i\times Y,J)\\
 @V{\mathrm{pr}_{\{z\}}}VV @VV{\mathrm{pr}_Y}V\\
 (\{z\},\nu\{z\}\delta_z) @>{\rm inclusion}>> (Y,\nu)
\end{CD}
\]
\caption{The observed fibre inherits its mass from the joint law. Dividing by its mass $Z_i(t)$ gives the posterior at type $t$.}\label{fig:update}
\end{figure}

\Needspace{7\baselineskip}
\subsection{Posterior expectations and their supports}\label{sub:posterior}

In a presentation the prior is given by expectations on full descriptions. A claim on that space restricts to the surviving descriptions. Multiplying the posterior price by the signal probability must give the prior price of the claim weighted by the likelihood. This identity also determines the surviving space.

\Needspace{4\baselineskip}
\begin{lemma}[Posterior support and uniqueness]\label{lem:forced-update}
For an admissible observation, there is a unique closed subset $M_a^z\subseteq M_a$ with a normalized strictly positive expectation $\E_a^z$ on $C(M_a^z)$ satisfying
\begin{equation}\label{eq:expectation-update}
 Z_a \E_a^z(v|_{M_a^z})=\E_a(v\ell_a)\qquad(v\in C(M_a)).
\end{equation}
If $j_a^z:M_a^z\hookrightarrow M_a$ is inclusion and $\mu_a^z$ represents $\E_a^z$, then
\begin{equation}\label{eq:post-support}
 M_a^z=\overline{\{d\in M_a:\ell_a(d)>0\}}^{\,M_a},\qquad
 (j_a^z)_*\mu_a^z=\frac{\ell_a\mu_a}{Z_a}.
\end{equation}
The updated full descriptions, their restrictions and the updated expectations form a marked profile presentation. Every marked morphism between presentations for which $z$ is admissible restricts to a morphism of their updates.
\end{lemma}
\begin{proof}
Put $\lambda_a=\ell_a\mu_a/Z_a$. Since $\mu_a$ has full support and $\ell_a$ is continuous, for every relatively open $O\subseteq M_a$,
\[
 \lambda_a(O)>0\quad\Longleftrightarrow\quad O\cap\{\ell_a>0\}\ne\varnothing .
\]
This gives its support. Restricting $\lambda_a$ to this support gives $\mu_a^z$ and~\eqref{eq:expectation-update}. Conversely the continuous tests determine the pushed-forward measure uniquely. Strict positivity identifies the closed set with its support.

For $g\in C(X_i)$ the updated value
\[
 \E_a^z((g\circ k_a)|_{M_a^z})=
 \frac{\E_a((g\ell_i)\circ k_a)}{\E_a(\ell_i\circ k_a)}
\]
is continuous in $a$ because both functions in the ratio are continuous and the denominator is positive. The images of the surviving full descriptions are compact. Taking all their restrictions and the prescribed coproducts gives the first three profile conditions.

For a marked morphism write $a'=Qa$ and prime the target data. From $\ell'_{a'}\circ\phi_a=\ell_a$ and $(\phi_a)_*\mu_a=\mu'_{a'}$ one obtains
\[
 Z'_{a'}=Z_a,\qquad
 (\phi_a)_*\lambda_a=\frac{\ell'_{a'}\mu'_{a'}}{Z'_{a'}}=\lambda'_{a'},\qquad
 \phi_a(M_a^z)=M_{a'}^{\prime z}.
\]
The support equality follows from Lemma~\ref{lem:support}. Restriction of $\phi_a$ to the posterior supports therefore preserves the updated expectations.
\end{proof}

\Needspace{7\baselineskip}
\subsection{Which descriptions survive?}\label{sub:survive}

For $a=[i,t]$ put $S_a=\supp\beta_i(t)$. For $J\subseteq I\setminus\{i\}$ write $\pi_J(\theta,v)=(\theta,v|_J)$ and $S_{a,J}=\pi_J S_a$. This notation includes the empty $J$, which retains only nature.
In a marked word presentation $P$, keep the full descriptions of Lemma~\ref{lem:forced-update} and their primitive restrictions. Call a description \emph{surviving} if it belongs to the smallest family containing these primitives and the units and closed under transport, endpoint restriction and composition. At $1$ keep the entire terminal fibre. Give the surviving descriptions the induced order, mark the surviving primitives and use the posterior expectations. Denote these data by $P^z$.

\Needspace{6\baselineskip}
\begin{theorem}[Support restriction and reconstruction]\label{thm:update}
For an admissible public signal, the surviving primitive descriptions at $a$ with endpoint domain $J$ correspond exactly to
\begin{equation}\label{eq:survive}
 S^z_{a,J}
 =\overline{\{(\theta,v_J)\in S_{a,J}:\ell(\theta)>0\}}
 \quad\text{in }\Theta\times T_J .
\end{equation}
These data make $P^z$ a marked word presentation. A nonempty word survives exactly when its first source is available and each letter survives with the next source singleton as endpoint, using the final endpoint for the last letter. All unit restrictions survive.

On the full subcategories where $z$ is admissible, updating is functorial and there are natural isomorphisms
\[
 \mathcal H(T^z)\cong\mathcal H(T)^z,\qquad
 \mathcal R_E(P^z)\cong\mathcal R_E(P)^z .
\]
Here the model side uses $\Har$ and the presentation side uses $\Word$. In the recovered coordinates,
\begin{equation}\label{eq:recover-both}
 \beta_i(a)=(k_a)_*\mu_a,\qquad
 \beta_i^z(a)=(k_a j_a^z)_*\mu_a^z .
\end{equation}
Thus the law and the whole completed presentation are determined up to the canonical marked isomorphisms.
\end{theorem}
\begin{proof}
The prior identity is~\eqref{eq:reconstruct}. Since $\ell_a=\ell_i\circ k_a$, it gives $Z_a=Z_i(a)$ in recovered coordinates. For Borel $B\subseteq X_i$,
\[
 (k_a j_a^z)_*\mu_a^z(B)
 =\frac{1}{Z_a}\int_{k_a^{-1}(B)}\ell_a\,d\mu_a
 =\frac{1}{Z_i(a)}\int_B\ell_i\,d\beta_i(a).
\]
Put $B=S_a\cap\{\ell_i>0\}$. By Lemma~\ref{lem:forced-update} the full posterior support is $\overline B$. Since $\pi_J$ retains the state, every preimage in $S_a$ of $(\theta,v_J)$ has the same likelihood $\ell(\theta)$. Thus
\[
 \pi_J(B)=\{(\theta,v_J)\in S_{a,J}:\ell(\theta)>0\},\qquad
 \pi_J(\overline B)=\overline{\pi_J(B)}.
\]
For the second equality, continuity gives the inclusion from left to right. The left side is compact in a Hausdorff space, hence closed, and contains $\pi_J(B)$. This gives the reverse inclusion. The first equality need not hold for a test depending on a discarded type. This gives~\eqref{eq:survive}.

Identify $P$ with its word presentation by Corollary~\ref{cor:normal}. The pairs satisfying~\eqref{eq:words} for the new down-sets contain all the generators of $P^z$ and are closed under the three operations by Lemma~\ref{lem:complete}. Conversely, each such nonempty word is a composite of surviving primitives by the history in~\eqref{eq:evaluation}. Each empty word is a restriction of a unit. The induced order is the word order, so this identification gives $P^z\cong\mathcal L((\Dpr P)^z)$.

At $a=[i,t]$ the two laws therefore satisfy
\begin{equation}\label{eq:both-values}
 \begin{aligned}
 \E_a(g\circ k_a)&=\int g\,d\beta_i(t),\\
 \E_a^z((g\circ k_a)|_{M_a^z})&=\int g\,d\beta_i^z(t)\qquad(g\in C(X_i)).
 \end{aligned}
\end{equation}
For a type map $q$, the map $g_i$ in~\eqref{eq:typemorphism} fixes nature. Hence $Z_i'(q_it)=Z_i(t)$, and integrating over inverse images proves the same morphism equation for the posteriors. On presentations, Lemma~\ref{lem:forced-update} restricts the primitive morphisms to the new supports. By Theorem~\ref{thm:free} their extensions are unique. Thus identities and composites are preserved, and the two comparisons, already natural on primitives, are natural on every word.
\end{proof}

In word coordinates the surviving descriptions form a full subposet in each prior fibre. The inclusions commute with transport, units and composition, and are natural after forgetting expectations. In general they do not preserve expectations. For an inclusion to do so, the pushed-forward posterior must equal the prior, equivalently $\ell_a=Z_a$ almost surely. Continuity and full support make this an equality throughout $M_a$.

\Needspace{4\baselineskip}
\begin{example}[Two descriptions with the same zero likelihood]\label{ex:boundary}
Let $\Theta=[0,1]$. Alice has one type $a$ and Bob has types $b,c$. Alice's law and the likelihood are
\[
 \beta_A(a)=\tfrac12\,\mathrm{Unif}[0,1]\otimes\delta_b
                 +\tfrac12\,\delta_{(0,c)},\qquad \ell(\theta)=\theta.
\]
At both Bob types put unit mass on $(1,a)$. The binary experiment with likelihoods $\ell,1-\ell$ makes the first signal admissible, with normalizer $1/4$ for Alice and $1$ for Bob. Alice's posterior has density $2\theta$ on the $b$ component and no mass on the $c$ component.

Both $(0,b)$ and $(0,c)$ have likelihood zero. The former remains in the support, since every neighbourhood meets the $b$ component at positive likelihood. The latter disappears. After forgetting Bob's coordinate the label $0$ still occurs. A word beginning with $(A,a,0)$ can therefore continue with $(B,b,1)$ but can no longer continue with $(B,c,1)$. Deleting all letters of zero likelihood would give the wrong answer even at length one.
\end{example}

For Example~\ref{ex:bits}, take the signal revealing $\theta=1$. Its likelihood vanishes at $0$ and every type gives it positive probability. Only $(1,1,1)$ survives for Alice at equality. At inequality the two outcomes $(1,0,1)$ and $(1,1,0)$ survive. All players are now certain of $\theta=1$. Section~\ref{sub:hierupdate} will compare their posterior hierarchies.

\Needspace{7\baselineskip}
\subsection{Revised forecasts and successive signals}\label{sub:iterate}

Return to Alice's question. Let $x$ be her singleton profile and let $b(d)$ be Bob's singleton in the endpoint of $d\in M_x$. For a continuous claim $g$ on nature, write $g_a=g\circ n_a$ and define Bob's revised forecast at $b$ by
\[
 F_z(b)=\frac{\E_b(\ell_b g_b)}{\E_b(\ell_b)} .
\]
This is a continuous function of $b$ by condition~4 of Definition~\ref{def:presentation} and admissibility. Applying~\eqref{eq:expectation-update} at Alice's type gives
\begin{equation}\label{eq:nested-price}
 \E_x^z\big[d\mapsto F_z(b(d))\big]
   =\frac{\E_x\big[d\mapsto\ell_x(d)\,F_z(b(d))\big]}{\E_x(\ell_x)} .
\end{equation}
The inner normalization uses Bob's type at the endpoint. The outer normalization uses Alice's own type. The two normalizing constants need not agree.

\Needspace{4\baselineskip}
\begin{example}[A revised forecast]\label{ex:forecastupdate}
In the model of Section~\ref{sub:forecast} take $g=\mathbf1_{\{H\}}$, $L(z\mid H)=3/4$ and $L(z\mid T)=1/4$. At $x$ both of Alice's descriptions have the same likelihood. She remains certain of $H$ and keeps equal weights on $b,c$. At $b$, Bob remains certain of $H$. At $c$, his prior odds of $1:1$ become $3:1$, so his probability of $H$ rises to $3/4$. Alice's expectation of his forecast therefore changes from $3/4$ to
\[
 \tfrac12\cdot 1+\tfrac12\cdot\tfrac34=\tfrac78 .
\]
In~\eqref{eq:nested-price} only $F_z(c)$ changes. The factor $\ell_x(d)/\E_x(\ell_x)$ is one on both descriptions. Section~\ref{sub:twochanges} separates these effects at every order and returns to the case where only Bob hears the signal.
\end{example}

\Needspace{4\baselineskip}
\begin{corollary}[Successive observations]\label{cor:naturalupdate}
Let $\ell(\theta)$ be the first likelihood and $r(\theta)$ the continuous conditional likelihood of a second signal $u$ given the first signal $z$ and the outcome. Assume each update is admissible when performed. Write $r_a=r\circ n_a$. The resulting expectation on the surviving space $M_a^{z,u}$ satisfies, for $v\in C(M_a)$,
\[
 \E_a^{z,u}(v|_{M_a^{z,u}})
   =\frac{\E_a(v\ell_a r_a)}{\E_a(\ell_a r_a)}.
\]
Thus the updated presentations for successive observations and for their joint likelihood $\ell r$ are canonically isomorphic.
\end{corollary}
\begin{proof}
Apply~\eqref{eq:expectation-update} twice. The first normalizing constant cancels between the numerator and denominator. Lemma~\ref{lem:forced-update} then gives the same support, hence the same restrictions and admissible words.
\end{proof}

\Needspace{10\baselineskip}
\section{Bayesian updating and quotients of composite descriptions}\label{sec:depth}

In~\eqref{eq:nested-price}, a signal can change both Alice's weights and the forecasts she averages. At depth $n$ there are $n$ local normalizations. We show that the composite retains every factor, even though it can forget intermediate coordinates. This is the last step in the proof of Theorem~\ref{thm:main}.

\Needspace{7\baselineskip}
\subsection{One public observation along a history}\label{sub:measure-restriction}

Fix a sequence of observers. At each step draw a full description from the current type's law and take the next observer's type from its endpoint. The sequence records \emph{whose belief is being used}. Its successive state labels can differ. In Corollary~\ref{cor:naturalupdate} two observations reweighted one law. Here a single observation changes the law used at each step.

\Needspace{4\baselineskip}
\begin{lemma}[Change of the history law]\label{lem:bayespath}
Fix an initial type and a sequence $i_1,\ldots,i_n$ beginning with its player, with $i_{k+1}\ne i_k$. At each step the full outcome specifies the next active type. Let $\mathbb P_n$ and $\mathbb P_n^z$ be the prior and posterior laws on the common space of candidate histories. If $a_k$ has active type $t_k$ and nature label $\theta(a_k)$, then
\[
 \frac{d\mathbb P_n^z}{d\mathbb P_n}(a_1,\ldots,a_n)=
 \prod_{k=1}^n w_k,\qquad
 w_k=\frac{L(z\mid\theta(a_k))}{Z_{i_k}(t_k)}
 \quad \mathbb P_n\text{-almost surely}.
\]
Both families project to their respective prefix laws.
\end{lemma}
\begin{proof}
At a prefix $h$ the posterior section is $w_{n+1}s_h$, with $s_h$ the prior section. For bounded Borel $V$, induction gives
\[
\begin{aligned}
 \int V\,d\mathbb P_{n+1}^z
 &=\int \mathbb P_n(dh)\,\Big(\prod_{k=1}^n w_k\Big)
      \int s_h(da_{n+1})\,w_{n+1}V(h,a_{n+1})\\
 &=\int V\prod_{k=1}^{n+1}w_k\,d\mathbb P_{n+1}.
\end{aligned}
\]
The base case is~\eqref{eq:typeupdate}. Each factor integrates to one under the corresponding prior section, proving consistency under truncation.
\end{proof}

For the starting singleton $x$, write $C_n(h)=\comp_x(h)$ for the composite of a history of $n$ full descriptions. Use the prior presentation as the common space of composites, with the surviving words included by Theorem~\ref{thm:update}. Both history laws are concentrated on supported prior histories. Write
\[
 \mathbb Q_n=(C_n)_*\mathbb P_n,\qquad
 \mathbb Q_n^z=(C_n)_*\mathbb P_n^z.
\]
The following distinction matters. A report about a forgotten coordinate need not descend to the composite. The density in Lemma~\ref{lem:bayespath} always does for the public observations considered here.

\Needspace{6\baselineskip}
\begin{proposition}[Updating a composite]\label{prop:worddensity}
For a composite $d=(w,u)$ with letters $(i_k,t_k,\theta_k)$, put
\begin{equation}\label{eq:wordweight}
 W_z(d)=\prod_{k=1}^n\frac{\ell(\theta_k)}{Z_{i_k}(t_k)}.
\end{equation}
Then $\mathbb Q_n^z=W_z\,\mathbb Q_n$. For every bounded Borel report $V$ on histories, every version of its prior conditional expectation given $C_n$ is also a version of its posterior conditional expectation given $C_n$.
\end{proposition}
\begin{proof}
By~\eqref{eq:concat}, the $k$th letter retains precisely the observer, active type and state label used in the $k$th factor. Thus the density of Lemma~\ref{lem:bayespath} is $W_z\circ C_n$ almost surely. Each normalizer is continuous and positive on a compact type space, so $W_z$ is bounded and Borel at fixed length. For a bounded Borel function $f$ on composites,
\begin{equation}\label{eq:change-on-words}
 \int f\,d\mathbb Q_n^z
 =\int (fW_z)(C_n(h))\,d\mathbb P_n(h)
 =\int fW_z\,d\mathbb Q_n .
\end{equation}
If $U$ is a prior conditional expectation of $V$ given $C_n$, then for each $B\in\sigma(C_n)$ the test $\mathbf1_B(W_z\circ C_n)$ is bounded and $\sigma(C_n)$-measurable. Consequently
\[
 \int_B V\,d\mathbb P_n^z
 =\int_B V(W_z\circ C_n)\,d\mathbb P_n
 =\int_B U(W_z\circ C_n)\,d\mathbb P_n
 =\int_B U\,d\mathbb P_n^z .
\]
The same bound gives posterior integrability of $U$. The assertion is up to posterior null sets, including composites on which $W_z$ vanishes.
\end{proof}

\Needspace{7\baselineskip}
\subsection{What the Bayesian weight remembers}\label{sub:lost}

We can now compute Alice's revised expectation directly from the word in Example~\ref{ex:respondent}. The composite $\big((A,x,H)(B,c,T),[A,x']\big)$ has mass $1/4$. For the signal in Section~\ref{sub:forecast} we have $Z_A(x)=3/4$ and $Z_B(c)=1/2$. Its posterior mass is
\[
 \frac14\cdot\frac{3/4}{3/4}\cdot\frac{1/4}{1/2}=\frac18 .
\]
This is the only two-step composite from $x$ with Bob's state label $T$. Its complement has mass $7/8$, exactly Alice's revised expectation of Bob's forecast. Reweighting only by the likelihood of the first label would leave the probability of Bob's label $T$ at $1/4$, since Alice at $x$ always draws $H$. The change to $1/8$ comes from updating Bob's law at $c$. Example~\ref{ex:boundarytype} shows why a likelihood depending on a discarded coordinate need not give any weight on composites.

\Needspace{6\baselineskip}
\begin{example}[Information lost under composition]\label{ex:hidden-coordinate}
Modify Example~\ref{ex:bits} by giving Alice no information about the two bits. She now has one type $a$. Bob and Carol still observe their respective bits, and the independent selector still chooses the state. Compare two histories in which Alice's first $(\theta,b,c)$ is $(1,1,0)$ or $(1,1,1)$. In both histories continue with Bob's full description $(0,a,0)$ in the order $(\theta,\text{Alice's type},c)$. The two histories have the same composite,
\[
 \big((A,a,1)(B,1,0),\ \{[A,a],[C,0]\}\big).
\]
Alice's two initial probabilities are $1/8$ and $1/4$. Bob gives the continuation probability $1/4$ at bit one. Thus the histories have prior masses $1/32$ and $1/16$.

For $\ell(1)=3/4$ and $\ell(0)=1/4$, Alice's normalizer is $1/2$ and Bob's at bit one is $5/8$. Both masses are multiplied by
\[
 \frac{3/4}{1/2}\,\frac{1/4}{5/8}=\frac35 .
\]
The composite's mass falls from $3/32$ to $9/160$. Conditional on this composite, the probability that Alice first attributed bit zero to Carol remains $1/3$. The word suffices to compute the change in mass. To recover the value $1/3$ we still need the prior split between histories.
\end{example}

\Needspace{22\baselineskip}
\subsection{Proof of the main theorem}\label{sub:mainproof}

The table lists the results used in the three parts of Theorem~\ref{thm:main}. None of these parts depends on the quotient results in Sections~\ref{sub:publiccounts}--\ref{sub:code}.

\begin{center}
\small
\renewcommand{\arraystretch}{1.14}
\begin{tabularx}{\linewidth}{@{}p{.205\linewidth}X@{}}
\toprule
Part & Dependencies and their roles\\
\midrule
(1) Representation\newline\footnotesize\S\S\,{2--4} &
Proposition~\ref{prop:markedfibre} and Lemmas~\ref{lem:riesz}, \ref{lem:first-trips} identify the law and recover the primitives. Lemma~\ref{lem:complete} and Proposition~\ref{prop:cognitive} give composition at all depths. Theorem~\ref{thm:free}, Corollary~\ref{cor:normal} and Theorem~\ref{thm:correspondence} establish the equivalence on models and maps.\\[3pt]
(2) Nested beliefs\newline\footnotesize\S\S\,{3, 5} &
Theorem~\ref{thm:section}, Lemma~\ref{lem:borelhist} and Definition~\ref{def:respondent} specify the measurable extension kernel. Propositions~\ref{prop:cognitive} and \ref{prop:compositeexpect} give the composite law. For (2b), Propositions~\ref{prop:joint} and \ref{prop:readings} give joint beliefs via~\eqref{eq:towerreading}.\\[3pt]
(3) Public updating\newline\footnotesize\S\S\,{2.1, 6--7} &
Lemma~\ref{lem:forced-update} and Theorem~\ref{thm:update} determine the posterior and its surviving words. Lemma~\ref{lem:bayespath} and Proposition~\ref{prop:worddensity} give the densities on histories and composites. Part~(2) applies to the posterior. Equation~\eqref{eq:typemorphism} and preservation of composition in part~(1) give naturality.\\
\bottomrule
\end{tabularx}
\end{center}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
\emph{(1) Representation.}
Starting from $T$, the marked world $x=[i,t]$ has a space $M_x$ of full primitive descriptions. By Proposition~\ref{prop:markedfibre}, its coordinate map $k_x$ identifies $M_x$ with $\supp\beta_i(t)$ and pushes the representing law of $\E_x$ to $\beta_i(t)$. Conversely, given the marked data, Lemma~\ref{lem:riesz} recovers that law uniquely. Word completion supplies units and composition, and Lemma~\ref{lem:complete} and Proposition~\ref{prop:cognitive} give the sub-world property and cognitive completeness. Theorem~\ref{thm:correspondence} shows that the two constructions are inverse up to natural isomorphism on the stated class, including on morphisms.

\emph{(2) Nested evaluation.} \textup{(a)} Fix an initial type and a sequence $i_1,\ldots,i_n$ as in the theorem. For a prefix $h$ of length $k<n$, let $s_h$ be the law of the next full description at the type of $i_{k+1}$ named by $h$. At $k=0$ use the initial type. Theorem~\ref{thm:section} and Definition~\ref{def:respondent} determine this kernel. Starting with the point mass at the empty history, the identity
\[
 \int V\,d\mathbb P_{k+1}
   =\int\!\left[\int V(h\cdot a)\,s_h(da)\right]\mathbb P_k(dh)
\]
defines a probability and determines it uniquely, since we may test indicators. This proves the assertion by induction. Proposition~\ref{prop:cognitive} makes compaction independent of bracketing. Its pushforward is the composite law by Proposition~\ref{prop:compositeexpect}.

\textup{(b)} For a joint reading we return to the one-step law. At a common extension $h\cdot a$, the full description $a$ supplies every opponent's type. Pushing its law forward as in~\eqref{eq:towerreading} gives the next joint order by Proposition~\ref{prop:readings}. Induction gives the entire finite hierarchy.

\emph{(3) Public updating.}
Lemma~\ref{lem:forced-update} determines the posterior support and expectation at each type. By~\eqref{eq:recover-both} these functionals recover exactly the updated type laws. Theorem~\ref{thm:update} identifies the surviving words and proves the two natural comparisons. In the recursion of part~\textup{(2a)} the posterior kernel at $h$ is the prior kernel multiplied by $\ell(\theta_{k+1})/Z_{i_{k+1}}(t_{k+1})$. Applying the recursion successively gives the history density of Lemma~\ref{lem:bayespath}. Since this density is $W_z\circ C_n$, pushing forward gives~\eqref{eq:main-composite} by Proposition~\ref{prop:worddensity}. Applying part~\textup{(2b)} to the posterior presentation yields the posterior joint readings.

Finally, a type morphism pushes each one-step kernel to its counterpart by~\eqref{eq:typemorphism}. The recursion therefore intertwines the laws on histories. Preservation of compaction gives the same assertion for composite laws. The state labels are fixed and $Z'_{i_k}(q_{i_k}t_k)=Z_{i_k}(t_k)$, so the target weight pulls back to the source weight. Thus both evaluation and updating respect the maps in part~(1).
\end{proof}

\Needspace{9\baselineskip}
\subsection{Which words have the same update weight?}\label{sub:publiccounts}

Can a public experiment distinguish the weights of two given words? Fix a marked primitive presentation $A\in\View$ and use its recovered type laws.

A word $w$ is \emph{admissible} if $(w,u)$ satisfies~\eqref{eq:words} at some proper source $x$ for some endpoint $u$ (Definition~\ref{def:admissible}). This is a support condition. We compare weights pointwise, even for words of probability zero.

A continuous likelihood $\ell:\Theta\to[0,1]$ is \emph{admissible} if its integral is positive at every type (Definition~\ref{def:public}). For $w=((i_k,t_k,\theta_k))_{k=1}^n$, let $\alpha_k$ be the state marginal of $\beta_{i_k}(t_k)$ and write $\nu(\ell)=\int\ell\,d\nu$. The weight in~\eqref{eq:wordweight} and the associated counts are
\[
 W_\ell(w)=\prod_{k=1}^n\frac{\ell(\theta_k)}{\alpha_k(\ell)},
 \qquad c_w(\nu)=\#\{k:\delta_{\theta_k}=\nu\}-\#\{k:\alpha_k=\nu\},
 \quad \nu\in\Delta(\Theta).
\]
If $\alpha_k(\ell)=0$ for any $k$, the weight $W_\ell(w)$ is undefined and $\ell$ is excluded. A zero numerator is allowed. For the empty word the weight is one and the counts vanish. The counts have finite support and sum to zero.

\begin{proposition}[Equality of public update weights]\label{prop:counts}
Two admissible words $w,v$ have the same weight for every admissible likelihood if and only if $c_w=c_v$. It suffices to compare continuous likelihoods taking values in $(0,1)$.
\end{proposition}

\begin{proof}
For strictly positive likelihoods the product is $\prod_\nu\nu(\ell)^{c_w(\nu)}$. Equality of counts gives equality of weights, also at admissible boundary values by taking $(\ell+\epsilon)/(1+2\epsilon)$ and letting $\epsilon\downarrow0$. Conversely, let $b=c_w-c_v$ have nonempty support. Choose $g\in C(\Theta)$ with the numbers $a_\nu=\nu(g)$ nonzero and pairwise distinct on that support. The excluded equalities form a finite union of proper hyperplanes since continuous functions separate probability measures. For small real $s$ test $\ell_s=(1+sg)/2$. Cancelling the common constants gives
\[
 \prod_{b(\nu)>0}(1+sa_\nu)^{b(\nu)}
 =\prod_{b(\nu)<0}(1+sa_\nu)^{-b(\nu)} .
\]
The polynomials agree on an interval. Multiplicities at the distinct roots $-1/a_\nu$ force every $b(\nu)=0$, a contradiction.
\end{proof}

\begin{example}[Different orders with identical weights]\label{ex:ht}
Take two players with one type each, both assigning equal probability to $H,T$. Full two-step descriptions from Alice through Bob ending at Alice's type with labels $HT$ and $TH$ have different words. Both have weight $4\ell(H)\ell(T)/(\ell(H)+\ell(T))^2$. The word $HH$ can be distinguished from either by a likelihood with unequal positive values at $H,T$. Observing the first label distinguishes $HT$ from $TH$ even though no such change of measure does.
\end{example}

\begin{example}[Boundary of the state-only hypothesis]\label{ex:boundarytype}
Now allow a public likelihood to depend on an intermediate type, outside Definition~\ref{def:public}.

Take one state, one type each for Alice and Bob, and two equally likely types $0,1$ for Carol under a common prior. Alice can draw either type of Carol and then continue with Bob. Fix Bob's full outcome to name Carol's type $0$. The two histories have the same word and final endpoint. A public signal with likelihood $1/4$ at Carol's type $0$ and $3/4$ at type $1$ has normalizer $1/2$ for Alice and Bob. The two history weights are $(1/2)(1/2)=1/4$ and $(3/2)(1/2)=3/4$. The forgotten coordinate now matters. A likelihood depending only on the state avoids this problem because the state at each step and the type used to normalize its likelihood are retained in the word.
\end{example}

\Needspace{9\baselineskip}
\subsection{The coarsest quotient over fixed primitives}\label{sub:publicquot}

For $P\in\Ext$ put $A=\Dpr P$. Recall the evaluation $\nu_P:\Lin A\to P$ of Corollary~\ref{cor:normal}. This is the unique extension of the identity on the marked primitives, over the identity of the base. Write $\route(w)=(i_1,\ldots,i_n)$ for the ordered observer list, which is empty at length zero.

\begin{definition}[Extensions retaining public update weights]\label{def:pub}
Let $\Pub$ be the full subcategory of $\Ext$ whose objects satisfy the following requirements in every proper fibre at a fixed source $x$.
\begin{enumerate}
\item \emph{Generation.} The functor $\nu_{P,x}$ is surjective on objects.
\item \emph{Observer list.} If $\nu_{P,x}(w,u)=\nu_{P,x}(v,z)$, then $\route(w)=\route(v)$.
\item \emph{Public weights.} For every such pair, $W_\ell(w)=W_\ell(v)$ for all admissible $\ell$ in $A$.
\end{enumerate}
Write $D=\Dpr|_{\Pub}:\Pub\to\View$. In the fibre over $A$ we identify $DP$ with $A$ and allow only maps restricting to $\id_A$. Each quotient in this fibre leaves the base unchanged. Its components are defined separately at each fixed $x$, and no two sources are identified.
\end{definition}

For $A\in\View$, distinguish the three cases below by disjoint tags. At each proper source $x$ define
\[
 \btag(w)=
 \begin{cases}
 (0,\varnothing), & n=0,\\
 (1,w), & n=1,\\
 (2,\route(w),c_w), & n\ge2 ,
 \end{cases}
 \qquad q_{A,x}(w,u)=(\btag(w),u).
\]

At the terminal world set $q_{A,1}=\id_\W$. Let $\Rin A$ have the same base as $A$ and exactly the attained pairs in each proper fibre, ordered by inclusion of endpoints within each tag. A description in the total space retains its source $x$ as well. Write $q_A=(q_{A,x})_x$.

\begin{proposition}[Terminal quotient over a fixed presentation]\label{prop:terminalquot}
The family $q_A:\Lin A\to\Rin A$ is a marked morphism. The object $\Rin A$ is terminal in the fibre of $D$ over $A$. For every $P$ in this fibre, with $F=\nu_P$, the unique map $h:P\to\Rin A$ over $\id_A$ satisfies $q_A=hF$.
\end{proposition}
\begin{proof}

\emph{Construction.} At each proper source, the endpoint set for any attained tag is a down-set. Indeed, one may restrict a representative word to any smaller endpoint. Keeping the tag gives the unique such restriction, so the endpoint map is a discrete fibration. Nonempty meets, when they exist, are intersections of endpoints in one component, giving condition (L). Transport along proper inclusions keeps the pair. Transport to the terminal world takes its endpoint.

For composable lifts, $\route(wv)$ is concatenation and $c_{wv}=c_w+c_v$. Each tag gives both data. If the product has length at most one, the tags also specify its exact word. Thus multiplication is well defined, with the last endpoint. An increase of a composable pair at proper sources leaves both tags fixed and increases the final endpoint. At the terminal world only the final endpoint is compared. Thus multiplication is monotone.

Units are the images of the empty words. Composable images admit composable lifts since sources and endpoints are fixed. The unit, associativity and transport identities descend, with the original terminal rules. The one-letter components are unchanged as full marked subcategories with their expectations. This verifies Definition~\ref{def:ext}. By Theorem~\ref{thm:free} the resulting map $q_A$ is $\ess_{\Rin A}$. Generation holds by construction and the observation condition follows from Proposition~\ref{prop:counts}.

\emph{Factorization.} Equality under $F_x$ forces equal endpoints and equal routes. For length zero this determines the tag. For length one $F$ is the identity on primitives. At larger lengths Proposition~\ref{prop:counts} forces equal counts. Thus $\ker F_x\subseteq\ker q_{A,x}$ in all cases, and
\[
 h_x\big(F_x(w,u)\big)=q_{A,x}(w,u)
\]
defines the unique possible object map. At the terminal world take the identity.

\emph{Order and structure.} Suppose $d\le e$ in $P_x$. Lift $e=F_x(v,z)$ and put $u=p_xd\le z$. The restriction $F_x(v,u)$ lies below $e$ over $u$. The discrete fibration axiom for $p_x$ forces $d=F_x(v,u)$. Consequently
\[
 h_x(d)=q_{A,x}(v,u)\ \le\ q_{A,x}(v,z)=h_x(e).
\]
Thus each $h_x$ is a functor. Transport and units commute by applying $hF=q_A$ to lifts. For a composable pair $d,e$ choose lifts $a,b$ at the source of $d$ and at its endpoint. Then
\[
 h(m_P(d,e))=hF(m(a,b))=q_A(m(a,b))=m_{\Rin A}(h(d),h(e)).
\]
All arrow identities follow since the fibres and base are posets. Markings and expectations are fixed. Every map over $\id_A$ must satisfy $hF=q_A$ by Theorem~\ref{thm:free}. Generation now gives uniqueness.
\end{proof}

\begin{proposition}[Necessity of the two observation conditions]\label{prop:necessary}
Let $P\in\Ext$ and $A=\Dpr P$. If there is a marked morphism $h:P\to\Rin A$ over $\id_A$, then evaluation in $P$ preserves the observer list and every public update weight in the sense of Definition~\ref{def:pub}. For generated $P$ the converse holds, and the morphism is unique.
\end{proposition}
\begin{proof}
Both $h\nu_P$ and $q_A$ extend $\id_A$, so Theorem~\ref{thm:free} gives $h\nu_P=q_A$. Thus equal evaluations at $x$ have equal tags under $q_{A,x}$. Equal tags determine equal observer lists. At lengths zero and one the tag determines the word itself. At greater lengths it determines the counts, so Proposition~\ref{prop:counts} gives equal weights for every admissible likelihood. Under generation these conditions place $P$ in $\Pub$, so Proposition~\ref{prop:terminalquot} proves sufficiency and uniqueness.
\end{proof}

\Needspace{9\baselineskip}
\subsection{Two adjoints to the same restriction functor}\label{sub:triple}

We use the canonical one-letter identifications $\Dpr\Lin A\cong A$ and $\Dpr\Rin A\cong A$. These identify the primitives in both constructions, while leaving open which longer words agree.

\begin{theorem}[Free completion and the quotient for public evidence]\label{thm:triple}
There are strict inclusions of full subcategories
\[
 \Word\subsetneq\Pub\subsetneq\Ext.
\]
For every $A\in\View$, both $\Lin A$ and $\Rin A$ belong to $\Pub$. The \emph{same} functor $D=\Dpr|_{\Pub}:\Pub\to\View$ occurs in both adjunctions
\[
 \Lin\dashv D\dashv\Rin.
\]
Both adjoints are fully faithful. For $P\in\Pub$ and $A\in\View$ the natural bijections are
\begin{align*}
 \Hom_{\Pub}(\Lin A,P)&\cong \Hom_{\View}(A,DP),\\
 \Hom_{\Pub}(P,\Rin A)&\cong \Hom_{\View}(DP,A).
\end{align*}
The image of $\Lin$ up to isomorphism is $\Word$ and is coreflective in $\Pub$. The essential image of $\Rin$ is reflective there. Restriction induces the equivalence $\Word\simeq\View$ of Theorem~\ref{thm:correspondence}, but $D$ on all of $\Pub$ is not an equivalence.
\end{theorem}
\begin{proof}
In a word presentation evaluation is invertible by Corollary~\ref{cor:normal}. Thus $\Word\subseteq\Pub$, and $\Lin A$ belongs to $\Pub$. Proposition~\ref{prop:terminalquot} places $\Rin A$ there as well. The adjunction $\Lin\dashv\Dpr$ on $\Ext$ from Theorem~\ref{thm:free} restricts to $\Lin\dashv D$ by fullness. Its unit is invertible, and $\Lin D$ is the coreflection onto $\Word$.

For a primitive map $f:B\to A$ with base map $f_0$, $\Lin f$ applies its type maps letter by letter and takes $u$ to $f_0u$. It preserves the state label and the active state marginal of each letter. Indeed the pushforward of the type law acts as the identity on the state coordinate. Thus it preserves the counts and the route. It follows that
\[
 (\Rin f)_x\big(q_{B,x}(w,u)\big)=q_{A,f_0x}\big((\Lin f)_x(w,u)\big)
\]
is well defined. At the terminal world use $f_0$. As in Proposition~\ref{prop:terminalquot}, lifting the larger of two comparable descriptions and restricting its endpoint proves monotonicity. Lifting composable pairs proves preservation of multiplication. Transport, units and primitive markings are preserved by the formula. Surjectivity of $q_B$ on objects in each fibre gives functoriality.

Let $\eta_P:P\to\Rin DP$ be the map of Proposition~\ref{prop:terminalquot}. For $f:DP\to A$ the inverse of restriction sends $f$ to $(\Rin f)\eta_P$. This map restricts to $f$. Any $g:P\to\Rin A$ restricting to $f$ satisfies
\[
 g\,\ess_P=q_A\,\Lin f=(\Rin f)\eta_P\,\ess_P
\]
by uniqueness in Theorem~\ref{thm:free}, so generation forces equality. Restriction is natural in both variables, proving $D\dashv\Rin$. Since $D\Rin\cong\id$, $\Rin$ is fully faithful. The reflection onto its essential image is $\Rin D$.

To see strictness even with one state in use, fix $\theta_0\in\Theta$. Write $A,B$ for Alice and Bob and $\AAA$ for the primitive presentation in this example. Give Bob two types $b_0,b_1$ and every other player a single type, with $a$ denoting Alice's. Take a common prior concentrated at $\theta_0$ with equal mass on the two profiles. From $[A,a]$ the two full histories through Bob give the words
\[
 w_j=\big((A,a,\theta_0),(B,b_j,\theta_0)\big),\qquad j=0,1.
\]
Both end at the unique profile $u$ on $I\setminus\{B\}$, since Bob's full description names all his opponents. For two players this is exactly $u=[A,a]$. The observer list is $(A,B)$ in both cases and the counts vanish because every state marginal is $\delta_{\theta_0}$. Thus $(w_0,u)$ and $(w_1,u)$ are distinct in $\Lin\AAA$ but have the same image under $q_{\AAA}$. Corollary~\ref{cor:normal} excludes $\Rin\AAA$ from $\Word$. Yet $Dq_{\AAA}$ is invertible. Since equivalences reflect isomorphisms, $D$ cannot be an equivalence on $\Pub$. Finally the extension with unmarked copies of the letters in Proposition~\ref{prop:minimalword} belongs to $\Ext$ and fails generation.
\end{proof}

No terminality assertion is made in unrestricted $\Ext$. An evaluation map determines the required factorization on its image. Extra descriptions need not be determined by that image.

\Needspace{9\baselineskip}
\subsection{Updating the law of a quotient description}\label{sub:code}

For a fixed model, the quotient can be observed by countably many likelihood tests. This allows us to update its distribution without selecting a word from each class.

Use the model coordinates and Borel structure of Lemma~\ref{lem:borelhist}. Compact metrizability of $\Theta$ gives a countable uniformly dense family $(g_j)$ in $C(\Theta,[0,1])$. For $m\ge3$ use the tests
\[
 \ell_{jm}=(1-2/m)g_j+1/m,\qquad
 1/m\le\ell_{jm}\le1-1/m.
\]
Each test is a possible outcome of a binary public experiment. These tests are uniformly dense in $C(\Theta,[0,1])$ since $\|\ell_{jm}-g_j\|_\infty\le1/m$. For fixed $m$ every denominator is at least $1/m$.

\emph{Local continuity.} Fix an admissible likelihood $\ell$. With $\alpha_{i,t}$ the state marginal at $(i,t)$, set
\[
 b_\ell=\min_i\min_{t\in T_i}\alpha_{i,t}(\ell)>0.
\]
The minimum is positive by weak continuity, compactness of the type spaces, finiteness of the player set and admissibility. Since $|\alpha_{i,t}(f)-\alpha_{i,t}(\ell)|\le\|f-\ell\|_\infty$, all denominators for $f$ within $b_\ell/2$ of $\ell$ are at least $b_\ell/2$. At each fixed word the numerator and denominator evaluations are continuous in the uniform norm, and hence so is their finite product of ratios. This argument permits zero numerators.

\emph{Separation.} Choose a sequence of tests converging uniformly to $\ell$. If two words agree on every test, continuity gives equality at $\ell$. Doing this for every admissible $\ell$ and invoking Proposition~\ref{prop:counts} proves that
\[
 B(w)=(W_{\ell_{jm}}(w))_{j,m}
 \qquad\text{satisfies}\qquad B(w)=B(v)\ \Longleftrightarrow\ c_w=c_v .
\]
A common strictly positive lower bound over the entire family of tests is unnecessary.

\begin{proposition}[Updating the quotient law]\label{prop:code}
There is a Borel code $\kappa$ on proper completed descriptions that separates exactly the classes of $q_A$. For a fixed starting type and observer list let $\mathbb Q,\mathbb Q^\ell$ denote the prior and posterior composite laws on the common prior space. Each admissible $\ell$ gives a Borel function $\widehat W_\ell$ on the ambient code space such that
\[
 \kappa_*\mathbb Q^\ell=\widehat W_\ell\,\kappa_*\mathbb Q.
\]
\end{proposition}
\begin{proof}

Code $q_A$ by retaining the source, endpoint, the disjoint tags of Section~\ref{sub:publicquot} and the observer list, with $B(w)$ in place of $c_w$ at length at least two. Include $B(w)$ also at short lengths as redundant coordinates. Denote the resulting code on proper descriptions by $\kappa$. Every coordinate is Borel by weak continuity and the Borel word coordinates. Use the product and disjoint-union Borel structures on the ambient code space, and the trace structure on the attained codes.

For fixed admissible $\ell$, choose test indices $(j_s,m_s)$ as above, independently of the word. On the ambient space define $\widehat W_\ell$ by the limit of the selected coordinates when finite and convergent, and zero otherwise. The convergence set is Borel by the Cauchy criterion. The resulting Borel function satisfies $\widehat W_\ell\circ\kappa=W_\ell$ on all proper descriptions. Proposition~\ref{prop:worddensity} gives, for every bounded Borel $f$,
\[
 \int f\,d(\kappa_*\mathbb Q^\ell)
 =\int (f\circ\kappa) W_\ell\,d\mathbb Q
 =\int f\,\widehat W_\ell\,d(\kappa_*\mathbb Q).
\]
This argument requires neither a measurable choice of word representatives nor a claim that the attained codes form a Borel subset of the ambient space.
\end{proof}

\Needspace{10\baselineskip}
\section{Belief hierarchies and quotients}\label{sec:payoff}

Theorem~\ref{thm:main} retains the named types and recovers their beliefs of all orders. Do the beliefs in turn recover the names? The answer depends on whether the hierarchy map is injective. We describe its image, the quotient it determines, and the distinctions a public observation can erase.

\Needspace{7\baselineskip}
\subsection{Coherent hierarchies and the terminal model}\label{sub:hierarchies}

The classical hierarchy construction organizes all finite orders into a single type~\cite{bd,mz,moss}. We give the compact metric argument to specify the terminal object transported by Theorem~\ref{thm:correspondence}.

\Needspace{4\baselineskip}
\begin{definition}[Coherent hierarchy]\label{def:coherent}
For player $i$ define the space of \emph{coherent hierarchies} by
\[
 \HH_i=\{(z^r)_{r\ge0}\in\prod_{r\ge0}\HH_i^r:
             \rho_i^r(z^{r+1})=z^r\text{ for every }r\}.
\]
Here $z^r$ records order $r$, and $\rho_i^r$ discards the last order. Give $\HH_i$ its subspace topology. Write $\pi_i^r:\HH_i\to \HH_i^r$ for coordinate projection and $\pi_{-i}^r=\prod_{j\ne i}\pi_j^r$. The full hierarchy map of a model is $h_i(t)=(h_i^r(t))_{r\ge0}$.
\end{definition}

\Needspace{4\baselineskip}
\begin{lemma}[Recovery from level marginals]\label{lem:cylinders}
For every $i$, $\HH_i$ is nonempty compact metric. The map
\[
 \Lambda_i:\Delta\Big(\Theta\times\prod_{j\ne i}\HH_j\Big)\longrightarrow \HH_i,
 \qquad
 \begin{cases}
 (\Lambda_i\mu)^0=*,\\
 (\Lambda_i\mu)^{r+1}=(\id_\Theta\times\pi_{-i}^r)_*\mu
 \end{cases}
\]
is a homeomorphism.
\end{lemma}
\begin{proof}
A continuous surjection between compact metric spaces induces a surjection on probability measures. Its pushforward image is compact and contains the dense set of finitely supported measures. Induction gives surjectivity of every $\rho_i^r$. Thus every compatible finite string extends, and each $\pi_i^r$ is onto. The coherent strings form a closed subspace of a countable product of compact metric spaces.

Fix $z\in \HH_i$. In the compact domain of $\Lambda_i$ the sets
\[
 C_r=\{\mu:(\id_\Theta\times\pi_{-i}^r)_*\mu=z^{r+1}\}
\]
are closed and nonempty. Coherence gives $C_{r+1}\subseteq C_r$, so the intersection is nonempty. Cylinder sets determined by nature and one common level generate the Borel sets. They are closed under finite intersections since the largest level determines all earlier ones. The level marginals therefore determine the law uniquely. Coordinatewise continuity makes $\Lambda_i$ a continuous bijection from a compact space to a Hausdorff space.
\end{proof}

\Needspace{6\baselineskip}
\begin{theorem}[Terminal hierarchy model]\label{thm:terminal}
With $\beta_i^{\HH}=\Lambda_i^{-1}$, the model $(\HH,\beta^{\HH})$ is terminal in $\Har_{I,\Theta}$. The unique morphism from $T$ is the hierarchy map $h=(h_i)_i$. The images under $\mathcal C$ and $\mathcal H$ are terminal in the marked profile and marked word categories, respectively.
\end{theorem}
\begin{proof}
At every $t\in T_i$ and every $r\ge0$ the definition gives
\[
 (\id_\Theta\times\pi_{-i}^r)_*(\id_\Theta\times h_{-i})_*\beta_i(t)
 =h_i^{r+1}(t)
 =(\Lambda_i\beta_i^{\HH}(h_i(t)))^{r+1}.
\]
Lemma~\ref{lem:cylinders} gives the type-morphism equation. Conversely, for any type morphism $q:T\to\HH$ the same equation recursively forces $\pi_i^r q_i=h_i^r$ for all $r$. These coordinates determine $q_i$. Equivalences preserve terminal objects.
\end{proof}

The natural comparisons in Theorem~\ref{thm:update} apply for a fixed likelihood on the subcategories where it is admissible. If $\ell(\theta_0)=0$, the one-type-per-player model certain of $\theta_0$ maps to the terminal model. Its image types still assign probability one to $\theta_0$, so the signal has probability zero there. In that case the entire terminal model lies outside the domain of the update.

\Needspace{7\baselineskip}
\subsection{Quotients and redundant types}\label{sub:quotients}

A quotient of the named types must give a well-defined belief law to each class. The hierarchy map supplies such a quotient. Its classes identify types with identical hierarchies~\cite{dekel,fm,liu}.

\Needspace{4\baselineskip}
\begin{proposition}[Descent of beliefs to a quotient]\label{prop:quotient}
Let $q_i:T_i\to S_i$ be continuous surjections onto compact metric spaces and put $g_i=\id_\Theta\times q_{-i}$. There is a unique model on $S$ making $q$ a type morphism if and only if
\[
 q_i(t)=q_i(t')\quad\Longrightarrow\quad
 (g_i)_*\beta_i(t)=(g_i)_*\beta_i(t').
\]
Taking $S_i=h_i(T_i)$ identifies exactly the types that agree at every finite order.
\end{proposition}
\begin{proof}
The morphism equation forces $\beta_i^S(q_it)=(g_i)_*\beta_i(t)$. The condition makes this rule well defined. It is continuous since $q_i$ is a quotient map. For $S_j=h_j(T_j)$, the inclusion $\iota_j:S_j\hookrightarrow \HH_j$ has closed image. If $h_i(t)=h_i(t')$, Theorem~\ref{thm:terminal} gives equal laws after applying $\id_\Theta\times\prod_{j\ne i}\iota_j$. This embedding is injective on probabilities, so the two laws on $\Theta\times\prod_{j\ne i}S_j$ coincide. The coordinates of $h_i$ give the claimed identification.
\end{proof}

For finite type spaces, the following refinement computes the hierarchy quotient. It compares probabilities on observable outcomes and blocks, as in probabilistic bisimulation~\cite{baier,larsen}. Here equality is tested on the joint law of nature and all opponents' blocks. The bound below counts rounds of refinement. For general $\Theta$, each comparison can itself require equality of measures on a continuous space.

\Needspace{4\baselineskip}
\begin{corollary}[Finite type spaces]\label{cor:finitequot}
For finite $T_i$, start with the indiscrete partition $\mathcal P_i^0=\{T_i\}$. For $r\ge0$ let $q_j^r:T_j\to\mathcal P_j^r$ send a type to its block and use the rule
\[
 t\sim_i^{r+1} t'
 \ \Longleftrightarrow\
 (\id_\Theta\times q_{-i}^r)_*\beta_i(t)
   =(\id_\Theta\times q_{-i}^r)_*\beta_i(t').
\]
Let $\mathcal P_i^{r+1}$ be its classes. Round $r$ gives equality of order-$r$ beliefs. The partitions stabilize after at most $\sum_i(|T_i|-1)$ strict refinement rounds and give the coarsest partitions through which the beliefs descend.
\end{corollary}
\begin{proof}
At order zero every type has the same belief. If the blocks at round $r$ are the fibres of $h_j^r$, replacing each block by its common value turns the next test into equality of $h_i^{r+1}$. Truncation implies refinement. Each strict round increases the total number of blocks by at least one. At stabilization Proposition~\ref{prop:quotient} applies. Every quotient carrying descended beliefs preserves all $h_i^r$ by~\eqref{eq:mainidentity}, so it refines the stable partition.
\end{proof}

\Needspace{7\baselineskip}
\subsection{Which distinctions can evidence erase?}\label{sub:hierupdate}

Write $t\sim_i^r t'$ if $h_i^r(t)=h_i^r(t')$ and write $\sim_i^{z,r}$ for the corresponding relation after the observation. These relations compare types within a fixed model.

\Needspace{4\baselineskip}
\begin{proposition}[Effect of evidence on belief orders]\label{prop:orders}
At every finite order $r$, $\sim_i^r$ refines $\sim_i^{z,r}$. If
$\beta_i(t)(\{(\theta,v)\in X_i:\ell(\theta)=0\})=0$ for every $i,t$, the relations are equal at every order. In particular, strictly positive likelihoods leave all these partitions unchanged.
\end{proposition}
\begin{proof}
The order-zero assertion is immediate. Suppose that at order $r$ each posterior map factors through the corresponding prior map, say $h_j^{z,r}=u_j h_j^r$. These factors on the compact images are continuous since a continuous surjection from a compact space onto a Hausdorff space is a quotient map. Write $u_{-i}=\prod_{j\ne i}u_j$. For $\lambda=h_i^{r+1}(t)$ we have
\[
 h_i^{z,r+1}(t)=(\id_\Theta\times u_{-i})_*
 \left(\frac{\ell(\theta)\,\lambda}{\int\ell(\theta)\,d\lambda}\right).
\]

This depends only on $\lambda$, giving the next factorization. Conversely, suppose that each prior gives $\{\ell=0\}$ mass zero. Put $w=1/\ell$ on $\{\ell>0\}$ and zero elsewhere. The identity $w\,\beta_i^z(t)=\beta_i(t)/Z_i(t)$ follows from~\eqref{eq:typeupdate} and the null-set assumption. For any projection $P$ to a finite belief level retaining $\theta$, we have
\[
 P_*\big((w\wedge m)\beta_i^z(t)\big)=(w\wedge m)P_*\beta_i^z(t).
\]
Monotone convergence on each Borel set gives the identity for $w$. In particular, at every level the integral of $w$ is $1/Z_i(t)<\infty$.

At order zero the reverse maps are trivial. Given maps $v_j$ recovering the prior order-$r$ beliefs from posterior beliefs, set $v_{-i}=\prod_{j\ne i}v_j$. Apply the preceding identity with $P=\id_\Theta\times\prod_{j\ne i}h_j^{z,r}$ and $\lambda^z=P_*\beta_i^z(t)$. Then
\[
 h_i^{r+1}(t)=(\mathrm{id}\times v_{-i})_*
 \left(\frac{w\,\lambda^z}{\int w\,d\lambda^z}\right),
 \qquad \int w\,d\lambda^z=1/Z_i(t).
\]
Thus the prior map is constant on posterior fibres. The continuous surjection from the compact type space to its Hausdorff posterior image is a quotient map, so the induced reverse map is continuous even when $w$ is unbounded. This closes the induction.
\end{proof}

For a likelihood strictly positive on compact $\Theta$, the inverse reweighting can itself be implemented by the continuous likelihood $\min_\Theta\ell/\ell$. The previous proposition also covers likelihoods that vanish on null sets, even when this reciprocal is unbounded.

\Needspace{4\baselineskip}
\begin{example}[Agreement before and after evidence]\label{ex:agreement}

In Example~\ref{ex:bits} both Alice types give probability $1/2$ to $\theta=1$, but they assign probabilities $1$ and $0$ to agreement of the opponents' forecasts. They are separated at order two. Let us compare a noisy observation with a revealing one.

Now take $L(z\mid1)=3/4$ and $L(z\mid0)=1/4$. Both Alice types revise their probability of $\theta=1$ to $3/4$. For either opponent, the forecast rises from $1/4$ to $1/2$ at bit $0$ and from $3/4$ to $9/10$ at bit $1$. Agreement still occurs exactly when the bits agree. The two conditional probabilities of agreement remain $1$ and $0$.

For the revealing signal $\ell=\mathbf1_{\{1\}}$, both forecasts become $1$ at every type. Every player then has a unique first-order belief across their types. Inductively each next-order law is concentrated at state $1$ and the unique tuple of lower-order beliefs. Thus Alice's two types agree at every posterior order, although their surviving labelled outcomes are different. The named types and their posterior laws are still recovered by Theorem~\ref{thm:update}.
\end{example}

In the finite refinement of Corollary~\ref{cor:finitequot}, the first round separates Bob's two types and Carol's two types. The second separates Alice's types by agreement. After revelation, every player's partition stays indiscrete. In general a public update can merge stable classes but cannot split them, by Proposition~\ref{prop:orders}.

\Needspace{7\baselineskip}
\subsection{Merging names before or after an update}\label{sub:merger}

The preceding example started with distinct hierarchies that became equal. If types already have the same hierarchy, we can instead pass to the quotient first. The next calculation illustrates the naturality of Theorem~\ref{thm:main} on such a quotient.

\Needspace{4\baselineskip}
\begin{example}[Reconstruction and a merger of types]\label{ex:merge}
Alice has one type $a$. Bob has two types $b_0,b_1$ with identical laws. Suppose Alice's expectations on the three full-description indicators are
\[
 \begin{array}{c|ccc}
 d &(H,b_0)&(H,b_1)&(L,b_1)\\ \hline
 \E_a(\mathbf1_{\{d\}})&1/6&1/3&1/2
 \end{array}
\]
By Lemma~\ref{lem:riesz} the recovered law is
\[
 \beta_A(a)=\tfrac16\delta_{(H,b_0)}+\tfrac13\delta_{(H,b_1)}
                     +\tfrac12\delta_{(L,b_1)} .
\]
Reapplying $\mathcal C$ recovers these three full descriptions and their evaluations. Merging Bob's types into $b$ gives equal masses at $(H,b)$ and $(L,b)$. The word map replaces every occurrence of $b_0$ or $b_1$ by $b$.

For $\ell(H)=3/4$ and $\ell(L)=1/4$, updating gives
\[
 Z_a=\tfrac12,\qquad
 (\mu_a^z(\{d\}))_d
 =\frac{(\tfrac16\cdot\tfrac34,\ \tfrac13\cdot\tfrac34,\ \tfrac12\cdot\tfrac14)}{1/2}
 =(\tfrac14,\tfrac12,\tfrac14).
\]
Merging now gives $(3/4,1/4)$ on $H,L$, exactly the update of the merged prior $(1/2,1/2)$. The expectation of $\mathbf1_{\{H\}}$ rises from $1/2$ to $3/4$ in either order.
\end{example}

\Needspace{9\baselineskip}
\begin{example}[A continuous model and a non-injective type morphism]\label{ex:continuous}

Let $J=[1/4,3/4]$, let $\nu$ be uniform on $J$, and let $u$ be uniform on $\{0,1\}$. The state is $H$ or $T$ with equal probabilities. Conditional on the state, Alice and Bob draw their types $(p,b)\in J\times\{0,1\}$ independently, with laws $\nu_H\otimes u$ and $\nu_T\otimes u$ in the two states, respectively, where
\[
 d\nu_H(r)=2r\,d\nu(r),\qquad d\nu_T(r)=2(1-r)\,d\nu(r).
\]
Both densities integrate to one. Bayes' rule gives probability $p$ of $H$ at own type $(p,b)$. For the opponent's type $(r,b')$ the law of nature and the opponent's type is
\[
 \beta_i(p,b)=p\,\delta_H\otimes(\nu_H\otimes u)+(1-p)\,\delta_T\otimes(\nu_T\otimes u).
\]
The right side is independent of the player's own bit $b$. The factor $u$ is the law of the opponent's bit $b'$. The kernel varies weakly continuously.
Dropping the redundant bit by $f_i(p,b)=p$ pushes this law to the kernel obtained by deleting $u$. It is therefore a type morphism. Its unique extension replaces every letter $(i,(p,b),\theta)$ by $(i,p,\theta)$ and drops the bits at the final endpoint.

For $\ell(H)=3/4$ and $\ell(T)=1/4$, the posterior probability of $H$ is $3p/(1+2p)$ in either model. At $p=1/2$, Alice's posterior law for Bob's $r$ has density $r+1/2$ relative to $\nu$. Her posterior expectation of his forecast is
\[
 \int_J \frac{3r}{1+2r}\,(r+1/2)\,d\nu(r)
 =\frac32\int_J r\,d\nu(r)=\frac34 .
\]
Here the morphism drops a redundant type coordinate. In contrast, the quotient of Proposition~\ref{prop:terminalquot} identifies descriptions within a fixed model and leaves every type in the base unchanged.
\end{example}

\Needspace{12\baselineskip}
\section{Global transitions and local observations}\label{sec:global}

In Section~\ref{sec:expect} we fixed a public outcome and updated each type. For a private observation that procedure would tell the other players too much. They may know what experiment took place while remaining uncertain about its outcome. We first describe the experiment on the whole world and then condition on what each player can distinguish.

\Needspace{7\baselineskip}
\subsection{The probability operators supplied by a presentation}\label{sub:operators}

The terminal world $1$ has $p_1=\id_{\W}$. By Definition~\ref{def:hist},
\[
 \mathsf{Hist}_2(1)\cong\int_{x\in\W}\W_x .
\]
A local description $a$ at $x$ thus occurs globally as the pair $(x,a)$. Retaining $x$ records whose description it is. A probabilistic realization has a different role. It specifies a state of nature and a type for every player. Put
\[
 \Omega=\Theta\times T_I,\qquad X=(\theta,v),\qquad \pi_i X=v_i .
\]
At $a=[i,t]$ let $\iota_{i,t}:X_i\to\Omega$ insert the known coordinate $t$. The expectation already determines a law $b_i(t)$ on this common space. For $f\in C(\Omega)$,
\begin{equation}\label{eq:installed-belief}
 b_i(t)f:=\int f\,db_i(t)
 =\E_a(f\circ\iota_{i,t}\circ k_a),\qquad b_i(t)=(\iota_{i,t})_*\beta_i(t).
\end{equation}
This follows from Lemma~\ref{lem:riesz}. Weak continuity in $t$ follows from weak continuity of $\beta_i$ and uniform continuity of $f$. Players can assign different probabilities to the same events. No distribution on the set of actual realizations is needed here.

Write $K:X_0\rightsquigarrow X_1$ for a probability kernel. We use Feller kernels, so $K^*f(x)=\int f(y)K(x,dy)$ is continuous for continuous $f$. Kernels act on laws by integration, with the rightmost map applied first. We identify a function with its point-mass kernel. Since $b_i(t)$ is supported on the cell $\pi_i^{-1}(t)$,
\begin{equation}\label{eq:belief-idemp}
 \pi_i b_i=\id_{T_i},\qquad
 \mathsf P_i=b_i\pi_i,\qquad \mathsf P_i^2=\mathsf P_i .
\end{equation}
The idempotent $\mathsf P_i$ sends a realization to the player's belief there. The space $P_i$ of marked singletons and the operator $\mathsf P_i$ have distinct roles. On claims $\mathsf P_A^*\mathsf P_B^*f$ gives Alice's expectation of Bob's forecast of $f$. Joint beliefs still require the common draw of Section~\ref{sub:jointreading}.

\Needspace{9\baselineskip}
\subsection{Two forecasts of the same future law}\label{sub:bayes-square}

Let $K:\Omega\rightsquigarrow\Omega'$ describe one global change, where $\Omega'=\Theta\times T'_I$ has new type coordinates $\pi_i'$. The transition $K$ is additional data. It specifies what happens, while $\pi'_i$ specifies what player $i$ observes. A proposed target model supplies $b'_i$ as in~\eqref{eq:installed-belief}.

Fix $i$ and an old type $t$. Draw $X$ under $b_i(t)$, then $Y$ under $K(X)$, and write $U_i=\pi_i'Y$. The predicted laws of $Y$ and $U_i$ are respectively
\[
 \nu_t=K b_i(t),\qquad q_t=(\pi'_i)_*\nu_t=Q_i(t).
\]
Before learning $U_i$, the player can either forecast a claim about $Y$ directly or average the forecasts they will make at the possible new types.

\Needspace{14\baselineskip}
\begin{proposition}[Bayesian consistency]\label{prop:bayes-square}
For each player the following are equivalent.
\begin{enumerate}
\item For every $t$ and $f\in C(\Omega')$, $\nu_t f=\nu_t((\mathsf P_i')^* f)$.
\item The kernel identity $\mathsf P'_i K\mathsf P_i=K\mathsf P_i$ holds.
\item The local and global forecasts agree in the following commuting square.
\begin{equation}\label{eq:bayes-square}
\begin{CD}
 T_i @>{b_i}>> \Omega\\
 @V{Q_i}VV @VV{K}V\\
 T_i' @>>{b_i'}> \Omega'
\end{CD}
\qquad Q_i=\pi_i' K b_i .
\end{equation}
\item For every $t$, $u\mapsto b'_i(u)$ is a conditional law of $Y$ given $U_i$ under $\nu_t$.
\end{enumerate}
Transitions satisfying these conditions for every player compose, and the induced type transitions compose in the same order.
\end{proposition}
\begin{proof}
Continuous claims determine laws. Thus (1) says $\mathsf P_i' Kb_i=Kb_i$, which is (3). Composing on the right by $\pi_i$ gives (2), and composing (2) by $b_i$ recovers (3). The square says $\nu_t=\int b_i'(u)q_t(du)$. Since each $b_i'(u)$ lives on its own cell, restricting the mixture to records in a Borel set $B$ gives
\begin{equation}\label{eq:condition-cell}
 \int_{\{\pi_i'y\in B\}} f(y)\,\nu_t(dy)
    =\int_B b_i'(u)f\,q_t(du).
\end{equation}
This is (4), and taking $B=T'_i$ gives the converse. For a second consistent transition $L$, $LKb_i=Lb_i'Q_i=b_i''Q'_iQ_i$. Applying $\pi_i''$ gives the claimed type transition. Identities satisfy the square.
\end{proof}

For a deterministic $K(\theta,v)=(\theta,(q_jv_j)_j)$ the square reduces to~\eqref{eq:typemorphism}. General consistent kernels enlarge the class of arrows on realizations. The equivalence of Theorem~\ref{thm:main} still concerns the original type morphisms. By Proposition~\ref{prop:readings}, such a morphism preserves every belief order at the image of each type.

Why require the identity in (2) only after $\mathsf P_i$? Full commutation $\mathsf P_i' K=K\mathsf P_i$ would imply $\pi'_iK=Q_i\pi_i$. Two realizations with the same old type would then predict exactly the same distribution of the new record. This would preclude learning about their difference. Appendix~\ref{app:mechanisms} quantifies the distinction and tests whether a single transition can explain given revisions.

\Needspace{7\baselineskip}
\subsection{When composition forces conditioning}\label{sub:compositionforces}

In a finite model~\eqref{eq:condition-cell} at $B=\{u\}$ forces
\begin{equation}\label{eq:finite-target}
 b_i'(u)(y)=\frac{\mathbf1_{\{\pi_i'y=u\}}\nu_t(y)}{q_t(u)}
 \qquad \text{if }q_t(u)>0.
\end{equation}
If several old types can lead to $u$, these answers must agree. Agreement suffices, since summing the restrictions recovers the mixture. We next derive the rule without postulating agreement of forecasts.

For this argument a finite frame consists of a nonempty finite realization space and a surjective record map $\pi$ for one observer. A belief assigns a law of full support to each record cell. Allow all stochastic transitions $K$ satisfying \emph{coverage} and \emph{recall}. Every new realization has a positive transition from some old realization, and there is a map $r$ with $r(\pi'y)=\pi x$ whenever $K(y\mid x)>0$. These conditions are stable under composition. The intermediate frames below may have arbitrary cells.

\Needspace{8\baselineskip}
\begin{theorem}[Conditioning from composition and transport]\label{thm:functorial-bayes}
There is a unique rule $\Phi_K$ taking old beliefs to new beliefs on all these frames such that identities act trivially, $\Phi_{LK}=\Phi_L\Phi_K$, and $\Phi_K$ acts by ordinary pushforward when $r$ is bijective. It is~\eqref{eq:finite-target}. For multiple observers the conclusion holds if the rule commutes with retaining just one observer's record map and beliefs on the same realization spaces.
\end{theorem}
\begin{proof}
Under coverage and recall, every $y$ in cell $u$ has positive predicted mass from the unique old type $r u$. Formula~\eqref{eq:finite-target} gives a unique consistent target with full support in each cell. Proposition~\ref{prop:bayes-square} gives composition by uniqueness. For bijective $r$ the new record is determined, proving transport.

For uniqueness factor $K$ through the frame on $\Omega'$ with coarse record $r\pi'$. The first step transports the old laws to $\nu_t$. The second arrow $J$ leaves the realization fixed and reveals the finer record $\pi'$. Write $c=\Phi_J(\nu)$. On each fine cell $u$ resample from the normalized restriction of $\nu_{ru}$ to that cell. This defines a stochastic matrix $H$ preserving the fine and coarse records. It fixes each $\nu_t$, since the restrictions recombine with their original masses. It satisfies coverage by full support.

The same matrix acts on the coarse and fine frames, giving $JH_{\rm coarse}=H_{\rm fine}J$. Transport on both sides and composition give
\[
 c=\Phi_J(H_{\rm coarse}\nu)=H_{\rm fine}\Phi_J(\nu)=H_{\rm fine}c .
\]
On cell $u$ the last operation sends every law to the normalized restriction. Thus $c_u$ must equal it. The single-observer argument applies to each retained coordinate under the stated compatibility.
\end{proof}

The resampling step uses the availability of all covered arrows with recall. Terminality by itself supplies no such family of operations.

\Needspace{8\baselineskip}
\subsection{A continuous posterior from local predictions}\label{sub:continuous-target}

Return to compact metric Harsanyi spaces. Fix the old model, $K$ and the new type spaces. We seek the target laws. An individual record can have mass zero, and different old types can approach the same record. Continuous conditional probabilities must resolve both issues at once.

Fix $i$, let $S=T_i'$ and put $D_i=\overline{\bigcup_t\supp q_t}\subseteq S$. Write $\mu f=\int f\,d\mu$. For $h\in C(S)$ nonnegative with $q_t h>0$, form the law
\begin{equation}\label{eq:local-prediction}
 B(t,h)f=\frac{\nu_t((h\circ\pi_i')f)}{q_t h}.
\end{equation}
This conditions with a continuous weight concentrated near the record of interest. Compare laws on $\Omega'$ in the bounded Lipschitz distance
\[
 d_{\rm BL}(\mu,\eta)=
 \sup_{\|f\|_\infty\le1,\ \operatorname{Lip}(f)\le1}|\mu f-\eta f|.
\]
It metrizes weak convergence. Lipschitz functions are uniformly dense in continuous functions on a compact metric space, and the displayed test class is compact in the uniform norm by Arzel\`a--Ascoli. Define
\begin{equation}\label{eq:oscillation}
 \omega_i(\delta)=
 \sup_{\operatorname{diam}(\supp h\cup\supp g)<\delta}
 d_{\rm BL}\big(B(t,h),B(s,g)\big),
\end{equation}
where the supremum ranges over all old types $t,s$ and tests $h,g$ with positive denominators. Allowing $s\ne t$ compares different routes to the same record.

\Needspace{10\baselineskip}
\begin{theorem}[Continuous posterior laws]\label{thm:continuous-target}
A consistent continuous target exists exactly when $\omega_i(\delta)\to0$ as $\delta\downarrow0$ for every player. Its laws are uniquely determined on $D_i$, with exact modulus
\[
 \omega_i(\delta)=
 \sup_{\substack{u,v\in D_i\\d_S(u,v)<\delta}}
 d_{\rm BL}\big(b_i'(u),b_i'(v)\big).
\]
If $D_i=T_i'$ for all $i$, the target marked word presentation is determined up to canonical isomorphism.
\end{theorem}
\begin{proof}
\emph{Necessity and uniqueness.}
By~\eqref{eq:condition-cell}, $B(t,h)$ is the mixture of $b_i'(u)$ with mixing law $h q_t/(q_t h)$. Integrating the difference of two such laws against the product of their mixing laws bounds~\eqref{eq:oscillation} by the displayed modulus. It tends to zero by uniform continuity. Every neighbourhood of $u\in D_i$ meets some $\supp q_t$, so it admits a continuous nonnegative weight supported there with positive denominator. As the neighbourhood shrinks, the mixtures converge to $b_i'(u)$. This proves uniqueness. Approximating two points at distance strictly below $\delta$ with tests whose combined supports still have diameter below $\delta$ gives the reverse bound.

\emph{Construction.}
Assume the test holds. At $u\in D_i$ choose tests supported in shrinking balls about $u$, allowing the old types to vary. Their laws are Cauchy by~\eqref{eq:oscillation} and converge by compactness of $\Delta(\Omega')$. Interleaving two sequences proves independence of the choices. Call the limit $c(u)$. Its record marginal is $\delta_u$, and the same comparison at two distinct points proves continuity.

\emph{Recovery of the prediction.}
Choose a finite continuous partition of unity $(h_k)$ on $S$ with supports of diameter less than $\delta$. For fixed $t$,
\[
 \nu_t=\sum_{k:q_t h_k>0}(q_t h_k) B(t,h_k).
\]
For $u\in D_i\cap\supp h_k$, comparison with shrinking tests at $u$ gives $d_{\rm BL}(B(t,h_k),c(u))\le\omega_i(\delta)$ whenever $q_t h_k>0$. Integrate against $h_k q_t$ and sum. For each bounded Lipschitz test in the defining class,
\[
 \left|\nu_t f-\int c(u)f\,q_t(du)\right|\le\omega_i(\delta).
\]
Pass to the limit to obtain the square for every old type.

\emph{Extension.}
Delete the own coordinate from $c(u)$ to obtain $a(u)\in\Delta(\Theta\times T'_{-i})$. For $v\notin D_i$ take a mixture of $a(u_k)$ along a dense sequence $(u_k)$ in $D_i$, with weights proportional to
\[
 2^{-k}\big(2d_S(v,D_i)-d_S(v,u_k)\big)_+ .
\]
The sum of these unnormalized weights converges uniformly and is positive off $D_i$. As $v$ tends to a point of $D_i$, all points carrying positive weight approach it. This gives a continuous extension. Reinsert the known type $v$ to obtain $b_i'(v)$. The extension has no effect on the mixture identity. Deleting the own coordinate gives the new Harsanyi laws, so Theorem~\ref{thm:correspondence} proves the final assertion.
\end{proof}

\Needspace{7\baselineskip}
\subsection{Which observations work for every prior?}\label{sub:all-priors}

The last theorem tests a specified model. If we vary the prior while fixing a deterministic observation, the answer becomes a property of its fibres.

\Needspace{7\baselineskip}
\begin{theorem}[Continuity for every full-support prior]\label{thm:universal-observation}
Let $p:X\to S$ be a continuous surjection of nonempty compact metric spaces. Every full-support probability $\mu$ on $X$ admits a continuous conditional law $c(u)$ supported on $p^{-1}(u)$ with $\int c(u)\,(p_*\mu)(du)=\mu$ if and only if every $u$ with a nonsingleton fibre is isolated in $S$.
\end{theorem}
\begin{proof}
If the condition holds, normalize the restriction of $\mu$ on each isolated fibre, which is open and has positive mass. Elsewhere use the point mass on the unique point of the fibre. At a nonisolated $u$ any subsequential weak limit along $u_k\to u$ pushes forward to $\delta_u$ and must be that point mass. Compactness gives continuity. The isolated points are countable, so summing over them and using $c(p(x))=\delta_x$ on the complement proves the mixture identity.

Conversely suppose a nonisolated $u$ has a nonsingleton fibre. Choose distinct $u_k\ne u$ tending to $u$ and lifts $x_k$. Pass to a subsequence with $x_k\to a$, then choose $b\ne a$ over $u$. Take a full-support probability $\lambda$ on $X$, for instance a positive mixture of atoms on a countable dense set. By disjointness pass to a further subsequence with $\lambda(p^{-1}(u_k))\le4^{-k}$. Normalize
\[
 \lambda+\delta_b+\sum_{k\ge1}2^{-k}\delta_{x_k}.
\]
The resulting law still has full support. At $u_k$ the conditional mass on $x_k$ is at least $(1+2^{-k})^{-1}$, so the conditionals converge to $\delta_a$. The conditional at $u$ must give positive mass to $b$. Both statements follow by restriction to positive-mass fibres and contradict continuity.
\end{proof}

In particular, when $S$ has no isolated points, continuity for every full-support prior forces $p$ to be injective. A specified prior can admit continuous conditionals on much larger fibres.

\Needspace{8\baselineskip}
\subsection{Who learns the outcome?}\label{sub:signal-laws}

A signal with several recipients illustrates how to specify $K$. Give each player a compact metric signal space $S_j$ with full-support reference probability $\lambda_j$. At $x=(\theta,v)$ draw a tuple $s$ with continuous density $L(x,s)\ge0$ relative to $\bigotimes_j\lambda_j$, normalized for each $x$. The output is
\[
 Y(x,s)=\big(\theta,((v_j,s_j))_{j\in I}\big).
\]
The messages can be correlated. For the new type $(t,z)$ of player $i$, integrate out the other messages and set
\[
 A_f(t,z)=\int b_i(t)(dx)\int
 f\big(Y(x,(z,s_{-i}))\big)L(x,(z,s_{-i}))\,\lambda_{-i}(ds_{-i}),
 \qquad \lambda_{-i}=\bigotimes_{j\ne i}\lambda_j ,
\]
where $z$ occupies coordinate $i$. If $A_1$ is everywhere positive, the unique continuous answer is
\[
 b'_i(t,z)f=A_f(t,z)/A_1(t,z).
\]
Indeed the numerator and denominator are continuous by compactness and weak continuity. The own record is fixed, and mixing against $A_1(t,z)\lambda_i(dz)$ recovers $K b_i(t)$. Every record belongs to $D_i$.

For a message shared by a group, draw it once and copy it into the records of the recipients. Other players retain their old records and average over that message. For a finite public message with state likelihood $\ell_z$, let $R$ forget the messages. Restricting~\eqref{eq:condition-cell} to the branch $z$ gives, whenever $Z_i(t)>0$,
\begin{equation}\label{eq:public-branch}
 R_*b_i'(t,z)(dx)=\frac{\ell_z(\theta)}{Z_i(t)}\,b_i(t)(dx).
\end{equation}
Removing the own coordinate gives exactly~\eqref{eq:typeupdate}. All opponents' records carry the same $z$ on this branch, so deleting the common label identifies its iterated beliefs with the posterior readings in Theorem~\ref{thm:main}. Even if we are given only one admissible likelihood $\ell$, the binary experiment with probabilities $\ell/2$ and $1-\ell/2$ has both branches of positive probability at every type. The factor $1/2$ cancels on the first branch, realizing the required update without any assumption on the probability of $1-\ell$.

The new type coordinates specify which outcomes each player can distinguish. This construction adds no observation label to a composite word. The quotient of Section~\ref{sub:publicquot} was designed for public likelihoods and need not preserve the information required by a private experiment.

\Needspace{12\baselineskip}
\section{The first affected order and the reach of private information}\label{sec:reach}

How far can a private observation change the beliefs of players who receive no message? There are two questions. At what order does anyone first learn something relevant to the hierarchy? Once that happens, how many more orders can another player's hierarchy remain unchanged?

Throughout this section $K$ is consistent, $D_i=T_i'$ for each $i$, and continuous recall maps $r_i:T_i'\to T_i$ satisfy
\begin{equation}\label{eq:global-recall}
 R(\theta,u)=(\theta,(r_i u_i)_{i\in I}),\qquad RK=\id_\Omega .
\end{equation}
Thus $R(Y)=X$ almost surely from every $X$. Nature stays fixed and each new type determines the player's old type. A common prior will be imposed only where stated. These conditions concern the experiment with all its possible records, before a particular outcome is fixed.

\Needspace{7\baselineskip}
\subsection{Two ways a forecast can change}\label{sub:twochanges}

For $n\ge1$ write $Z_i^n=\Theta\times\prod_{j\ne i}\HH_j^{n-1}$. Definition~\ref{def:readings} and~\eqref{eq:installed-belief} give
\[
 d_i^n(\theta,v)=(\theta,(h_j^{n-1}(v_j))_{j\ne i}),\qquad
 h_i^n(t)=(d_i^n)_* b_i(t).
\]
At order one $d_i^1$ records nature. At order two it also records all opponents' first-order laws, evaluated jointly at the same realization. At each order $h_i^n$ gives player $i$'s law of that object. Primes denote the new model on the same spaces of belief orders. Order $n$ changes for $i$ at $u$ if $h_i^{\prime n}(u)\ne h_i^n(r_i u)$.

Choose a continuous claim $\varphi$ on $Z_i^n$ and write $f=\varphi\circ d_i^n$ and $f'=\varphi\circ d_i^{\prime n}$. Put $m(t)=b_i(t)f$ and $m'(u)=b_i'(u)f'$. At $t=r_i u$ insert the intermediate forecast $b'_i(u)(f\circ R)$ to get
\begin{equation}\label{eq:two-changes}
\begin{aligned}
 m'(u)-m(t)
 &=\underbrace{\int(f'-f\circ R)\,db'_i(u)}_{\text{change in the object evaluated}}\\[2pt]
 &\quad+\underbrace{\int f\,d\big(R_*b'_i(u)-b_i(t)\big)}_{\text{change in the weights on old realizations}} .
\end{aligned}
\end{equation}
The first term compares two claims using the same probabilities. The second compares two probabilities using the same claim. At the first affected order all lower readings still agree, so $d_i^{\prime n}=d_i^n\circ R$. The first term is then zero. At the next order it can be the entire effect.

Return to Section~\ref{sub:forecast}. Suppose Bob alone hears the binary signal, with likelihoods $3/4$ at $H$ and $1/4$ at $T$ for the first message and complementary likelihoods for the second. Alice retains her old type. By the square and~\eqref{eq:global-recall}, $R_*b'_A(x)=b_A(x)$. Yet at $x$ she knows $H$, so she assigns the first message probability $3/4$ even conditional on Bob having type $c$. At $c$ his possible new forecasts are $3/4$ and $1/4$. At $b$ he remains certain of $H$. Alice's estimate of his forecast therefore becomes
\[
 \frac12+\frac12\left(\frac34\cdot\frac34+\frac14\cdot\frac14\right)=\frac{13}{16}.
\]
Her old estimate was $3/4$, and after hearing the first message publicly it would be $7/8$. The private experiment changes the object of her forecast even though her weights on old realizations stay fixed.

\Needspace{8\baselineskip}
\subsection{Detecting the first change from the old model}\label{sub:first-order}

Fix $i,t$ and use the law $X\sim b_i(t)$, $Y\sim K(X)$, $U_i=\pi'_iY$. For $\varphi\in C(Z_i^n)$ and $g\in C(T_i')$ define
\begin{equation}\label{eq:record-test}
 C_{i,t}^n(\varphi,g)=
 \operatorname{Cov}\big(\varphi(d_i^n(X)),g(U_i)\big).
\end{equation}
Varying both functions tests independence of the old joint object and the new record at that type. Indeed finite sums of products are dense in continuous functions on the compact product. Testing the opponent marginals separately could miss a change in their dependence.

\Needspace{7\baselineskip}
\begin{theorem}[First affected order]\label{thm:first-order}
The first order at which any player's hierarchy changes is the least $n\ge1$ for which some test~\eqref{eq:record-test} is nonzero. At that order precisely the players with such a witness change. If all tests vanish, every finite order is unchanged.
\end{theorem}
\begin{proof}
Assume agreement at all lower orders, vacuously for $n=1$. Then $f'(Y)=f(X)$ almost surely. By~\eqref{eq:condition-cell}, $m'(U_i)$ is the conditional mean of $f(X)$ given $U_i$, whereas $m(t)$ is its mean. Since $r_iU_i=t$ almost surely,
\[
 C_{i,t}^n(\varphi,g)=
 \int \big(m'(u)-m(r_i u)\big)g(u)\,Q_i(t,du).
\]
Agreement forces all these covariances to vanish. Conversely, if they vanish for all $t$ and tests, put $g=m'-m\circ r_i$, continuous by Proposition~\ref{prop:readings}. The integral of its square is zero. Hence $g$ vanishes on every $\supp Q_i(t)$ and by density on all of $T_i'$. Continuous claims separate laws. This proves the induction step.
\end{proof}

Only the proof uses the new forecasts. The test itself uses the old model and the specified experiment. After the first change the first term in~\eqref{eq:two-changes} may be nonzero, so the same test alone need no longer detect later changes.

\Needspace{10\baselineskip}
\begin{corollary}[Observations invisible to the hierarchy]\label{cor:invisible}
Every test~\eqref{eq:record-test} vanishes if and only if $h\circ r:T'\to\HH$ is a type morphism to the terminal hierarchy model of Theorem~\ref{thm:terminal}. Equivalently, with $G_i=\id_\Theta\times h_{-i}$, for every $i,u$ one has
\[
 (G_i)_*(\id_\Theta\times r_{-i})_*\beta_i'(u)
   =(G_i)_*\beta_i(r_i u).
\]
If every old hierarchy map $h_j$ is injective, this is equivalent to $r:T'\to T$ itself being a type morphism.
\end{corollary}
\begin{proof}
By Theorem~\ref{thm:first-order} all tests vanish exactly when $h'=h\circ r$. By terminality $h'$ is the unique type morphism into $\HH$. The displayed equality is the morphism equation for $h\circ r$, using that $h$ is a morphism. In the injective case $G_i$ is a compact embedding, so its pushforward is injective on laws.
\end{proof}

Thus an observation can reveal a redundant name while leaving all belief orders unchanged. The corollary tests what remains after the quotient in Proposition~\ref{prop:quotient}.

\Needspace{8\baselineskip}
\subsection{Why one further order suffices}\label{sub:propagate}

In this subsection assume a common prior, a probability $\lambda$ on $\Omega$ with $\mathsf P_i\lambda=\lambda$ for each $i$. By the own-cell property this says $b_i$ gives its conditional laws given $\pi_i$, as in~\eqref{eq:condition-cell}. Assume each marginal $(\pi_i)_*\lambda$ has full support. The support of $\lambda$ itself may be smaller than $\Omega$.

\Needspace{10\baselineskip}
\begin{theorem}[Propagation by one order]\label{thm:propagate}
Under these common-prior assumptions, let $n$ be the first affected order. Every player changes at some type at order $n$ or $n+1$. For each player unchanged through $n$, the set of new types changing at $n+1$ has positive probability under $K\lambda$.
\end{theorem}
\begin{proof}
\emph{One probability space.}
Draw $X\sim\lambda$, $Y\sim K(X)$ and put $V_j=\pi_jX$, $U_j=\pi'_jY$. The new law $\lambda'=K\lambda$ is a common prior since
\[
 \mathsf P_i'\lambda'=\mathsf P_i'K\mathsf P_i\lambda
 =K\mathsf P_i\lambda=\lambda'.
\]
Every new type marginal has full support. Indeed a nonempty open set meets some $\supp Q_i(t)$ by dense reachability. Choose a nonnegative continuous function supported in the open set and positive at a point of this intersection. Its integral under $Q_i(t)$ is positive. Weak continuity then gives positive integral on an open set of old types, which has positive probability.

\emph{A change that cannot cancel in the average.}
Take a player $i$ and a continuous claim $\varphi$ witnessing an order-$n$ change. Write $M=m(V_i)$ and $M'=m'(U_i)$ as in Section~\ref{sub:twochanges}. These are conditional means of the same variable $\varphi(d_i^n(X))$ given $V_i$ and $U_i$. Recall gives $\E[M'\mid V_i]=M$. Positive and negative revisions may cancel in the mean, but $\E[M(M'-M)]=0$ gives
\begin{equation}\label{eq:squared-revision}
 \E[(M')^2]-\E[M^2]=\E[(M'-M)^2]>0 .
\end{equation}
The inequality is strict because the continuous difference $m'-m\circ r_i$ is nonzero somewhere and the new type marginal has full support.

\emph{The same change from another viewpoint.}
For any $j\ne i$ the order-$(n+1)$ object contains $i$'s order-$n$ law. Thus
\[
 F(\theta,(\xi_k)_{k\ne j})=\left(\int\varphi\,d\xi_i\right)^2
\]
is a continuous claim on $Z_j^{n+1}$. Its old and new values are $M^2$ and $(M')^2$. Averaging player $j$'s estimates under the respective common priors gives
\begin{equation}\label{eq:other-square}
 \E\!\left[h_j^{\prime\,n+1}(U_j)F-h_j^{n+1}(V_j)F\right]
   =\E[(M'-M)^2]>0 .
\end{equation}
The estimate increases on a set of positive probability. Player $i$ already changed at order $n$.
\end{proof}

The common prior allows us to evaluate the same squared forecast through different players' conditional laws. No further signal needs to be sent. The conclusion concerns some types of each player and gives no general guarantee at every type.

\Needspace{7\baselineskip}
\subsection{When agreement on possibilities suffices}\label{sub:finite-support}

Drop the common prior. For each $j$ choose any full-support probability $\alpha_j$ on $T_j$. The mixture $\lambda_j=b_j\alpha_j$ has support
\[
 S_j^*=\overline{\bigcup_{t\in T_j}\supp b_j(t)} .
\]
Indeed a nonnegative continuous test with positive mean at one type has positive mean on an open set of types. Thus this \emph{aggregate support} is independent of the mixing weights.

\Needspace{8\baselineskip}
\begin{theorem}[Finite forecast range]\label{thm:finite-reach}
Suppose the first change at order $n$ is witnessed by player $i$ and a continuous claim whose old forecast $m$ takes only finitely many values. Each $j\ne i$ with $S_j^*=S_i^*$ changes at order $n+1$ on a nonempty open set of types. In particular, for finite type spaces common aggregate support suffices for the one-order bound.
\end{theorem}
\begin{proof}
Start the same transition once from $\lambda_i$ and once from $\lambda_j$. In both experiments form the pair $(M,M')$ in the preceding proof. The two joint laws of this pair have the same support. For any continuous nonnegative test of the pair, its conditional mean under $K(x)$ varies continuously in $x$ by the Feller property and uniform continuity. Its integral is positive for one initial law exactly when it is positive for the other.

Under $\lambda_i$ we have $\E[M'\mid M]=M$ by~\eqref{eq:condition-cell} and recall. Movement has positive probability by full support of $\alpha_i$, dense reachability and continuity. Suppose player $j$ had no change at order $n+1$. Under $\lambda_j$ the two coordinates would have identical marginal laws. Indeed apply any continuous function to $\int\varphi\,d\xi_i$ in the order-$(n+1)$ reading of $j$ and average using $K b_j=b'_j Q_j$ and recall.

Both coordinates would then take values in the same finite set under $\lambda_j$, hence also under $\lambda_i$ by equality of supports. Let $v$ be the smallest value occurring in either coordinate of an off-diagonal support pair. No move can start at $v$, since every such move would go upwards, contradicting $\E[M'\mid M=v]=v$ under $\lambda_i$. Thus some move ends at $v$ and none leaves it. The common finite support gives that move positive probability under $\lambda_j$, contradicting equal marginals. A difference at one type persists on an open set by continuity.
\end{proof}

The finite-range argument uses a smallest moving value. It gives no conclusion for an arbitrary infinite range. Some support condition matters even for finite spaces. Let Alice have two types $a_0,a_1$ believing in a fair bit, and let Bob have one type believing in a fair bit and assigning probability one to $a_0$. The common prior concentrated on $a_0$ misses $a_1$. If only $a_1$ learns the bit, Alice changes there at order one. Bob and $a_0$ continue to assign probability one to each other's unchanged types. Induction leaves every order of Bob's hierarchy unchanged.

\Needspace{8\baselineskip}
\subsection{Sharpness at arbitrary depth}\label{sub:sharp-reach}

The first affected order can be arbitrarily high even though the additional order in Theorem~\ref{thm:propagate} is uniformly bounded. The construction makes one bit tell us whether a preceding bit is known. Alternating the observer raises the order at which this information can be read.

\Needspace{6\baselineskip}
\begin{theorem}[A single private bit]\label{thm:sharp-reach}
For every $n\ge1$ there is a finite two-player model satisfying the hypotheses of Theorem~\ref{thm:propagate}, with binary nature and one private binary observation, in which Alice's first change occurs at order $n$ and Bob's at $n+1$. These orders are attained at every new type of the respective players.
\end{theorem}
\begin{proof}
Let $X_0,\ldots,X_{n-1}$ be independent fair bits, with nature $X_0$. For $1\le k<n$ define a record $L_k$ equal to $*$ when $X_k=0$ and to $X_{k-1}$ when $X_k=1$. Give Alice the records with $k$ of the same parity as $n$ and Bob the others. Each old type is the tuple of that player's records. Within each tuple the pairs of bits used are disjoint. Take the induced common prior and its conditional beliefs, retaining only types of positive probability.

Alice alone receives $S=X_{n-1}\oplus N$, where $\oplus$ denotes addition modulo two and $N$ is independent noise with $\Pr(N=1)=\epsilon\in(0,1/2)$. For $n>1$ the input bit is $\mathbf1_{\{L_{n-1}\ne *\}}$ in Bob's record, and for $n=1$ it is nature. Using the indicator in Bob's record even outside the prior support defines $K$ on the entire realization space when $n>1$. Nature and old types are retained, and each possible new type has positive probability. Conditioning the transported prior gives the square, since the old type is determined by the new one and every old type has positive mass.

\emph{Earlier orders.}
The tuple consisting of nature and all old order-$r$ beliefs is a function of $X_0,\ldots,X_r$ for $0\le r<n$. This holds at zero. For the induction step, condition the preceding joint object on a player's tuple. Records with $k>r$ use only bits from $X_r$ onward. By disjointness within the tuple, these records are jointly independent of the preceding object and the records with $k\le r$. Dropping them leaves a conditional law depending only on the bits through $X_r$.

\emph{Recovering the bit.}
For $1\le r<n$, $X_r$ can be read continuously from the order-$r$ belief of the holder of $L_r$. At $r=1$ take the forecast $p$ of $X_0$. At higher orders forecast $X_{r-1}$ as read inductively from the other player's preceding belief. The holder's other records are independent of $(X_{r-1},X_r)$. Hence $p=1/2$ if $L_r=*$ and $p=L_r$ otherwise. The continuous expression $(2p-1)^2$ recovers $X_r$.

\emph{First changes.}
Alice's old tuple omits $X_{n-1}$. Given any such tuple, $S$ is independent of every $d_A^r$ with $r<n$, while the last bit is a continuous claim on $d_A^n$ correlated with $S$. Bob keeps his type, so all his tests vanish. Theorem~\ref{thm:first-order} gives agreement below $n$ and agreement for Bob through $n$. Alice's forecast of the last bit moves from $1/2$ to $\epsilon$ or $1-\epsilon$ at every new type. At order $n+1$ Bob can evaluate its squared distance from $1/2$. This was identically zero and is now identically $(1/2-\epsilon)^2$ on the respective supports. Every Bob type therefore detects a change, although none can infer the exact message.
\end{proof}

\Needspace{10\baselineskip}
\section{Existence and calibration of expectation structures}\label{sec:prices}

Sections~\ref{sec:global} and~\ref{sec:reach} began with a model and a transition. We now return to the construction of the initial model. The proof of Theorem~\ref{thm:main} is independent of the results in this section. Now suppose we are given possible outcomes and only a few expectations. When can all these data, including forecasts after public evidence, arise from one continuous family of type laws? The question can be tested separately for each player on the recovered profile spaces.

\Needspace{7\baselineskip}
\subsection{Exact support}

\Needspace{4\baselineskip}
\begin{definition}[Realization and prices]\label{def:price}
Let $T,X$ be nonempty compact metric spaces and let $S(t)\subseteq X$ be nonempty and closed for every $t\in T$. A \emph{realization} is a weakly continuous family $\mu_t\in\Delta(X)$ with $\supp\mu_t=S(t)$. For a continuous vector of claims $g:T\times X\to\R^k$ write $g_t(z)=g(t,z)$. A continuous schedule $\pi:T\to\R^k$ prescribes the prices $\int g_t\,d\mu_t=\pi(t)$. Fixed claims are the special case $g_t=g_0$ for one function $g_0$ on $X$.
\end{definition}

We use the exact Milyutin theorem of Repov\v{s}, Semenov and \v{S}\v{c}epin~\cite[Theorem~1.2]{repovs}. If $d:G\to T$ is a continuous open surjection between Polish spaces, there is a weakly continuous choice of probabilities $\xi_t$ on $G$ with $\supp\xi_t=d^{-1}(t)$. The equality of supports is essential here.

\Needspace{4\baselineskip}
\begin{lemma}[Exact support]\label{lem:exactsupport}
A realization exists if and only if, for each open $O\subseteq X$, the set
\[
 U_O=\{t\in T:S(t)\cap O\ne\varnothing\}
\]
is open in $T$.
\end{lemma}
\begin{proof}
For a realizing family, $U_O=\{t:\mu_t(O)>0\}$ is open by lower semicontinuity. Conversely, assume these sets are open. Let $G_S=\{(t,z):z\in S(t)\}$ and let $d:G_S\to T$ be projection. For open $V\subseteq T$ and $O\subseteq X$,
\[
 d((V\times O)\cap G_S)=V\cap U_O,\qquad
 G_S=\bigcap_{n\ge1}\{(t,z):\operatorname{dist}(z,S(t))<1/n\}.
\]
Since rectangles form a base and each $U_O$ is open, the projection $d$ is open. It is continuous by restriction of the product projection and onto by nonemptiness. The graph identity follows from closedness of each $S(t)$. If $s\in S(t)$ and $d_X(z,s)<1/n$, choose $\epsilon>0$ so that $d_X(z,s)+2\epsilon<1/n$. Then
\[
 (t',z')\in U_{B(s,\epsilon)}\times B(z,\epsilon)
 \quad\Longrightarrow\quad \operatorname{dist}(z',S(t'))<1/n .
\]
Hence $G_S$ is a $G_\delta$ subset of the compact metric product and is Polish. The base $T$ is Polish as well. The theorem just stated applies to $d$. Projection $\mathrm{pr}_X$ maps each fibre homeomorphically onto the closed set $S(t)$. Thus $\nu_t=(\mathrm{pr}_X)_*\xi_t$ has that exact support and varies weakly continuously, since bounded continuous tests pull back to bounded continuous tests.
\end{proof}

\Needspace{4\baselineskip}
\begin{corollary}[Recognition without prescribed probabilities]\label{cor:qualrecognition}
A viewpoint presentation with named sets, singleton topologies and nature labels is isomorphic to the unweighted primitive presentation of a continuous model if and only if conditions~1--3 of Definition~\ref{def:presentation} hold and, for every $i$, the projection
\[
 \{(a,z):a\in P_i,\ z\in k_a(M_a)\}\longrightarrow P_i,\qquad (a,z)\longmapsto a
\]
is open in the product subspace topology. Compatible beliefs on the recovered spaces correspond bijectively to the choices of expectations in condition~4.
\end{corollary}
\begin{proof}
Set $S_i(a)=k_a(M_a)$. The rectangle identity in the preceding proof identifies openness of the projection with the criterion of Lemma~\ref{lem:exactsupport}. It is necessary for any model. Conversely the lemma supplies laws on $X_i$ with exactly these supports. Conditions~1--3 identify the profiles, restrictions and primitive fibres as in Lemma~\ref{lem:first-trips}. Proposition~\ref{prop:markedfibre} and Lemma~\ref{lem:riesz} give the bijection.
\end{proof}

\Needspace{7\baselineskip}
\subsection{Calibration of a continuous schedule}

Put
\[
 C_t=\operatorname{conv}\{g_t(z):z\in S(t)\},\qquad
 V_t=\operatorname{span}(C_t-C_t).
\]
Write $\operatorname{ri}C_t$ for the interior relative to its affine hull, whose dimension is $\dim V_t$.

\Needspace{4\baselineskip}
\begin{lemma}[Prices at one type]\label{lem:price}
At fixed $t$ the attainable prices for laws with support $S(t)$ are exactly $\operatorname{ri}C_t$. Given any full-support reference law on $S(t)$, each attainable price is realized by a unique exponential tilt with parameter in $V_t$.
\end{lemma}

Appendix~\ref{app:calibration} proves this lemma and the next theorem. The proof first chooses a full-support reference law. Exponential tilting fits the prices at one type. Local constancy of the dimension permits continuous coordinates in which the minimizing parameters stay locally bounded.

\Needspace{6\baselineskip}
\begin{theorem}[Continuous calibration]\label{thm:prices}
Suppose the openness condition in Lemma~\ref{lem:exactsupport} holds and $\dim V_t$ is locally constant. There exists a realization with $\int g_t\,d\mu_t=\pi(t)$ for all $t$ exactly when
\[
 \pi(t)\in\operatorname{ri}C_t\qquad(t\in T).
\]
If a price is prescribed at only one type, membership in the relative interior there suffices without a dimension hypothesis.
\end{theorem}

\Needspace{4\baselineskip}
\begin{corollary}[When the support determines the law]\label{cor:uniqueweights}
Under the openness condition and with no prices prescribed, the realizing family is unique exactly when every $S(t)$ is a singleton.
\end{corollary}
\begin{proof}
A singleton supports only its point mass. Otherwise take distinct $z_1,z_2\in S(t_0)$ and tilt the reference family by the positive density proportional to $\exp(s\,d_X(z,z_1))$. Each fixed $s$ gives a continuous realization. The laws at $t_0$ for $s=0$ and $s=1$ differ since the density is nonconstant on the support.
\end{proof}

\Needspace{4\baselineskip}
\begin{example}[A change of dimension]\label{ex:rank}
Take $T=[0,1]$, $X=T\times\{0,1\}$, $S(t)=\{(t,0),(t,1)\}$ and $g(u,b)=ub$. The schedule
\[
 \pi(0)=0,\qquad \pi(t)=t\big(\tfrac12+\tfrac14\sin(1/t)\big)\quad(t>0)
\]
is continuous and lies in $\operatorname{ri}C_t$ everywhere. For $t>0$ the mass at $(t,1)$ must be $\pi(t)/t$. Testing against the continuous function $(u,b)\mapsto b$ rules out weak continuity at zero.
\end{example}

\Needspace{4\baselineskip}
\begin{corollary}[Second-order prices]\label{cor:secondprices}
Fix the opponents' continuous first-order maps $h_j^1$. Given a continuous claim $v$ on nature and their first-order beliefs, put
\[
 \tilde v(\theta,t_{-i})=v\big(\theta,(h_j^1(t_j))_{j\ne i}\big).
\]
Its price at $t$ is $\int\tilde v\,d\beta_i(t)$. A schedule for $v$ is realizable exactly when the corresponding schedule for $\tilde v$ is realizable.
\end{corollary}
\begin{proof}
By~\eqref{eq:mainidentity} the second-order law is the pushforward of $\beta_i(t)$ under the coordinates in $\tilde v$. The two price constraints are therefore identical for each candidate family. With the opponents' maps fixed, Theorem~\ref{thm:prices} applies to $\tilde v$ under its stated hypotheses.
\end{proof}

\Needspace{7\baselineskip}
\subsection{Testing prior and posterior prices together}

The dependence of $g_t$ on $t$ lets us test several public observations against a single unknown prior. Matching each posterior separately would miss the constraint that they share this prior.

\Needspace{4\baselineskip}
\begin{corollary}[Joint calibration across public signals]\label{cor:jointprices}
Assume the openness condition. Let $g,h_1,\ldots,h_m$ be continuous vector claims on $X$ and $\ell_j:X\to[0,1]$ continuous likelihoods, each positive somewhere on every $S(t)$. Prescribe continuous prior prices $r(t)$ for $g$ and posterior prices $s_j(t)$ for $h_j$. Form
\[
 G_t(z)=\big(g(z)-r(t),\ (\ell_j(z)(h_j(z)-s_j(t)))_{j=1}^m\big).
\]
If the affine dimension of $\operatorname{conv}G_t(S(t))$ is locally constant, a single continuous realization fits all these prices if and only if
\[
 0\in\operatorname{ri}\operatorname{conv}G_t(S(t))\qquad(t\in T).
\]
\end{corollary}
\begin{proof}
Full support makes each $\int\ell_j\,d\mu_t$ positive. Multiplying every posterior constraint by its denominator turns all constraints into $\int G_t\,d\mu_t=0$. Apply Theorem~\ref{thm:prices}. For Harsanyi models the test applies to each player's outcome space with likelihoods pulled back from nature. Theorem~\ref{thm:update} then determines the corresponding posterior words.
\end{proof}

\Needspace{4\baselineskip}
\begin{example}[Incompatible quotes]\label{ex:quotes}
A type has support $\{H,L\}$. A claim pays one at $H$ and zero at $L$. Its prior price is $1/2$. At likelihoods $(3/4,1/4)$ the quoted posterior price is $2/3$. Each quote by itself is attainable with full support. The prior constraint forces equal weights, but the two transformed vectors are $(1/2,1/4)$ and $(-1/2,-1/6)$. Their midpoint has second coordinate $1/24$, so the segment misses the origin. The compatible posterior price is $3/4$.
\end{example}

\Needspace{24\baselineskip}
\clearpage
\section{What the construction retains}\label{sec:scope}

The two operations in Alice's question have different mathematical roles. A continuation selects the law of a type she attributes to someone else. A public observation revises that law and her own. A private observation can revise the law that Alice attributes to Bob even when her probabilities on old realizations remain fixed. Equation~\eqref{eq:two-changes} separates these effects. The expectation structure supplies the initial probabilities, and the experiment specifies how the records change. At each finite depth the prefix functors specify where to evaluate the next belief. The unit represents making no further attribution. The terminal world $1$ provides a common reference for endpoints. One may separately designate a realization $(\theta,t)\in\Theta\times T_I$~\cite{aumann}.

There are three different ways to discard information. Composition forgets intermediate profiles while retaining all the active types needed to evaluate the weight. The quotient $\Rin$ can then forget distinctions between words that have the same observer list and always receive the same weight, subject to the endpoint and primitive markings. A hierarchy quotient instead identifies type names. A private message or a payoff can still distinguish those names~\cite{liu}.

\begin{center}
\small
\renewcommand{\arraystretch}{1.16}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}X >{\raggedright\arraybackslash}X l@{}}
\toprule
Question & Criterion & Reference\\
\midrule
Does a report depend only on the composite? & It is constant on each fibre of compaction. & Prop.~\ref{prop:descent-report}\\
Does the history weight survive composition? & The history density is a function of the word, as in~\eqref{eq:wordweight}. & Prop.~\ref{prop:worddensity}\\

Do two words always receive the same weight? & The signed counts $c_w$ and $c_v$ agree. & Prop.~\ref{prop:counts}\\

Can named types be merged? & Their laws agree after projection to the proposed classes. & Prop.~\ref{prop:quotient}\\
Do continuous posteriors exist? & Local predictions agree in the limit on shrinking neighbourhoods. & Thm.~\ref{thm:continuous-target}\\
Which order changes first? & The first dependence between a joint reading and a new record at an old type. & Thm.~\ref{thm:first-order}\\
How far can a private signal reach? & Under the common-prior and support conditions, every player is affected at some type by the next order. & Thm.~\ref{thm:propagate}\\ 
\bottomrule
\end{tabularx}
\end{center}

The word density applies to the public state likelihoods of Theorem~\ref{thm:main}. Example~\ref{ex:boundarytype} shows what can fail when the likelihood depends on an omitted type. For distinct observations the global transition and the new type coordinates specify who can distinguish which outcomes. The resulting model has its own marked presentation. The public quotient need not carry that transition. Corollary~\ref{cor:invisible} specifies exactly when a new record leaves the hierarchy unchanged.

Two limits to identification remain. A continuous posterior can be forced even at a record of probability zero if it lies in the closure of the reachable records. Outside that closure the transition can leave several extensions possible. Revision after an unanticipated action requires further assumptions~\cite{stalnaker}. Also, two types with identical hierarchies can still have different feasible controls and transitions. Which quotients preserve both beliefs and controlled dynamics?

\Needspace{6\baselineskip}
\section*{Acknowledgments}
OpenAI ChatGPT assisted with derivations, proof drafts, the exposition, literature searches, numerical checks of the finite examples and preparation of the \LaTeX{} manuscript. The author bears responsibility for the content.

\clearpage
\appendix

\Needspace{10\baselineskip}
\section{Independence of the recognition conditions}\label{app:minimal}

For this appendix the underlying data consist of a viewpoint category, named sets and restriction maps, singleton topologies, labels, full-description spaces with their topologies, and linear functionals. We retain these data when testing a subset of the axioms. A marked isomorphism is an invertible viewpoint map preserving named sets, restrictions, labels and full descriptions, inducing homeomorphisms on singleton and full-description spaces and intertwining the functionals as in~\eqref{eq:testmap}. The maps of the proposed coproduct are given by transport, so they commute with such an isomorphism.

In particular, the maps $\rho_J$ are defined by the singleton restrictions. Their bijectivity is required only by condition~1 of Definition~\ref{def:presentation}. If bijectivity were built into the underlying data, we would withdraw the independence claim for condition~1 under that convention. The examples establish independence over the class of presentations, allowing the model parameters to vary. In particular the first example varies the base, since changing a fibre alone cannot affect the injectivity of $\rho_I$.

\Needspace{4\baselineskip}
\begin{proposition}[Primitive recognition]\label{prop:minimal}
The four conditions of Definition~\ref{def:presentation} are invariant under marked isomorphism. No three imply the fourth over the underlying data just specified.
\end{proposition}
\begin{proof}
The coordinate, endpoint and coproduct maps are conjugated by isomorphisms, preserving the first three conditions. Homeomorphisms preserve closedness and continuity of the tests. Pullback along a homeomorphism preserves the constant unit and the cone of nonzero nonnegative functions, giving invariance of condition~4.

Start with two players, one type each and two states $H,L$, each of probability $1/2$ at both types. Each labelled singleton summand is a two-element chain from the empty endpoint to the opponent singleton. Make one change at a time.
\begin{enumerate}
\item Duplicate the joint profile as two incomparable worlds with the same proper restrictions, adjoining both below $1$. Use the original coproduct at each copy with the same transports. The joint coordinate map is no longer injective. Singleton endpoints and all their lower bounds are unchanged, preserving condition~2. Both copies have the required coproduct, and all expectations are unchanged.
\item Duplicate the lower object of the $H$-chain at Alice's type. Keep the two copies incomparable below its full description, with the same empty endpoint and label. The order embedding now fails. Keep the base and form the joint fibre anew as the disjoint union of the modified Alice fibre and the original Bob fibre, transporting by the inclusions. This preserves conditions~1 and~3. The full objects, their discrete topologies and their laws have not changed, giving condition~4. Any new existing meet involving a lower copy projects to the empty endpoint. The two copies themselves have no common lower bound.
\item Adjoin an isolated object over the empty endpoint at the joint profile, keeping the old inclusions. This breaks surjectivity of the coproduct map. The base, singleton fibres and laws are unchanged. The new component has no common lower bound with the old components.
\item Retain every world and description, but replace Alice's functional by evaluation at the full $H$-description. It is linear and normalized, and all type-dependent tests are continuous on a singleton. The $L$-indicator violates strict positivity. All three structural conditions are unchanged.
\end{enumerate}
In all cases transport to $1$ takes endpoints. The stated meet checks and the identity projection at $1$ give \textup{(L)}, and the base remains a poset.
\end{proof}

\Needspace{4\baselineskip}
\begin{proposition}[Failure of generation or uniqueness]\label{prop:minimalword}
In $\Ext$ the counit of Theorem~\ref{thm:free} can fail to be surjective or injective on objects of a proper fibre.
\end{proposition}
\begin{proof}
For failure of surjectivity, replace every supported letter in a finite model by red and blue copies, checking admissibility without colours. Preserve colours in concatenation, and mark only red one-letter descriptions with their original expectations. Restriction and meets preserve the coloured word, so Lemma~\ref{lem:complete} applies. Evaluation of words in the marked primitives misses every blue letter.

For failure of injectivity, take two players with a single type and a single state. At every proper source keep the empty and one-letter descriptions. Replace all longer words by a single additional component consisting of one object $(\star,u)$ for each proper endpoint $u$, ordered by endpoint inclusion. Transport to a larger proper source fixes these objects. In the product of two tags, the empty tag is neutral, two letters give $\star$, and $\star$ absorbs every tag. Keep the last endpoint. At $1$ use the original endpoint rule. These operations are associative and monotone, with the original units. Each component is a down-set with the endpoint order, so the projections satisfy \textup{(L)} and are discrete fibrations. The original primitive subcategories and laws are unchanged. Starting with Alice, the two alternating words of lengths two and four with empty final endpoint now have the same image.
\end{proof}

\clearpage
\section{Further structure of composition and expansion}\label{app:structure}
We first examine the structure inherited at an endpoint. The subsequent adjunction concerns expansion over a fixed base. It is distinct from the two adjunctions for primitive restriction in Theorem~\ref{thm:triple}.

\Needspace{7\baselineskip}
\subsection{The structure inherited at an endpoint}\label{sub:inheritance}

The same construction can be repeated from the viewpoint of a description. Two details matter. A fibre $\W_x$ has a distinguished object $e_x$ which need not be terminal. For instance, in the word completion of Section~\ref{sec:repr}, a unit and a primitive description have different words and no common upper bound in a singleton fibre. Also, the comparison~\eqref{eq:localcompare} is an isomorphism, whereas the strict slice requires equality.

\Needspace{4\baselineskip}
\begin{definition}[Pseudo-slice]\label{def:pseudoslice}
The category $\mathrm{PsSl}(C)$ has as objects functors $q:D\to C$. An arrow $q\to q'$ consists of a functor $H:D\to D'$ and a natural isomorphism $\xi:q\Rightarrow q'H$. Its identity is $(\id_D,\id_q)$ and its composition is
\[
 (H',\xi')(H,\xi)=(H'H,(\xi'H)\circ\xi).
\]
Here $\xi'H$ has component $\xi'_{H(b)}$ at $b\in D$. We use only the ordinary category of these objects and arrows, with invertible comparisons. For the two-dimensional slice setting see~\cite{mesiti}.
\end{definition}

\Needspace{4\baselineskip}
\begin{definition}[Pseudo-epistemic category]\label{def:pseudoepistemic}
In the strict version, replace the terminal object in Definition~\ref{def:viewpoint} by a chosen object $u$ with $F(u)=\id_\W$. Retain faithfulness, \textup{(L)}, units, composition and the sub-world property. We call this a \emph{pseudo-epistemic category in the strict slice}.

In the \emph{pseudo-slice} version use a faithful functor into $\mathrm{PsSl}(\W)$, writing its value on $f:x\to x'$ as $(F_f,\xi_f)$ with $\xi_f:p_x\Rightarrow p_{x'}F_f$. The transports $F_f$ still compose strictly. In the category of steps, an arrow $(f,\alpha)$ with $\alpha:F_f a\to a'$ has endpoint
\[
 t(f,\alpha)=p_{x'}(\alpha)\circ \xi_{f,a}.
\]
Use this endpoint in the composable pairs and the unit and composition axioms. At fixed source the prefix functors and comparisons are defined as in Lemma~\ref{lem:prefix}, using the underlying transports. The same two sub-world conditions apply.
\end{definition}

\Needspace{4\baselineskip}
\begin{proposition}[The pointed fibre]\label{prop:inner}
In an epistemic category the following functor is faithful.
\[
 J_x:\W_x\to\mathrm{PsSl}(\W_x),\qquad
 J_x(a)=K_a,\quad J_x(\alpha)=(F(p_x\alpha),\gamma_\alpha),\quad
 J_x(e_x)=\id_{\W_x}.
\]
Each $K_a$ satisfies \textup{(L)} in $\W_x$. If the comparisons are identities, $J_x$ takes values in the strict slice.
\end{proposition}
\begin{proof}
Lemma~\ref{lem:prefix} gives the composition law. For $f=p_x\alpha:y\to y'$, functoriality of the unit $e:\W\to G$ and $\sigma e=\id_\W$ give an arrow $e(y)\to e(y')$ over $f$, necessarily of the form $(f,\eta_f)$ with $\eta_f:F(f)e_y\to e_{y'}$. The right unit identity on arrows and the factorization through $(\alpha,\id)$ give
\[
 \alpha=m_x(\alpha,\eta_f)=K_{a'}(\eta_f)\,\gamma_{\alpha,e_y}.
\]
If $J_x(\alpha)=J_x(\alpha')$ for parallel arrows, the first components agree. Faithfulness of $F$ gives $p_x\alpha=p_x\alpha'=f$, so both use the same $e(f)=(f,\eta_f)$. Equality of the second components gives $\gamma_\alpha=\gamma_{\alpha'}$. The displayed formula recovers $\alpha=\alpha'$. The limit assertion is the first sub-world condition.
\end{proof}

\Needspace{4\baselineskip}
\begin{proposition}[Fibre inheritance]\label{prop:fibreinherit}
In an epistemic category every fibre $(\W_x,e_x,J_x)$ is pseudo-epistemic in the pseudo-slice. For $a\in\W_x$ and $y=p_xa$ the fibre at $a$ is $\W_y$ with endpoint $K_a$. Its prefix functor at $b\in\W_y$ is $K_b$. This construction iterates. For word completions it takes place in the strict slice at every depth.
\end{proposition}
\begin{proof}
The internal steps are pairs $(a,b)$ with $b\in\W_y$. Their source is $a$ and their endpoint is $K_a b$. On an arrow $(\alpha,\beta)$ with $f=p_x\alpha:y\to y'$ and $\beta:F(f)b\to b'$ this endpoint is
\[
 K_{a'}(\beta)\circ\gamma_{\alpha,b}=m_x(\alpha,\beta).
\]
The equality follows by factoring $(\alpha,\beta)$ through $(\alpha,\id)$. Thus the internal endpoint is the functor $m_x$.

The internal unit sends $a$ to $(a,e_y)$ and $\alpha$ to $(\alpha,\eta_f)$ in the notation of Proposition~\ref{prop:inner}. Internal composition sends
\[
 \big((a,b),(K_a b,c)\big)\longmapsto (a,m_y(b,c)).
\]
For arrows of such pairs, the first components are $\alpha$ and $m_x(\alpha,\beta)$. If the last component is $\chi$, compose the two ambient step arrows $(f,\beta)$ and $(p_{y'}\beta,\chi)$ by $m$, obtaining $(f,\omega)$. The internal composite arrow is $(\alpha,\omega)$. It is defined because $p_xm_x(\alpha,\beta)=p_{y'}\beta$. This rule is functorial because it retains the first component and applies the functor $m$ to the two remaining step arrows. Its endpoint agrees with the endpoint of the second step by associativity of $m$ on arrows. For an internal triple keep $\alpha$ fixed and write the three successive ambient arrows as $u=(f,\beta)$, $v=(p_{y'}\beta,\chi)$ and $w$ with source $t(v)$. The two bracketings retain $\alpha$ and use, respectively, the second components of $m(m(u,v),w)$ and $m(u,m(v,w))$. These agree. The two unit laws reduce to $m(e(f),u)=u=m(u,e(t(u)))$. On objects the same identities give $K_aK_b=K_{K_a b}$.

At fixed $a$ the operation is $m_y$. For $b\in\W_y$, the internal prefix on $\W_{p_yb}$ is $K_b$. For $\lambda:b\to b'$ the underlying transport is $F(p_xK_a\lambda)=F(p_y\lambda)$ and the comparison is $\gamma_\lambda$. This identifies the entire pointed structure at $a$, including its unit and its comparisons, with $(\W_y,e_y,J_y)$.

Now let $x_0=x$ and $x_j=p_{x_{j-1}}a_j$. At depth zero we have the pointed fibre $(\W_x,e_x,J_x)$. If the pointed structure at depth $j$ is $(\W_{x_j},e_{x_j},J_{x_j})$, applying the preceding calculation at $a_{j+1}$ identifies the next one with $(\W_{x_{j+1}},e_{x_{j+1}},J_{x_{j+1}})$. For the word completions constructed in Section~\ref{sec:repr}, all ambient comparisons are identities by Lemma~\ref{lem:complete}. At each induction step the inherited comparison is exactly the corresponding ambient one. Thus the endpoint squares commute strictly at every depth.
\end{proof}

\Needspace{7\baselineskip}
\subsection{The right adjoint of expansion}

For a viewpoint category, the adjunction below describes functors on extended histories by their restrictions to the possible continuations of each prefix.

\Needspace{4\baselineskip}
\begin{proposition}[Right adjoint]\label{prop:adjunction}
For $q:C\to\W$ let $\mathcal R_{\rm exp}(C)$ have objects $(x,H)$ with $H:\W_x\to C$ and $qH=p_x$. Its arrows are
\[
 (f,\xi):(x,H)\longrightarrow(y,J),\qquad
 f:x\to y,\quad \xi:H\Rightarrow JF(f),\quad q\xi=\id_{p_x}.
\]
Compose by $(g,\zeta)(f,\xi)=(gf,(\zeta F(f))\circ\xi)$ and project to the first coordinate. For every $A\to\W$ there is a natural bijection
\[
 \operatorname{Hom}_{\Cat/\W}(\mathcal E(A),C)
 \ \cong\ \operatorname{Hom}_{\Cat/\W}(A,\mathcal R_{\rm exp}(C)).
\]
\end{proposition}
\begin{proof}
Write $p:A\to\W$ for the structure map and $F_f=F(pf)$. A functor $G:\mathcal E(A)\to C$ over $\W$ restricts at each $a$ to a functor $H_a:\W_{pa}\to C$ with $qH_a=p_{pa}$. For $f:a\to a'$ set
\[
 (\xi_f)_b=G(f,\id_{F_f b}):H_a b\to H_{a'}F_f b .
\]
Its image under $q$ is $\id_{p_{pa}b}$. Factoring $(f,F_f\lambda)$ in the two ways for a fibre arrow $\lambda:b\to c$ gives naturality. Composition of the chosen lifts gives $\xi_{gf}=(\xi_g F_f)\circ\xi_f$ and identities give $\xi_{\id}=\id$. This defines the transpose. The comparisons here need not be invertible.

Conversely, set $G(a,b)=H_a b$. For $(f,\alpha):(a,b)\to(a',b')$ put $G(f,\alpha)=H_{a'}(\alpha)(\xi_f)_b$. The equation over $\W$ follows from $q\xi_f=\id$. For a following arrow $(g,\beta)$ with $g:a'\to a''$, naturality of $\xi_g$ gives
\[
\begin{aligned}
 G(g,\beta)G(f,\alpha)
 &=H_{a''}(\beta)(\xi_g)_{b'}H_{a'}(\alpha)(\xi_f)_b\\
 &=H_{a''}(\beta\circ F_g\alpha)(\xi_g)_{F_f b}(\xi_f)_b\\
 &=G(gf,\beta\circ F_g\alpha).
\end{aligned}
\]
Identities follow from $\xi_{\id}=\id$. The factorization $(f,\alpha)=(\id,\alpha)(f,\id)$ makes the assignments inverse. They commute with precomposition over $\W$ and postcomposition over $\W$, so the bijection is natural. In particular, the transpose of $m_x$ sends $a$ to $K_a$.
\end{proof}

\Needspace{7\baselineskip}
\subsection{The free monoid at a fixed base}\label{sub:profunctor}

The adjunction in Theorem~\ref{thm:free} allows maps that change the type spaces. Fixing a base gives another description of why only the next observer is retained. A profunctor lists the descriptions by their source and endpoint. Its product identifies different choices of the intermediate profile whenever one is obtained from the other by transporting the continuation and restricting the preceding description.

Let $\mathbf P$ be the poset of proper profiles, the category of elements of the presheaf $J\mapsto T_J$ on subsets of $I$. Regard $D_\lambda$ as the presheaf taking a singleton on that down-set and the empty set elsewhere. The primitive profunctor $\mathbb A:\mathbf P^{\mathrm{op}}\times\mathbf P\to\mathbf{Set}$ and the profunctor product are
\[
 \mathbb A(u,x)=\coprod_\lambda D_\lambda(u)\times\mathbf P(r_\lambda,x),
 \qquad
 (\mathbb B\otimes\mathbb A)(u,x)=\int^{y}\mathbb B(u,y)\times\mathbb A(y,x).
\]
The coend is the disjoint union over $y$ modulo the identifications just described~\cite{coend}. The unit is $\mathbf P(-,-)$. The product preserves coproducts in each argument, so $\mathbb A^*=\coprod_{n\ge0}\mathbb A^{\otimes n}$ is the free monoid. For every monoid $\mathbb M$ the restriction
\[
 \operatorname{Hom}_{\mathrm{Mon}}(\mathbb A^*,\mathbb M)
 \longrightarrow \operatorname{Nat}(\mathbb A,\mathbb M)
\]
is a bijection, since multiplication in $\mathbb M$ determines the extension on each power and its unit determines degree zero.

\Needspace{4\baselineskip}
\begin{proposition}[Fixed-base description]\label{prop:freemonoid}
For each proper $x$, the completed fibre is the Grothendieck construction of the presheaf $\mathbb A^*(-,x)$. Its projection to $\mathbf P$ is the endpoint functor. Multiplication gives compaction.
\end{proposition}
\begin{proof}
For adjacent letters $\lambda,\mu$, the co-Yoneda lemma eliminates the intermediate profile,
\[
 \int^y \mathbf P(r_\mu,y)\times D_\lambda(y)\cong D_\lambda(r_\mu).
\]
This set is inhabited precisely when the next observer's singleton is available. Repeating the calculation leaves the first source test and the final endpoint test in~\eqref{eq:words}. Degree zero gives $\mathbf P(u,x)$. The category of elements has objects $(u,w)$ with $w\in\mathbb A^*(u,x)$ and a unique arrow along $u\le z$ exactly when the word at $u$ is the restriction of the word at $z$. Restriction fixes the letters. Multiplication concatenates them, giving~\eqref{eq:concat}.
\end{proof}

\Needspace{14\baselineskip}
\section{Proofs for continuous calibration}\label{app:calibration}
We use the notation of Section~\ref{sec:prices}. The minimization at one type is finite dimensional even when the corresponding support is infinite.
\begin{proof}[Proof of Lemma~\ref{lem:price}]

Any mean lies in the compact convex set $C_t$. At a relative boundary point a supporting affine functional is nonnegative on $C_t$, zero at that point and positive somewhere on $g_t(S(t))$. Its integral is positive under every full-support law, a contradiction.

Fix $r\in\operatorname{ri}C_t$ and a reference law $\nu_t$ with support $S(t)$, for instance a positive weighted sum on a countable dense subset. For $\lambda\in V_t$ set
\[
 \psi_t(\lambda)=\log\!\int_X e^{\langle\lambda,g_t(z)-r\rangle}\,d\nu_t(z),
 \qquad
 d\nu_t^\lambda=\frac{e^{\langle\lambda,g_t\rangle}}{\int_X e^{\langle\lambda,g_t\rangle}d\nu_t}\,d\nu_t.
\]
By differentiation under the integral on the compact outcome space, the gradient is $\int g_t\,d\nu_t^\lambda-r\in V_t$ and the Hessian is the covariance of $g_t$ under $\nu_t^\lambda$ restricted to $V_t$~\cite[Proposition~3.1]{wainwright}. Zero variance in direction $v$ forces $\langle v,g_t\rangle$ to be constant on $S(t)$, whence $v\perp V_t$. Thus the Hessian is positive definite on $V_t$.

For each unit $v\in V_t$, relative interior implies that $\langle v,g_t-r\rangle$ is positive somewhere on $S(t)$. Hence for some $\epsilon>0$ the set $U=\{\langle v,g_t-r\rangle>\epsilon\}$ has positive mass. Then $\psi_t(sv)\ge s\epsilon+\log\nu_t(U)$ for $s\ge0$. In particular $\psi_t(sv)\to\infty$ along each ray.

Suppose $\psi_t(\lambda_n)\le0$ and $\|\lambda_n\|\to\infty$. Along a subsequence $v_n=\lambda_n/\|\lambda_n\|\to v$ for a unit vector $v\in V_t$. For each fixed $s>0$, eventually $s/\|\lambda_n\|\le1$. Convexity and $\psi_t(0)=0$ yield
\[
 \psi_t(sv_n)\le\frac{s}{\|\lambda_n\|}\,\psi_t(\lambda_n)\le0 .
\]
Continuity gives $\psi_t(sv)\le0$ for every $s>0$, contradicting the ray bound. The zero sublevel set is therefore compact. Since it contains $0$, a minimum on it is global. Strict convexity gives a unique minimizer in $V_t$, and the gradient vanishes there. If $V_t=\{0\}$ the zero tilt suffices. The tilted law retains full support. Uniqueness concerns the tilt of this fixed reference law within $V_t$. Other full-support laws can have the same means.
\end{proof}

\Needspace{8\baselineskip}
\begin{proof}[Proof of Theorem~\ref{thm:prices}]

Necessity is Lemma~\ref{lem:price}. Choose the weakly continuous reference family $\nu_t$ supplied by Lemma~\ref{lem:exactsupport} and set $r=\pi(t)$ in $\psi_t$.

\emph{Continuity of the objective.} Extend the same formula to $\lambda\in\R^k$. For $(t_n,\lambda_n)\to(t,\lambda)$ the exponential integrands converge uniformly on $X$ by continuity on a compact set of parameters and outcomes. The difference of integrals is bounded by the uniform difference of integrands plus the difference obtained by integrating the fixed limiting integrand against $\nu_{t_n}$ and $\nu_t$. The second term tends to zero by weak continuity. The logarithm has positive argument. This proves joint continuity of $\psi$ and, with first and second moments in place of the exponential, continuity of the reference covariance $A_t$.

\Needspace{21\baselineskip}
\emph{Local coordinates.} Full support gives $\ker A_t=V_t^\perp$ by the variance argument above. Symmetry gives $\operatorname{im}A_t=V_t$. Fix $t_0$ of rank $d>0$. Choose $d$ columns of $A_{t_0}$ whose Gram determinant is positive. The same determinant stays positive near $t_0$. Shrink the neighbourhood so that the rank is $d$ there. Those columns span $V_t$ and Gram--Schmidt divides only by positive, continuous lengths. The resulting orthonormal frame defines continuous isometries $J_t:\R^d\to V_t$ onto these spaces.

\emph{Control of the minimizers.} Write $f_t(v)=\psi_t(J_tv)$. The compact zero sublevel set at $t_0$ lies inside some ball of radius $R$. Joint continuity and compactness of the sphere give $\delta>0$ and a neighbourhood on which
\[
 \min_{\|v\|=R}f_t(v)\ge\delta>0=f_t(0).
\]
For $\|v\|\ge R$, convexity along the ray gives $f_t(v)\ge(\|v\|/R)\delta$. Thus all minimizers for nearby types lie inside the same ball. For any sequence $t_n\to t_0$, every convergent subsequence of the minimizers has limit minimizing $f_{t_0}$ by joint continuity. Uniqueness implies that the entire sequence converges.

It follows that the minimizing parameter $\lambda_t\in V_t$ is continuous. In rank zero take $\lambda_t=0$ on a neighbourhood. On overlaps the parameters agree by uniqueness in $V_t$, independently of the chosen frames. The same uniform-integrand argument applied to the tilted numerator and denominator proves weak continuity of $\mu_t=\nu_t^{\lambda_t}$.

For a price at $t_0$ alone use its minimizing vector $\lambda_{t_0}$ as a fixed vector in $\R^k$ in every tilt. The resulting family is continuous and has the prescribed supports. No minimization at another type is needed.
\end{proof}
\Needspace{12\baselineskip}
\section{Two finite tests for a global transition}\label{app:mechanisms}

Proposition~\ref{prop:bayes-square} compares two forecasts at each type. In finite spaces we can also measure the cost of full commutation and test whether proposed local updates can all arise from one transition. Neither calculation requires a common prior.

\Needspace{7\baselineskip}
\subsection{Information and the error in conditioning}\label{sub:commute-cost}

Fix one player and old type $t$, suppress the player index and draw $X\sim b(t)$, $Y\sim K(X)$, $U=\pi'Y$. Write $\nu=Kb(t)$, $q=\pi'\nu$, $s_x=\pi'K\delta_x$ and $\nu_u=\nu(\cdot\mid U=u)$ when $q(u)>0$. Use relative entropy $D(a\Vert c)=\sum_{y:a(y)>0}a(y)\log_2(a(y)/c(y))$, allowing infinity. Write $I(X;U)=\sum_{x:b(t)(x)>0}b(t)(x)D(s_x\Vert q)$.

\Needspace{8\baselineskip}
\begin{proposition}\label{prop:information-cost}
For any proposed beliefs supported on their own new cells,
\[
 \E_X D\big(\mathsf P'K\delta_X\,\Vert\,K\mathsf P\delta_X\big)
 =I(X;U)+\sum_{u:q(u)>0}q(u)D(b'(u)\Vert\nu_u).
\]
The second term vanishes exactly for conditioning at all reached records of $t$.
\end{proposition}
\begin{proof}
For $x$ in the support of $b(t)$ the two laws being compared are $\sum_u s_x(u)b'(u)$ and $\nu=\sum_u q(u)\nu_u$. On cell $u$ the ratio of their positive masses factors into $s_x(u)/q(u)$ and $b'(u)(y)/\nu_u(y)$. Taking logarithms and averaging first within cells gives
\[
 D(s_x\Vert q)+\sum_{u:s_x(u)>0}s_x(u)D(b'(u)\Vert\nu_u).
\]
Average over $x$, using $\E_X s_X=q$. A positive numerator over zero gives infinity on both sides. The last assertion follows from nonnegativity and the equality case of relative entropy.
\end{proof}

Under consistency and~\eqref{eq:global-recall}, $R_*b'(u)$ is the conditional law of $X$ given $U=u$. Expanding mutual information in the reverse order gives
\[
 I(X;U)=\sum_{u:q(u)>0}q(u)D\big(R_*b'(u)\Vert b(t)\big).
\]
If every new type is reached from some predecessor, zero information for every player at every type is therefore equivalent to $R_*b'_i(u)=b_i(r_i u)$ for all $i,u$. Deleting the known own coordinate gives exactly~\eqref{eq:typemorphism} for the recall maps. Thus recall can recover the old realization pointwise while failing to preserve the old expectations. Corollary~\ref{cor:invisible} explains how preservation of the hierarchy can still hold when the old type names are redundant.

\Needspace{7\baselineskip}
\subsection{Can one mechanism explain all proposed beliefs?}\label{sub:inverse-transition}

Now fix old and proposed new beliefs and prescribe a nonempty set of allowed successors $A(x)\subseteq\Omega'$ for every $x$. Call a family of claims $f_{i,t}$ on $\Omega'$ fair if $b'_i(u)f_{i,t}=0$ for every $i$, $t\in T_i$ and $u\in T'_i$. Each claim is priced at zero at all that player's new types.

\Needspace{8\baselineskip}
\begin{proposition}\label{prop:inverse-transition}
A consistent $K$ supported on the allowed successors exists if and only if every fair family satisfies
\[
 \sum_{x\in\Omega}\min_{y\in A(x)}
       \sum_{i\in I}\sum_{t\in T_i} b_i(t)(x)\,f_{i,t}(y)\le0.
\]
\end{proposition}
\begin{proof}
A consistent mechanism gives each claim mean zero under the corresponding $K b_i(t)$ by the square. Replacing the average over successors by its minimum can only decrease their sum.

Conversely the vectors $B(K)=((\id-\mathsf P_i')K b_i(t))_{i,t}$ form a compact convex set as $K$ runs over the product of allowed probability simplices. We seek zero in this set. If it is absent, take a vector $g$ of least Euclidean norm. Differentiating the squared norm along the segment from $g$ to $B(K)$ gives
$\langle g,B(K)\rangle\ge\|g\|^2>0$.
Put $f_{i,t}=(\id-(\mathsf P_i')^*)g_{i,t}$. These claims are fair since $\mathsf P_i'b'_i=b'_i$. Their summed mean is $\langle g,B(K)\rangle$. Minimizing independently over successors of each $x$ yields the displayed left side, strictly positive. This contradicts the test.
\end{proof}

The same successor is used for all players in the inner sum. Allowing a separate minimizer for each player would test different mechanisms and could miss an incompatibility between their beliefs.

\end{document}